\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{
 pdftitle={Endomorphism rings and finite representation type},
 pdfauthor={Qiyue Tang},
 pdfsubject={Auslander--Reiten--Smalo Open Problem (10)},
 pdfkeywords={Artin algebra, representation type, endomorphism ring, Loewy length}
}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\Filt}{Filt}
\DeclareMathOperator{\LL}{LL}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\ann}{ann}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Mat}{Mat}

\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\modu}{mod}
\DeclareMathOperator{\proj}{proj}
\newcommand{\op}{\mathrm{op}}

\title{Endomorphism rings and finite representation type}
\author{Qiyue Tang}
\date{December 2, 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that an Artin algebra has finite representation type if and only if the Loewy lengths of the endomorphism rings of its finitely generated indecomposable modules are uniformly bounded. This answers Open Problem~(10) of Auslander, Reiten and Smal\o\ (1995).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textit{2020 Mathematics Subject Classification.} Primary 16G60; Secondary 16G10.\par
\textit{Key words and phrases.} Artin algebra, representation type, endomorphism ring, Loewy length.}
\endgroup

\section{Introduction}\label{sec:introduction}

Let $A$ be an Artin algebra. Thus $A$ is a module-finite algebra over a commutative Artin ring. We write $\modu A$ for the category of finitely generated left $A$-modules. For a nonzero Artin ring $E$, let
\[
 \LL(E)=\min\{n\geq 1:J(E)^n=0\},
\]
where $J(E)$ is its Jacobson radical; put $\LL(0)=0$. Our main result is the following.

\begin{theorem}\label{thm:main}
For an Artin algebra $A$, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A$ has finite representation type.
\item There is an integer $H\geq 1$ such that
\[
 J(\End_A M)^H=0
\]
for every nonzero indecomposable module $M\in\modu A$.
\end{enumerate}
\end{theorem}

Here finite representation type means that there are only finitely many isomorphism classes of indecomposable modules in $\modu A$. The implication (i)$\Rightarrow$(ii) follows by taking the maximum of finitely many Loewy lengths. The converse answers Open Problem~(10) in Auslander--Reiten--Smal\o\ \cite[p.~412]{ARS1995}. The question was posed in the first edition of their book in 1995. Theorem~\ref{thm:main} concerns the Loewy length of each endomorphism ring as a module over itself.

Questions relating representation type to numerical invariants of indecomposable modules form part of the Brauer--Thrall theory. The first Brauer--Thrall theorem characterizes finite representation type by a bound on the lengths of the indecomposable modules. Roiter's 1968 paper \cite{Roiter1968} established the basic unboundedness result. Auslander's categorical treatment of Artin algebras \cite{Auslander1974} and the almost split sequences introduced by Auslander and Reiten \cite{AuslanderReiten1975} provided further methods for studying indecomposable modules; the Artin-algebra form of the first theorem is treated in \cite[Chapter~VI]{ARS1995}.

The second Brauer--Thrall problem asks for infinite families of indecomposables of prescribed lengths. Smal\o's inductive argument \cite{Smalo1980} connected the existence of one such family with families of larger lengths, using nonisomorphisms between indecomposables and almost split sequences. The work of Bautista \cite{Bautista1985} and Bongartz \cite{Bongartz1985} established the corresponding strong unboundedness results over algebraically closed fields. These results explain why a bound attached to all indecomposable modules can impose a restriction on the representation type, while also showing the importance of distinguishing a bound on the modules from a bound on their endomorphisms.

The latter distinction already occurs in early estimates for endomorphism rings. Smal\o\ \cite{Smalo1981} bounded the Loewy length of the endomorphism ring of a finite-length module by the largest multiplicity of a simple composition factor. Schulz \cite{Schulz1989} sharpened this estimate by considering the simple modules occurring in the socle. These estimates give bounds on endomorphism rings from bounds on modules. The question in \cite{ARS1995} asks whether uniform control of the endomorphism rings gives a converse at the level of the whole module category.

Smal\o\ and Ven\aa s \cite{SmaloVenas1998} proved a related characterization using the composition lengths of the rings $\End_A M$ as modules over themselves. Composition length also records the sizes of the successive semisimple radical layers. Loewy length records the number of these layers. Replacing the former invariant by the latter is the content of Theorem~\ref{thm:main}. Schr\"oer's account \cite[Theorem~1.6 and Question~1.7]{Schroer2023} places these two questions side by side.

A third invariant is the endolength
\[
 \operatorname{endol}(M)=\ell_{\End_A M}(M).
\]
It measures the length of the module under the action of its endomorphisms. Crawley-Boevey's work on generic modules and endofinite modules \cite{CrawleyBoevey1991,CrawleyBoevey1992} developed methods for studying this invariant. His matrix reductions for Artinian rings \cite{CrawleyBoevey1993} use lift pairs in the general Artin setting. Differential tensor algebras provide another form of reduction of matrix problems; see \cite{BSZ2009}. For constructible almost admissible differential tensor algebras over a perfect field, Can Cabrera, De-Vicente Moo and P\'erez Terrazas \cite[Corollary~4.2]{CDP2014} proved a strong unboundedness theorem for central endolength. We use this result over an algebraically closed field of constants, after giving the finite sequence of reductions that realizes the connection category in question.

For subspace categories over an algebraically closed field, Roiter and Sergeichuk \cite{RoiterSergeichuk1994} proved that a faithful finitely spaced module over an aggregate admits a multiplicative basis of rank at most two. Their proof analyzes ordered fibres of dimensions at most three and the parameters of two-coordinate maps. The support and normalization arguments in Section~\ref{sec:subspaces} extend this method to the actual residue fields and retain the derivations arising in their own endomorphism actions.

The perfect-field case of Theorem~\ref{thm:main} also follows from the representation embedding of Bautista, P\'erez and Salmer\'on \cite{BPS2025}. Their theorem supplies a faithful exact functor from the finite-dimensional modules over a bounded principal ideal domain, preserving indecomposability. In one of its uniserial components, let $U_n$ have length $n$. There is an endomorphism $t_n$ with
\[
 t_n^n=0,\qquad t_n^{n-1}\ne0.
\]
Indeed, composing an epimorphism $U_n\to U_{n-1}$ with a monomorphism $U_{n-1}\to U_n$ gives a map with simple kernel; its successive images have lengths $n-1,n-2,\ldots,1$. Faithfulness preserves its highest nonzero power. Its image lies in the radical of the local endomorphism ring of the image of $U_n$, so these Loewy lengths are unbounded. Theorem~\ref{thm:main} extends the conclusion to arbitrary Artin algebras.

Two features of that generality enter the proof. A commutative Artin base need not contain its residue field. Moreover, after a separable extension of the residue field, the division algebras attached to indecomposables can be finite purely inseparable field extensions. We first reduce the residue field to a separably closed field by finite \(\acute{e}\)tale extensions and a filtered limit. We prove both the preservation of the endomorphism-ring bound and the descent of finite representation type. All subsequent arguments over the Artin base use its finite-length modules; field parameter spaces are introduced only where the action factors through the residue field.

The proof then has a local part and a global part. The local part begins with finite lift pairs. A uniform bound on the Loewy lengths of the endomorphism rings gives finiteness at each fixed projective shape. The proof uses a strictly decreasing pair of integers, explicit elementary matrix problems, and polynomial families whose endomorphisms retain arbitrarily long radical products. The passage from a residual matrix equation to an indecomposable summand is made inside the full ordinary endomorphism ring.

We next prove a finite-type theorem for complete subspace categories. Dimension comparisons over the residue field restrict the possible field extensions and the dimensions of their successive layers. When the two fields agree, the remaining matrix coefficients are normalized by an integral relation among synchronized paths. This yields a category of connections with finitely many coefficient derivations. Matrix absorption and an adjunction return every connection object to a single finite generator. The other field configurations reduce to quadratic and cubic extensions. Their full subspace problems are decomposed by explicit projectors and rectangular operations. At the final Schurian stage, the weighted quadratic form of the entire effective action satisfies the criterion of Klemp and Simson \cite[Theorem~A]{KlempSimson1990}.

For the global part, take a representation-infinite quotient of minimal length. Its canonical sequences with lower term $IM$, where $I$ is a last nonzero radical power, give a rational cone of extension dimensions. Fixed-length finiteness and an orbit-dimension estimate make the associated quadratic form positive on this cone. The endomorphism ring of a brick embeds linearly into the brick by evaluation at a nonzero vector. Comparing this linear bound with the quadratic bound proves that there are only finitely many bricks.

It follows that the lattice of torsion classes is finite. Choose its first cover with a representation-infinite upper class. The brick labeling of torsion covers \cite{DIRRT2023,AsaiPfeifer2022} gives a wide category with one simple object. We construct its projective generator from its intrinsic Loewy truncations and prove that its endomorphism ring is a two-sided chain ring. The canonical torsion sequences are then described by subfunctors of a finite bifunctor. Trace and cotrace at the simple object give one complete subspace problem and a quotient problem over a shorter chain ring. The preceding subspace theorem applies at every step. The upper length decreases, proving that the torsion class is representation finite and yielding the required contradiction.

The fixed-shape theorem, the connection theorem, and the subspace theorem are proved in Sections~\ref{sec:fixed-shape}, \ref{sec:connections}, and \ref{sec:subspaces}--\ref{sec:mixed}, respectively. Section~\ref{sec:global} completes the proof of Theorem~\ref{thm:main}.

\section{Preliminaries and separable base change}\label{sec:preliminaries}

Throughout the paper, rings have an identity and modules are unital. An additive category is called finite if it has an additive generator. We write $\add X$ for the full subcategory of direct summands of finite direct sums of $X$. All additive categories considered below have split idempotents and finite-length Hom modules over a commutative Artin ring. They are Krull--Schmidt categories: the endomorphism ring of each object is Artinian, its identity decomposes into finitely many primitive idempotents, and the corresponding objects have local endomorphism rings. Uniqueness follows by comparing two decompositions and using that a sum of nonunits in a local ring cannot be a unit.

For such a category $\mathcal C$, put
\[
 h(\mathcal C)=\sup_{0\ne X\text{ indecomposable in }\mathcal C}
              \LL(\End_{\mathcal C}X).
\]
Set $h(\mathcal C)=0$ when $\mathcal C$ is the zero category. For an Artin algebra $A$, write $h(A)=h(\modu A)$. An ideal $\mathcal I$ of an additive category is nilpotent of exponent $q$ if every composite of $q$ composable maps in $\mathcal I$ is zero. This definition includes arbitrary multiplicities of the objects.

\begin{lemma}\label{lem:nilpotent-comparison}
Let $F:\mathcal C\to\mathcal D$ be a full additive functor. Suppose that its kernel ideal satisfies $(\ker F)^q=0$. For every object $X$,
\[
 \End_{\mathcal C}(X)\longrightarrow\End_{\mathcal D}(FX)
\]
is surjective with nilpotent kernel. The functor reflects isomorphisms and indecomposability, and idempotents of $\End_{\mathcal D}(FX)$ lift to $\End_{\mathcal C}(X)$. If $X$ is nonzero and indecomposable, then
\[
 \LL(\End_{\mathcal D}(FX))\leq \LL(\End_{\mathcal C}X)
 \leq q\,\LL(\End_{\mathcal D}(FX)).
\]
If $F$ is also dense, it induces a bijection on indecomposable isomorphism classes.
\end{lemma}
\begin{proof}
Let $E=\End_{\mathcal C}X$ and $I=\ker(E\to\End_{\mathcal D}FX)$. The ideal $I$ is contained in $J(E)$: for $x\in I$ and $a\in E$, the inverse of $1-ax$ is the finite sum $\sum_{j=0}^{q-1}(ax)^j$. Consequently $J(E/I)=J(E)/I$. If the latter radical has exponent $s$, then $J(E)^s\subseteq I$ and $J(E)^{sq}=0$, proving the inequalities.

Idempotents lift across a nilpotent ideal by successive square-zero corrections. If $a^2-a=t\in I^r$ and computations are made modulo $I^{2r}$, then $t^2=0$ and $a$ commutes with $t$. The element $a+(1-2a)t$ is idempotent modulo $I^{2r}$. Iterating with $r=1,2,4,\ldots$ produces an idempotent in $E$. Orthogonal families lift successively in complementary corners. Thus $E$ is local exactly when $E/I$ is local.

If $F(f)$ is an isomorphism, fullness supplies $g$ lifting its inverse. Both $gf$ and $fg$ are identity modulo the respective nilpotent endomorphism ideals, hence are units. Therefore $f$ has both a left and a right inverse and is an isomorphism. A nonzero object cannot be sent to zero, since its identity would then belong to a nilpotent ideal. Decompositions, locality, and density now give the last assertion.
\end{proof}

\begin{lemma}\label{lem:central-corner}
Let $X$ be an object of a Krull--Schmidt category with Artinian endomorphism ring $E$. Let $\pi:E\twoheadrightarrow B$ be a surjective ring homomorphism. Suppose that $z\in B$ is central, $z^r=0$, and $z^{r-1}\ne0$. Then $X$ has an indecomposable summand $Y$ with
\[
 \LL(\End Y)\geq r.
\]
\end{lemma}
\begin{proof}
Choose $u\in E$ with $\pi(u)=z$ and write $1=\sum_i e_i$ as a sum of orthogonal primitive idempotents of $E$. Centrality gives
\[
 z^{r-1}=\sum_i\pi(e_i)z^{r-1}\pi(e_i).
\]
Choose $i$ for which the corresponding summand is nonzero. Put $e=e_i$ and $v=eue$. Then
\[
 \pi(v^j)=\pi(e)z^j\pi(e),
\]
so $v^{r-1}\ne0$. The corner $eEe$ is local. Its element $v$ is a nonunit: otherwise its image would be a unit in the nonzero corner $\pi(e)B\pi(e)$, whereas that image is nilpotent. Hence $v\in J(eEe)$. The summand defined by $e$ has the asserted Loewy length.
\end{proof}

\begin{lemma}\label{lem:division-fields}
Let $\kappa$ be separably closed. Every finite-dimensional division $\kappa$-algebra is a finite purely inseparable field extension of $\kappa$. If $K$ and $D$ are two such fields, then $K\otimes_\kappa D$ is a local Artin ring whose residue field is the compositum $KD$.
\end{lemma}
\begin{proof}
The center $C$ of a finite-dimensional division $\kappa$-algebra is a finite extension of $\kappa$. Every finite algebraic extension of a separably closed field is purely inseparable: in positive characteristic an irreducible polynomial has the form $g(T^{p^a})$ with $g$ separable, and $g$ must be linear; in characteristic zero every irreducible polynomial is separable. Every finite extension of $C$ is finite and purely inseparable over $\kappa$, hence purely inseparable over $C$. A separable such extension is trivial, so $C$ is separably closed. A finite-dimensional central simple algebra has a finite separable splitting field \cite[Tag~0753]{Stacks}. It therefore splits over $C$ itself. Since the algebra is a division algebra, it is $C$.

Choose a common algebraic closure of $\kappa$. Purely inseparable embeddings are unique, so multiplication gives a surjection $K\otimes_\kappa D\to KD$. Its kernel is nilpotent. Indeed, in positive characteristic choose $p^a$ with $x^{p^a}\in\kappa$ for every $x\in K$. For $w=\sum_i x_i\otimes y_i$ in the kernel,
\[
 w^{p^a}=\sum_i x_i^{p^a}\otimes y_i^{p^a}
          =1\otimes\sum_i x_i^{p^a}y_i^{p^a}=0.
\]
The finite-dimensional kernel is a nil ideal in a commutative Artin ring, hence is nilpotent. The quotient is a field. In characteristic zero both fields equal $\kappa$.
\end{proof}

\begin{lemma}\label{lem:orbit-dimension}
Let $k$ be an infinite field, $X$ an irreducible $k$-variety with Zariski-dense $X(k)$, and $G$ an algebraic $k$-group acting on $X$. Suppose that $X(k)$ is a finite union of $G(k)$-orbits and that every stabilizer contains a copy of $\mathbb G_m$. Then
\[
 \dim X\leq\dim G-1.
\]
In particular, if a finite-dimensional $k$-algebra acts on a matrix space through its unit group together with a change-of-source group, simultaneous scalar multiplication gives this inequality whenever the shape is nonzero.
\end{lemma}
\begin{proof}
Choose representatives $x_1,\ldots,x_s\in X(k)$. The closures of the images of the orbit maps $G\to X$, $g\mapsto gx_i$, cover $X(k)$ and hence $X$. Irreducibility implies that one of these maps has dense image. Each of its nonempty geometric fibres is a coset of a stabilizer and has dimension at least one. The dimension inequality for fibres gives $\dim X\leq\dim G-1$. The unit group of a finite-dimensional algebra is an open subset of its underlying affine space, of the same dimension. A nonempty affine open cell over an infinite field has dense rational points, so the lemma applies to all matrix and Grassmannian cells used below.
\end{proof}

We now reduce the central residue field. The local base in the next proposition is not required to contain its residue field.

\begin{proposition}\label{prop:separable-reduction}
To prove Theorem~\ref{thm:main}, it suffices to consider algebras finite over a commutative local Artin ring $O$ whose residue field is separably closed.
\end{proposition}
\begin{proof}
Decompose the original commutative Artin base into its finitely many local factors. The corresponding central idempotents decompose $A$ as a product. Each indecomposable module belongs to one factor, so the assertion can be proved for each factor. We may therefore assume that $O$ is local, with maximal ideal $\mathfrak m$ and residue field $k$.

Let $O'/O$ be finite \(\acute{e}\)tale and put $A'=A\otimes_OO'$. For finite $A$-modules $M,N$, flatness and a finite presentation give
\begin{equation}\label{eq:prelim:hom-flat}
 \Hom_A(M,N)\otimes_OO'
 \simeq\Hom_{A'}(M\otimes_OO',N\otimes_OO').
\end{equation}
To see this directly, present $M$ by $A^b\to A^a\to M\to0$; the Hom space is the kernel of the corresponding map $N^a\to N^b$, and flat tensor product preserves that kernel. The isomorphism respects composition.

Suppose that $M$ is indecomposable and set $E=\End_A M$, $J=J(E)$, and $D=E/J$. The image of $\mathfrak m$ in $E$ is nilpotent, so $D$ is a finite-dimensional division $k$-algebra. Write $C$ for its center. The algebra
\[
 (E\otimes_OO')/(J\otimes_OO')
       \simeq D\otimes_k(O'/\mathfrak mO')
\]
is semisimple. In fact, the finite \(\acute{e}\)tale $k$-algebra $O'/\mathfrak mO'$ remains finite \(\acute{e}\)tale after extension to $C$, and is a product of fields there. On each factor, extension of the central simple $C$-algebra $D$ is central simple. Since $J\otimes_OO'$ is nilpotent, it follows that
\begin{equation}\label{eq:prelim:rad-etale}
 J(E\otimes_OO')=J(E)\otimes_OO'.
\end{equation}

Every $A'$-module $N$ is a summand of $A'\otimes_A\operatorname{Res}_A N$. Indeed, a separability element $\sum_jx_j\otimes y_j\in O'\otimes_OO'$ satisfies $\sum_jx_jy_j=1$ and
\[
 \sum_jcx_j\otimes y_j=\sum_jx_j\otimes y_jc
 \quad(c\in O').
\]
The map $n\mapsto\sum_jx_j\otimes y_jn$ splits the multiplication map and is $A'$-linear. If $N$ is indecomposable, decompose its finite restriction into indecomposable $A$-modules. Krull--Schmidt then makes $N$ a summand of the scalar extension of one of them. The endomorphism ring of this summand is a corner of $E\otimes_OO'$. For an Artin ring $R$ and an idempotent $e$, $J(eRe)=eJ(R)e$. Equation~\eqref{eq:prelim:rad-etale} therefore proves
\begin{equation}\label{eq:prelim:height-etale}
 h(A')\leq h(A).
\end{equation}

Fix a separable closure $k^s$ of $k$. Since $O$ is henselian, finite \(\acute{e}\)tale algebras over $O$ are equivalent, by reduction, to finite \(\acute{e}\)tale algebras over $k$ \cite[Tag~04GK]{Stacks}. Take the compatible local extensions corresponding to finite subextensions of $k^s/k$, and let $O^s$ be their filtered union. This is faithfully flat over $O$, is local with maximal ideal $\mathfrak mO^s$, and has residue field $k^s$. Its finite filtration by powers of $\mathfrak m$ has factors
\[
 \mathfrak m^iO^s/\mathfrak m^{i+1}O^s
 \simeq (\mathfrak m^i/\mathfrak m^{i+1})\otimes_k k^s.
\]
Each factor has finite dimension over $k^s$, and the filtration terminates. Thus $O^s$ is Artin and
\[
 \ell_{O^s}(O^s)=\ell_O(O).
\]

Put $A^s=A\otimes_OO^s$. A finite $A^s$-module and its finite presentation descend to one finite stage $A_i=A\otimes_OO_i$. If the descended module $N_i$ were decomposable, faithful flatness would preserve its two nonzero summands. Thus an indecomposable $N$ has an indecomposable descent $N_i$. Hom commutes with this flat extension as in~\eqref{eq:prelim:hom-flat}. Moreover,
\[
 J(\End_{A_i}N_i\otimes_{O_i}O^s)
       =J(\End_{A_i}N_i)\otimes_{O_i}O^s.
\]
To prove this equality, write $k_i=O_i/\mathfrak mO_i$, let $D_i$ be the residual division algebra of $\End_{A_i}N_i$, and let $C_i$ be its center. For every finite separable stage $k_j/k_i$, the algebra $C_i\otimes_{k_i}k_j$ is finite \(\acute{e}\)tale over $C_i$, hence a product of fields. The transition maps are injective. Their union $C_i\otimes_{k_i}k^s$ is therefore reduced; it is finite dimensional over $k^s$, so it too is a product of fields. Extending the central simple $C_i$-algebra $D_i$ to these field factors gives a semisimple algebra. The extended old radical is nilpotent and has this semisimple quotient, proving the displayed radical equality. Hence $h(A^s)\leq h(A)$.

Finally suppose that $A^s$ has a finite additive generator $Q^s$. Descend its finite presentation to a module $Q_i$ over a finite stage $A_i$, and put $G=\operatorname{Res}_A Q_i$. This is a finite $A$-module. Separability makes $Q_i$ a summand of $A_i\otimes_A G$, so $Q^s\in\add(G\otimes_OO^s)$. For any finite $A$-module $M$, the module $M\otimes_OO^s$ belongs to this same additive category. Consequently its identity is in the image of the scalar extension of the finite $O$-linear composition map
\[
 \Hom_A(G,M)\otimes_O\Hom_A(M,G)
       \longrightarrow\End_A M,\qquad f\otimes g\longmapsto fg.
\]
Faithful flatness applied to the cokernel implies that $\id_M$ already belongs to the original image. A finite expression $\id_M=\sum_jf_jg_j$ exhibits $M$ as a summand of a finite direct sum of $G$. Thus $G$ generates $\modu A$, and $A$ has finite representation type. This proves the reduction.
\end{proof}

From now on, unless stated otherwise, $O$ is a commutative local Artin ring, $\mathfrak m$ is its maximal ideal, and $\kappa=O/\mathfrak m$ is separably closed. For a finite $O$-algebra $R$, the quotient $R/J(R)$ is a product of matrix algebras over finite purely inseparable extensions of $\kappa$, by Lemma~\ref{lem:division-fields}. All dimensions over $\kappa$ below are taken only for modules on which $\mathfrak m$ acts as zero.

\section{Fixed projective shape}\label{sec:fixed-shape}

Throughout this section, $O$ is a commutative local Artin ring, with maximal
ideal $\mathfrak m$ and separably closed residue field $\kappa$.
A \emph{finite $O$-central lift pair} is an
exact sequence
\begin{equation}\label{fs:pair}
 \xi:\qquad 0\longrightarrow M\longrightarrow E
       \xrightarrow{\pi}R\longrightarrow0
\end{equation}
of $R$--$R$-bimodules, where $R$ is a finite $O$-algebra, $E$ and $M$ have
finite $O$-length, and the left and right $O$-actions on $E$ agree. Write
$\mathcal C_\xi$ for the following additive category. An object is a finite
projective left $R$-module $P$, together with an $R$-linear map
\[
 \eta:P\longrightarrow E\otimes_R P,
 \qquad (\pi\otimes1)\eta=\id_P.
\]
A morphism $(P,\eta)\longrightarrow(P',\eta')$ is any $R$-linear map $f$
satisfying
\begin{equation}\label{fs:horizontal}
 (1\otimes f)\eta=\eta'f.
\end{equation}
In particular, every endomorphism ring below is the whole ordinary
endomorphism ring for this equation.

These Hom groups are finite $O$-modules. If an idempotent satisfies
\eqref{fs:horizontal}, its image and kernel are finite projective
$R$-modules and the section preserves their direct sum decomposition.
Thus $\mathcal C_\xi$ contains its actual idempotent summands and is a
Krull--Schmidt category. Put $J=J(R)$. Since $\mathfrak mR$ is nilpotent,
$\mathfrak mR\subseteq J$, so that $P/JP$ is a finite dimensional
$\kappa$-space. Its dimension is positive for $P\ne0$, by Nakayama's
lemma, and is additive on direct sums. Specifying a bound for this
dimension allows only finitely many underlying projective isomorphism
types: each indecomposable projective has a nonzero top, there are
finitely many such types, and each multiplicity is bounded by the given
dimension. We measure projective shapes by this top dimension.

\begin{theorem}\label{thm:fixed-shape}
Let $\xi$ be any finite $O$-central lift pair. Suppose that an integer
$H\ge1$ satisfies
\[
 J\bigl(\End_{\mathcal C_\xi}(X)\bigr)^H=0
 \quad\text{for every nonzero indecomposable }X\in\mathcal C_\xi.
\]
For every integer $d\ge0$, there are only finitely many isomorphism
classes of objects $(P,\eta)$ of $\mathcal C_\xi$ satisfying
$\dim_\kappa(P/J(R)P)\le d$.
\end{theorem}

The proof uses finite reductions of the pair \eqref{fs:pair}. We first
give these reductions, including their action on every rectangular Hom
group, and then treat all possible simple coefficient bimodules.

\subsection{The quotient for a simple kernel}

We will use idempotent lifting also over a polynomial ring. Here is the
elementary form that suffices. If $I$ is a nilpotent ideal and $a^2-a$ lies
in $I^r$, replace $a$ by
\[
 a'=a+(1-2a)(a^2-a).
\]
The elements in this expression commute, and direct expansion gives
\[
 (a')^2-a'=(a^2-a)^2\bigl(4(a^2-a)-3\bigr)\in I^{2r}.
\]
Iteration lifts an idempotent modulo $I$ to an idempotent. Applying the
same formula in matrix rings, or their opposite rings, lifts finite
projective modules through a nilpotent ideal.

\begin{lemma}\label{fs:simple-quotient}
Suppose that $M\ne0$ is simple as an $R$--$R$-bimodule. Let $J^s=0$.
There is a finite $\kappa$-central pair
\begin{equation}\label{fs:elementary-quotient}
 0\longrightarrow M_0\longrightarrow E_0
 \longrightarrow R_0\longrightarrow0,
 \qquad R_0=R/J,
\end{equation}
where $M_0$ is either zero or simple, such that reduction defines a full
and dense functor
\[
 \rho:\mathcal C_\xi\longrightarrow\mathcal C_{\xi_0}.
\]
Its kernel is the ideal of horizontal maps with image in $J$ times
their target, and any product of $s$ composable maps in this ideal is
zero. The functor preserves and reflects indecomposability and reflects
isomorphisms, including isomorphisms between two different objects.
Consequently $\mathcal C_\xi$ has finitely many indecomposable types if
and only if $\mathcal C_{\xi_0}$ does.
\end{lemma}

\begin{proof}
The subbimodules $JM$ and $MJ$ are zero: if one were $M$, repeated
multiplication by $J$ would contradict $J^s=0$. Choose $u\in E$ with
$\pi(u)=1$. Right multiplication gives a right module decomposition
$E=uR\oplus M$. The map
\[
 d_L(r)=ru-ur
\]
is an $O$-linear derivation. For $j\in J$ and $r\in R$ the identities
\[
 d_L(rj)=r d_L(j),\qquad d_L(jr)=d_L(j)r
\]
show that $d_L|_J$ is a bimodule map. Hence $d_L(J)$ is zero or $M$.
The exact multiplication formulas are
\begin{equation}\label{fs:correct-radical-formula}
 EJ=uJ,\qquad
 JE=\{uj+d_L(j):j\in J\},\qquad
 EJ+JE=uJ+d_L(J).
\end{equation}
Indeed, $j(ur+m)=u(jr)+d_L(j)r=u(jr)+d_L(jr)$, and conversely
$uj+d_L(j)=ju$. The middle expression in
\eqref{fs:correct-radical-formula} is a graph; the sum in the last
expression is the one required for the quotient. Since
$M\cap(uJ+d_L(J))=d_L(J)$, the required pair is
\[
 M_0=M/d_L(J),\qquad E_0=E/(EJ+JE),\qquad R_0=R/J.
\]
Both $J$-actions on $E_0$ vanish. Its $O$-action therefore factors
through $\kappa$, and reduction of a section defines $\rho$.

We verify fullness on all Hom groups. Choose a complete system of
primitive orthogonal idempotents $e_1,\ldots,e_t$ of $R$. Put
$a=\sum_i d_L(e_i)e_i$. Differentiating $e_i e_j=0$ for $i\ne j$ and
$e_i^2=e_i$ gives
\[
 ae_i=d_L(e_i)e_i,\qquad
 e_i a=-d_L(e_i)(1-e_i),\qquad [a,e_i]=d_L(e_i).
\]
Replacing $u$ by $u+a$ replaces $d_L$ by $d_L-[a,-]$, so we may assume
$d_L(e_i)=0$ for every $i$. This replacement does not change $d_L(J)$,
because $JM=MJ=0$.

Write $P=\bigoplus_\alpha Re_{i_\alpha}$ and
$P'=\bigoplus_\beta Re_{j_\beta}$. A canonical section sends the
generator $e_{i_\alpha}$ to $ue_{i_\alpha}$ in the corresponding
component. Every section is this section plus an $M$-valued matrix.
Use source-row coordinates, so that an underlying map $f:P\to P'$ has
entries
$x_{\alpha\beta}\in e_{i_\alpha}Re_{j_\beta}$. If $m$ and $m'$ are the
two section matrices, the defect
$\mathcal D(f)=(1\otimes f)\eta-\eta'f$ has entries
\begin{equation}\label{fs:full-defect}
 \mathcal D(f)_{\alpha\beta}
 =-d_L(x_{\alpha\beta})
  +\sum_\gamma m_{\alpha\gamma}x_{\gamma\beta}
  -\sum_\gamma x_{\alpha\gamma}m'_{\gamma\beta}.
\end{equation}
The two sums run over the source and target components, respectively.
The defect takes values in $M\otimes_RP'$: the anchor kills it, and
flatness of $P'$ identifies $M\otimes_RP'$ with the kernel of
$E\otimes_RP'\to P'$. If $g:P\to JP'$ has matrix $y$, both sums in
\eqref{fs:full-defect} vanish, giving
\begin{equation}\label{fs:radical-correction}
 \mathcal D(g)=-d_L(y)
 \quad\text{entry by entry}.
\end{equation}

If $d_L(J)=0$, the derivation and every term of
\eqref{fs:full-defect} factor through the corresponding residue
entries. Moreover
$M\otimes_RP'=M\otimes_{R_0}(P'/JP')$. Thus every underlying lift of
a residue-horizontal map has zero defect. Such an underlying lift
exists by projectivity of $P$.

If $d_L(J)=M$, the quotient pair has zero kernel. Lift any residue map
to an underlying $f:P\to P'$. For every pair of primitive idempotents
the map
\[
 e_iJe_j\longrightarrow e_iMe_j,\qquad y\longmapsto d_L(y),
\]
is surjective. Choose each entry of a $J$-valued matrix $y$ to map to
the corresponding entry of $\mathcal D(f)$. Then
\eqref{fs:radical-correction} gives $\mathcal D(f+g)=0$. There is no
additional error term, because $J$ annihilates $M$ on both sides.
This proves fullness for arbitrary source and target multiplicities.

Every projective $R_0$-module lifts by the idempotent formula above.
In primitive coordinates its section is the canonical section plus
entries of $M_0$; lifting those entries gives a section upstairs. This
proves density. A map is killed by $\rho$ precisely when its image
lies in $J$ times its target. $R$-linearity shows that a product of
$s$ such maps has image in $J^s$ times the final target, so is zero.
The exponent does not depend on any multiplicity.

The resulting maps on complete endomorphism rings are surjective with
nilpotent kernels. The nilpotent comparison of
Lemma~\ref{lem:nilpotent-comparison} gives the assertion about local
rings and hence indecomposability. To see the assertion about two
objects explicitly, lift a residue isomorphism and its inverse by
fullness. Their two composites differ from the respective identities
by elements of nilpotent ideals, and are therefore invertible. The
lifted map is consequently an isomorphism. Density now gives the
last assertion.
\end{proof}

\subsection{Fixing a finite collection of quotient objects}

For a subbimodule $N\subseteq M$, write $\xi_N$ for the pair with middle
term $E/N$ and kernel $M/N$. There is a functor
\[
 \sigma_N:\mathcal C_\xi\longrightarrow\mathcal C_{\xi_N}
\]
which preserves the underlying projective module and map. It is
dense: projectivity lifts a section through
$E\otimes_RP\twoheadrightarrow(E/N)\otimes_RP$, and its anchor is
already the identity.

\begin{lemma}\label{fs:fixing}
Let $X=(P,\eta_X)$ be any object of $\mathcal C_{\xi_N}$ and put
$S=\End_{\mathcal C_{\xi_N}}(X)^{\op}$. There is a finite $O$-central
$S$--$S$-bimodule pair
\begin{equation}\label{fs:fixing-pair}
 0\longrightarrow M_X\longrightarrow E_X\longrightarrow S
 \longrightarrow0,
 \qquad M_X=\Hom_R(P,N\otimes_RP),
\end{equation}
and a fully faithful functor
\[
 \tau_X:\mathcal C_{\xi_X}\longrightarrow\mathcal C_\xi.
\]
Its underlying module functor is $Q\mapsto P\otimes_SQ$, and its
essential image is precisely the full subcategory of objects $Y$ with
$\sigma_N(Y)\in\add X$. All indecomposables of $\mathcal C_{\xi_X}$
therefore inherit any uniform bound on the ordinary endomorphism
Loewy lengths in $\mathcal C_\xi$.
\end{lemma}

\begin{proof}
For $s\in S$, denote the corresponding underlying endomorphism of
$P$ by $c_s$. Thus
\[
 c_sc_t=c_{ts},\qquad p\cdot s=c_s(p).
\]
This makes $P$ an $R$--$S$-bimodule. On
$\mathcal H=\Hom_R(P,E\otimes_RP)$ define
\begin{equation}\label{fs:fixing-actions}
 (sft)(p)=(1\otimes c_t)f(c_s(p)).
\end{equation}
For example, $s(tf)=f c_t c_s=f c_{st}=(st)f$, whereas
\[
 ((fs)t)(p)=(1\otimes c_t c_s)f(p)
           =(1\otimes c_{st})f(p)=(f(st))(p).
\]
The left and right actions commute because precomposition and
postcomposition commute. The quotient Hom module
$\overline{\mathcal H}=\Hom_R(P,(E/N)\otimes_RP)$ has these actions
as well. The map
\[
 i:S\longrightarrow\overline{\mathcal H},\qquad i(s)=\eta_Xc_s
\]
is a bimodule map, since horizontality of $c_b$ gives
\[
 a\,i(s)\,b=(1\otimes c_b)\eta_Xc_sc_a
 =\eta_Xc_bc_sc_a=\eta_Xc_{asb}=i(asb).
\]
Define $E_X$ to be the pullback
\[
 E_X=\{(s,f)\in S\oplus\mathcal H:
                  \overline f=\eta_Xc_s\}.
\]
Projectivity of $P$ makes $\mathcal H\to\overline{\mathcal H}$
surjective. Flatness of $P$ and then left exactness of $\Hom_R(P,-)$
identify its kernel with $\Hom_R(P,N\otimes_RP)$. This proves
\eqref{fs:fixing-pair}. All terms have finite $O$-length. On
$\mathcal H$, precomposition by a central scalar $o\in O$ and
postcomposition by $o$ both equal multiplication by $o$; hence the
new pair is $O$-central. Notice also that $E_X\to\mathcal H$ is
injective: if $f=0$, then $\eta_Xc_s=0$, and applying the anchor gives
$c_s=0$ and $s=0$.

Evaluation is the bimodule map
\begin{equation}\label{fs:evaluation}
 P\otimes_SE_X\longrightarrow E\otimes_RP,
 \qquad p\otimes(s,f)\longmapsto f(p).
\end{equation}
It is balanced because $(af)(p)=f(c_a(p))$, and is right $S$-linear
because the right action in \eqref{fs:fixing-actions} is
postcomposition by $1\otimes c_t$. Its anchor sends
$p\otimes(s,f)$ to $c_s(p)=p\cdot s$. For a new section
$\theta:Q\to E_X\otimes_SQ$, tensor $\theta$ with $P$ and then
apply \eqref{fs:evaluation}. The result is a section on
$P\otimes_SQ$. This module is finite projective over $R$, since $Q$
is a summand of a finite free $S$-module. This constructs $\tau_X$.

Here is its action on the entire Hom. First let the two underlying
$S$-modules be finite free, of ranks $m,n$. Anchoring their section
matrices forces the $S$-coordinates of the entries to be the identity
matrix. Their quotient objects are therefore exactly $X^m,X^n$.
An arbitrary old horizontal map between their images reduces to an
arbitrary morphism $X^m\to X^n$. By the definition of
$S=\End(X)^{\op}$, its complete rectangular matrix determines a
unique $S$-linear map $S^m\to S^n$. More explicitly, let the two
section matrices be $w=(w_{\alpha\gamma})$ and
$w'=(w'_{\gamma\beta})$, with entries in $E_X$, and write the
$S$-linear map in source-row coordinates as
$b=(b_{\alpha\beta})$. Its full new equation is
\[
 \sum_\gamma w_{\alpha\gamma}b_{\gamma\beta}
   =\sum_\gamma b_{\alpha\gamma}w'_{\gamma\beta}
 \quad(1\le\alpha\le m,\ 1\le\beta\le n).
\]
If $f_{\alpha\gamma},f'_{\gamma\beta}$ are the respective
$\mathcal H$-components, evaluating its two sides at $p\in P$
gives
\[
 \sum_\gamma(1\otimes c_{b_{\gamma\beta}})
                    f_{\alpha\gamma}(p)
 =\sum_\gamma f'_{\gamma\beta}(c_{b_{\alpha\gamma}}(p)),
\]
which is exactly the old section equation. Since
$E_X\to\mathcal H$ is injective, the equations are equivalent.
Thus $\tau_X$ gives a bijection on every Hom between free objects.

For an arbitrary projective $Q$, choose $Q'$ with $Q\oplus Q'$ free.
There is a section on $Q'$ because
$E_X\otimes_SQ'\twoheadrightarrow Q'$ splits by projectivity.
Adjoining this section makes the projection onto $Q$ an actual
horizontal idempotent of a free object. Do this for both source and
target. An old morphism between the two desired summands extends by
zero on their complements to a horizontal morphism between the free
objects. The free Hom bijection, followed by the two idempotent
corners, gives a unique new morphism. This proves full faithfulness
for all finite projectives.

Every image has quotient in $\add X$. Conversely, let
$\sigma_N(Y)\in\add X$. Splitting an idempotent of a finite power of
$X$ identifies this quotient with the object corresponding to a
finite projective $S$-module $Q$ under
$Q\mapsto P\otimes_SQ$. Choose a projective complement $Q'$ making
$Q\oplus Q'$ free. Density of $\sigma_N$ provides an old lift of
the quotient object corresponding to $Q'$. Adjoin this lift to $Y$
and transport its section along the quotient isomorphism to a power
of $X$. The resulting free object comes from $\xi_X$, by its
pullback definition. The projection onto $Y$ is horizontal; free
full faithfulness lifts it to an actual horizontal idempotent.
Splitting that idempotent gives a preimage of $Y$. This proves the
asserted exact essential image.

Full faithfulness identifies the complete endomorphism rings. Since
both categories split idempotents, it also preserves and reflects
indecomposability. The height bound consequently applies to every
new indecomposable.
\end{proof}

\subsection{The elementary coefficient cases}

Call a pair over a finite semisimple $\kappa$-algebra \emph{elementary}
if its kernel is zero or a simple bimodule. A polynomial object of
such a pair means a finite projective module over $R_0[t]$ with a
section of the pair extended to $\kappa[t]$.

\begin{proposition}\label{fs:elementary-dichotomy}
Every elementary pair has one of the following two properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Its category has finitely many indecomposable isomorphism
classes. It is realized, on the original underlying $R_0$-modules
and on all maps, as the finite module category of a finite
$\kappa$-algebra $H_0$ with $H_0/J(H_0)=R_0$.
\item There is a fixed polynomial object and an integer $q\ge1$
such that, for every $n\ge1$, multiplication by $t^q$ on its
specialization modulo $t^n$ is central in the entire ordinary
endomorphism ring and has nilpotence index $\lceil n/q\rceil$.
\end{enumerate}
The second property occurs for every nonzero one-vertex kernel and
for two-vertex kernels whose fields are incomparable, or nested of
degree at least four. The finite cases are the zero kernel and the
two-vertex nested degrees one, two, and three.
\end{proposition}

We prove the proposition in several explicit steps.

\begin{lemma}\label{fs:elementary-forms}
After a constant Morita equivalence and omission of inactive
semisimple factors, a nonzero elementary pair has one of these forms:
\begin{enumerate}[label=\textup{(\alph*)}]
\item Two fields $K,D$, finite purely inseparable over $\kappa$, with
compositum $F=KD$. Objects are matrices
$\gamma\in\Mat_{a\times b}(F)$, and every morphism from $\gamma$ to
$\gamma'$ is a pair
\begin{equation}\label{fs:two-field-equation}
 P\gamma=\gamma'Q,\qquad
 P\in\Mat_{a'\times a}(K),\quad
 Q\in\Mat_{b'\times b}(D).
\end{equation}
\item A finite purely inseparable field $D/\kappa$ and a
$\kappa$-derivation $\delta:D\to D$. On a finite $D$-space $V$, an
object is an additive operator $\nabla$ satisfying
\[
 \nabla(av)=a\nabla(v)+\delta(a)v.
\]
Every morphism is a $D$-linear map commuting with these operators.
\end{enumerate}
The Morita equivalence is defined over $\kappa[t]$ by the same
projectives and preserves multiplication by $t$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:division-fields} says that the division factors of
$R_0$ are finite purely inseparable fields. Choose one primitive
idempotent in each simple matrix block, and let their sum be $e$.
Then $e$ is full. The multiplication maps
\[
 R_0e\otimes_{eR_0e}eR_0\longrightarrow R_0,
 \qquad
 R_0e\otimes_{eR_0e}eE_0e\longrightarrow E_0e
\]
are the Morita identifications. For example, choose
$r_\nu,s_\nu\in R_0$ with $\sum_\nu r_\nu e s_\nu=1$;
the inverse for the first map sends
$r$ to $\sum_\nu r r_\nu e\otimes e s_\nu$, and the inverse for the
second sends $x$ to $\sum_\nu r_\nu e\otimes e s_\nu x$.
The tensor identities identify sections on $P$ with sections on
$eP$ for the pair $(eR_0e,eE_0e)$; the inverse tensors with $R_0e$.
They identify all horizontal maps. The displayed inverse identities
hold after adjoining $t$, so the assertion for polynomial objects
also follows. Simplicity of the kernel is preserved by these
bimodule equivalences.

We may therefore work with a product of fields. A simple bimodule
has one ordered pair of supporting vertices. Embed the two fields
$K,D$ in an algebraic closure of $\kappa$, using uniqueness of purely
inseparable embeddings. The algebra $K\otimes_\kappa D$ is local
with simple quotient $F=KD$. To prove this in positive
characteristic, choose a common $p$-power $q$ for which
$K^q,D^q\subseteq\kappa$. For
$x=\sum_i a_i\otimes b_i$, its $q$th power is
$\sum_i a_i^q\otimes b_i^q\in\kappa$. The multiplication map to
$F$ is surjective: its image is a finite dimensional subalgebra of
a field containing $K,D$, hence is a field and equals their
compositum. Its kernel consists of nilpotents, and every element
outside the kernel has a nonzero $q$th power in $\kappa$ and is
invertible. This proves the assertion. In characteristic zero both
fields equal $\kappa$. Thus the simple coefficient bimodule is
exactly $F$; for a single vertex it is the regular $D$-bimodule.

Choose a right splitting $u$ of the elementary pair and normalize
the vertex idempotents as in Lemma~\ref{fs:simple-quotient}. If the
supporting vertices are distinct, the derivation at each diagonal
field takes values in the corresponding diagonal kernel corner,
which is zero. The derivation therefore vanishes. A section is the
identity section plus a map into the single coefficient bimodule.
Writing its matrix and naming the row and column fields $K,D$
gives exactly \eqref{fs:two-field-equation}. Every compatible pair
is retained.

At a single vertex the right splitting identifies $E_0$ with
$D\oplus D$, with left action
\begin{equation}\label{fs:left-connection-action}
 a(v,w)=(av,\delta(a)v+aw).
\end{equation}
The derivation rule follows from associativity, and
$\kappa$-centrality gives $\delta(\kappa)=0$. On tensoring with $V$,
a section has coordinates $v\mapsto(v,\nabla v)$. Its $D$-linearity
is precisely the displayed Leibniz rule, and its full morphism
equation is commutation with $\nabla$. Inactive vertices have no
kernel and contribute only their pure semisimple objects.
\end{proof}

\begin{lemma}\label{fs:small-degrees}
The full two-field category is finite when the fields are nested
and the degree of the larger over the smaller is $1$, $2$, or $3$,
in either orientation.
\end{lemma}

\begin{proof}
Let $K\subseteq F$, with $[F:K]=m$. Begin with the category
$\mathcal R_+$ of arbitrary $K$-linear maps
$\phi:U\to V$, where $U$ is a finite $K$-space and $V$ a finite
$F$-space. Maps are all compatible pairs $(s,t)$, with $s$
$K$-linear and $t$ $F$-linear. Write
\[
 \widetilde\phi:F\otimes_KU\longrightarrow V,
 \qquad a\otimes u\longmapsto a\phi(u).
\]
If $\widetilde\phi$ is not surjective, an $F$-complement of its
image is an actual pure $F$-sink summand. Thus a nonzero
indecomposable other than the one-dimensional sink simple has
$\widetilde\phi$ surjective.

Fix a nonzero $K$-linear functional $\ell:F\to K$. The pairing
$\ell(ab)$ is nondegenerate: for $a\ne0$, choose $c$ with
$\ell(c)\ne0$ and take $b=a^{-1}c$. Choose dual bases
$\alpha_i,\beta_i$ with $\ell(\alpha_i\beta_j)=\delta_{ij}$.
For every $F$-space $W$ and $K$-space $U$ there is an adjunction on
the full Hom spaces
\begin{equation}\label{fs:frobenius-adjunction}
 \Hom_F(W,F\otimes_KU)\cong\Hom_K(W,U).
\end{equation}
It sends $j$ to $(\ell\otimes1)j$; its inverse sends $\psi$ to
\begin{equation}\label{fs:frobenius-inverse}
 j_\psi(w)=\sum_i\alpha_i\otimes\psi(\beta_iw).
\end{equation}
For each $c\in F$, applying $(\ell(c\,{-})\otimes1)$ to the
right side gives $\psi(cw)$, by the dual basis identity. These
functionals separate the first tensor factor. They show both that
$j_\psi$ is $F$-linear and that the two displayed maps are inverse.
This argument uses no field trace.

For surjective $\widetilde\phi$, put
$W=\ker\widetilde\phi$, let $j:W\hookrightarrow F\otimes_KU$ be
the inclusion, and set $\psi=(\ell\otimes1)j$. This gives an object
of the reversed category $\mathcal R_-$, whose objects are
$K$-linear maps $\psi:W\to U$ with $W$ an $F$-space. The construction
is an equivalence from the full subcategory with
$\widetilde\phi$ surjective to the full subcategory with
$j_\psi$ injective. The inverse takes
\[
 V=\coker j_\psi,\qquad
 \phi(u)=\text{the class of }1\otimes u.
\]
Indeed, any original commuting pair induces its unique map on
kernels. Conversely, an arbitrary pair $(g,s)$ in the reversed
category satisfies $\psi'g=s\psi$ if and only if
\[
 j'g=(1\otimes s)j,
\]
by \eqref{fs:frobenius-adjunction}. It therefore induces a unique
$F$-linear map on cokernels. These two operations are inverse on
every rectangular Hom. Moreover $\ker j_\psi$ consists exactly of
the $w$ for which $\psi(cw)=0$ for every $c\in F$, and is the
largest $F$-subspace on which $\psi$ vanishes. Splitting an
$F$-complement gives the actual pure $F$-source summand when this
kernel is nonzero.

There is a second full reflection. For a reversed object with
$\psi:W\to U$ surjective as a $K$-linear map, take its ordinary
$K$-linear kernel $Z$ and the inclusion $Z\hookrightarrow W$.
This is an object of $\mathcal R_+$. The inverse takes the
$K$-linear cokernel. Every compatible pair restricts uniquely to
the kernel and descends uniquely to the cokernel, giving inverse
bijections on all Hom groups. If $\psi$ is not surjective, a
$K$-complement of its image is an actual pure $K$-sink summand.
Failure of injectivity in the inverse direction likewise splits a
pure $K$-source summand. These two reflections thus preserve
nonzero indecomposables whenever the current object is not the
current sink simple.

Write the initial dimensions as
$v=(b,a)^{\mathsf T}=(\dim_KU,\dim_FV)^{\mathsf T}$.
The first reflected $F$-dimension is $b-a$, and the second reflected
$K$-dimension is $m(b-a)-b$. Two consecutive reflections give
\[
 C_mv,\qquad C_m=
 \begin{pmatrix}m-1&-m\\1&-1\end{pmatrix}.
\]
Multiplying these integer matrices gives
\begin{equation}\label{fs:reflection-identities}
 I+C_1+C_1^2=0,\qquad C_2^2=-I,\qquad C_3^3=-I.
\end{equation}
Repeatedly reflect at the current sink, stopping at its simple.
If four reflections were legal for $m=1$, the three nonnegative
vectors $v,C_1v,C_1^2v$ would sum to zero, although $v\ne0$.
For $m=2$, four legal reflections would give $-v$, and for $m=3$,
six would give $-v$. These are impossible dimension vectors.
The stopping time therefore has a bound independent of every
multiplicity. At each stopping time there is only one current sink
simple, and the fixed inverse equivalences recover at most one
initial isomorphism class. Hence $\mathcal R_+$ has only finitely
many indecomposable classes. Starting in $\mathcal R_-$, one first
reflects at its $K$-sink, unless it is already simple, and obtains
the same conclusion.

When the larger field is the row field, the matrix category is
exactly $\mathcal R_+$. When the larger field is the column field,
its matrix is an $F$-linear map $W\to F\otimes_KU$.
The full adjunction \eqref{fs:frobenius-adjunction} identifies this
category, on all objects and maps, with $\mathcal R_-$. This covers
both orientations of the original matrix problem.
\end{proof}

\begin{lemma}\label{fs:incomparable}
Suppose that neither $K$ nor $D$ contains the other. The polynomial
matrix $\gamma(t)=1+ct$, for a suitable $c\in F=KD$, has the second
property of Proposition~\ref{fs:elementary-dichotomy} with $q=1$.
\end{lemma}

\begin{proof}
Put $K_0=K\cap D$. Both $K$ and $D$ are proper subfields of $F$,
so each has $K_0$-dimension at most $[F:K_0]/2$. Since their
intersection has $K_0$-dimension one,
\[
 \dim_{K_0}(K+D)=[K:K_0]+[D:K_0]-1<[F:K_0].
\]
Choose $c\notin K+D$. Then $cK_0\cap(K+D)=0$. The polynomial matrix
$1+ct$ has rank one at both vertices, whose modules are $K[t]$ and
$D[t]$. With the reversed monomial bases after specialization, write
$J_n$ for multiplication by $t$; it is the upper nilpotent Jordan
block of size $n$.

For arbitrary $m,n\ge1$, the entire rectangular morphism equation
between the two specializations is
\begin{equation}\label{fs:incomparable-equation}
 P-Q=c(J_mQ-PJ_n),\qquad
 P\in\Mat_{m\times n}(K),\quad Q\in\Mat_{m\times n}(D).
\end{equation}
The $(i,j)$ entry on the right involves only $Q_{i+1,j}$ and
$P_{i,j-1}$, whose value of row index minus column index is one
larger. Entries outside the rectangle are zero. Induct on decreasing
$i-j$, starting with $i-j=m-1$. At each step the previously determined
entries belong to $K_0$, so the right side belongs to $cK_0$ and the
left side to $K+D$. Both sides must vanish. Thus
\begin{equation}\label{fs:incomparable-all-hom}
 P=Q\in\Mat_{m\times n}(K_0),\qquad J_mP=PJ_n.
\end{equation}
Conversely these conditions satisfy the original equation. In
particular, the complete square endomorphism ring is $K_0[J_n]$.
For the last equality, a map commuting with $J_n$ is determined by
the image of its cyclic vector $e_n$, and every possible image is
obtained by a unique polynomial in $J_n$ of degree less than $n$.
The simultaneous $J_n$ is the actual parameter endomorphism, is
central in this entire ring, and has nilpotence index $n$.
\end{proof}

\begin{lemma}\label{fs:large-nested}
Suppose that $K\subset F$ is finite purely inseparable and
$[F:K]\ge4$. With the larger field as row field, there is a fixed
polynomial matrix of the form $[1,T(t)]$ having the second property
of Proposition~\ref{fs:elementary-dichotomy}, with $q=1$ or $q=2$.
The reversed orientation also has that property.
\end{lemma}

\begin{proof}
Consider first the specialization
\[
 \gamma_n=[I_n,T_n]:K^{2n}\longrightarrow F^n.
\]
An arbitrary rectangular morphism from $n$ to $m$ consists of
$P\in\Mat_{m\times n}(F)$ and four unrestricted blocks
$A,B,C,E\in\Mat_{m\times n}(K)$. The full equation is equivalent to
\begin{equation}\label{fs:nested-full-equations}
 P=A+T_mC,\qquad
 AT_n+T_mCT_n=B+T_mE.
\end{equation}
In particular, the first equation controls every coefficient of
$P$, even when the selected $T_n$ uses a proper intermediate field
of $F$.

Suppose first that $u\in F$ has degree at least four over $K$.
Take $T(t)=u+u^2t$, so $T_n=uI_n+u^2J_n$. The second equation in
\eqref{fs:nested-full-equations} is
\begin{align}\label{fs:high-degree-expansion}
 uA+u^2(AJ_n+C)+u^3(CJ_n+J_mC)+u^4J_mCJ_n
 =B+uE+u^2J_mE.
\end{align}
If the degree of $u$ exceeds four, the five coefficients
$1,u,u^2,u^3,u^4$ are independent. Comparing them gives
\[
 E=A,\quad C=J_mA-AJ_n,\quad J_mC+CJ_n=0,
 \quad B=0,\quad J_mCJ_n=0.
\]
If the degree is four, pure inseparability forces characteristic
two and $u^4=a\in K$. Comparison of $u,u^2,u^3$ gives the same
first three equations, and comparison of constants gives
$B=aJ_mCJ_n$. In both cases the third equation yields the exact
identity
\begin{equation}\label{fs:square-intertwiner}
 0=J_mC+CJ_n
   =J_m(J_mA-AJ_n)+(J_mA-AJ_n)J_n
   =J_m^2A-AJ_n^2.
\end{equation}
It follows for $C$ as well, because
\[
 J_m^2C-CJ_n^2
 =J_m(J_m^2A-AJ_n^2)-(J_m^2A-AJ_n^2)J_n=0.
\]
The block $E=A$ has the same property. The block $B$ is either zero
or $aJ_mCJ_n$, so
$J_m^2B-BJ_n^2=aJ_m(J_m^2C-CJ_n^2)J_n=0$ in the latter case.
Finally $T_m$ commutes with $J_m^2$, and the first equation in
\eqref{fs:nested-full-equations} gives
\[
 J_m^2P-PJ_n^2
 =(J_m^2A-AJ_n^2)+T_m(J_m^2C-CJ_n^2)=0.
\]
Thus every ordinary morphism intertwines the simultaneous square
shifts. For $m=n$, the actual parameter $t^2$ is central in the
complete endomorphism ring, with index $\lceil n/2\rceil$.

Suppose now that no element of $F$ has degree at least four over
$K$. The characteristic must be two or three, and every element
has its $p$th power in $K$: otherwise a purely inseparable element
would have degree at least $p^2\ge4$. Choose $u\notin K$ and then
$v\notin K(u)$. Such a $v$ exists because $[F:K]\ge4$, whereas
$[K(u):K]=p\le3$. The elements $u^iv^j$, $0\le i,j<p$, are
independent over $K$, by the two degree-$p$ field extensions. Take
$T(t)=u+vt$. Equation \eqref{fs:nested-full-equations} becomes
\begin{equation}\label{fs:p-basis-expansion}
 uA+vAJ_n+u^2C+uv(CJ_n+J_mC)+v^2J_mCJ_n
 =B+uE+vJ_mE.
\end{equation}
In characteristic two, comparison of $1,u,v,uv$ gives, respectively,
\[
 B=u^2C+v^2J_mCJ_n,\qquad E=A,\qquad
 AJ_n=J_mA,\qquad CJ_n=J_mC.
\]
Consequently
\[
 J_mB-BJ_n
 =u^2(J_mC-CJ_n)+v^2J_m(J_mC-CJ_n)J_n=0,
\]
and $P=A+(uI_m+vJ_m)C$ also satisfies $J_mP=PJ_n$.
In characteristic three, the six coefficients
$1,u,v,u^2,uv,v^2$ in \eqref{fs:p-basis-expansion} are independent.
Their comparison gives
\[
 B=C=0,\qquad E=A,\qquad AJ_n=J_mA;
\]
the remaining two equations then vanish. Again $P=A$ intertwines
the shifts. Every block of every ordinary morphism therefore
intertwines the simultaneous $J$, and the actual parameter $t$ is
central in every square endomorphism ring, with index $n$.

We explain the reversal of orientation at the level of polynomial
objects and complete Hom spaces. Write the original polynomial map
as $\phi:U\to V$, with $U$ free over $K[t]$ and $V$ free over
$F[t]$. Fix nonzero functionals $\ell:F\to K$ and
$\lambda_K:K\to\kappa$, and put
$\lambda_F=\lambda_K\ell$. Each multiplication pairing is
nondegenerate, and $\lambda_F$ is nonzero because $\ell$ is
surjective. Put
\[
 U^*=\Hom_{K[t]}(U,K[t]),\qquad
 V^*=\Hom_{F[t]}(V,F[t]).
\]
Define the $K[t]$-linear map $\psi:V^*\to U^*$ by
\[
 \psi(\alpha)(u)=\ell\bigl(\alpha(\phi(u))\bigr).
\]
Applying the explicit adjunction
\eqref{fs:frobenius-inverse}, extended over $K[t]$, gives the
reversed polynomial matrix
\[
 j_\psi:V^*\longrightarrow F[t]\otimes_{K[t]}U^*,\qquad
 j_\psi(\alpha)=\sum_i\alpha_i\otimes\psi(\beta_i\alpha).
\]
Both vertex modules are finite free over their fields tensored
with $\kappa[t]$. The multiplication pairings identify $U^*,V^*$
with the respective $\kappa[t]$-duals, and under these
identifications $\psi$ is the ordinary transpose of $\phi$:
\[
 \lambda_K\bigl(\psi(\alpha)(u)\bigr)
   =\lambda_F\bigl(\alpha(\phi(u))\bigr).
\]
The full Hom adjunction then identifies the reversed matrix
equation with this transposed equation. Consequently it reverses
every compatible pair, with inverse provided by double duality.

To check the specialization of this polynomial construction on
all ordinary maps, put $B_n=\kappa[t]/(t^n)$. The functional
\[
 \lambda_n:B_n\longrightarrow\kappa,
 \qquad \sum_{j=0}^{n-1}a_jt^j\longmapsto a_{n-1}
\]
has a nondegenerate multiplication pairing: a nonzero polynomial
can be multiplied by a power of $t$ to make its first nonzero
coefficient the coefficient of $t^{n-1}$. For every finite free
$B_n$-module $V_n$, it gives an isomorphism
\begin{equation}\label{fs:polynomial-duality}
 \Hom_{B_n}(V_n,B_n)\xrightarrow{\ \lambda_n\circ(-)\ }
 \Hom_\kappa(V_n,\kappa).
\end{equation}
Injectivity follows from the nondegenerate pairing by multiplying
an argument by an appropriate element of $B_n$; both sides have
the same $\kappa$-dimension. This isomorphism respects all the
structure actions and multiplication by $t$. Finite freeness also
identifies its source with the specialization of the polynomial
dual. The specialized reversed object is therefore isomorphic to
the ordinary $\kappa$-dual object. After this object identification,
ordinary duality gives the anti-isomorphism of entire endomorphism
rings.
The parameter power corresponds to its ordinary dual, so both its
centrality and its nilpotence index are preserved. This proves the
reversed case.
\end{proof}

\begin{lemma}\label{fs:one-corner}
Every nonzero one-vertex elementary pair has a polynomial object
with the second property of Proposition~\ref{fs:elementary-dichotomy}.
One can take $q=[D:\kappa]$ in positive characteristic and $q=1$
in characteristic zero.
\end{lemma}

\begin{proof}
Use the actual left action \eqref{fs:left-connection-action}.
On the rank-one module $D[t]$, extend $\delta$ to the coefficients,
with $\delta(t)=0$, and put
\[
 \nabla(p)=\delta(p)+tp.
\]
The identity $\nabla(ap)=a\nabla(p)+\delta(a)p$ proves directly
that $p\mapsto(p,\nabla p)$ is a $D[t]$-linear section for that left
action. Its specialization at $t^n=0$ has
$\nabla_n=\delta+J_n$. An arbitrary ordinary $D$-linear rectangular
matrix $P$ from size $n$ to size $m$ is horizontal exactly when
\begin{equation}\label{fs:derivation-equation}
 \delta(P)=PJ_n-J_mP.
\end{equation}

Let the minimal polynomial of the $\kappa$-linear operator
$\delta:D\to D$ be $T^eg(T)$ with $g(0)\ne0$. Since
$\delta(1)=0$, we have $1\le e\le[D:\kappa]$. On rectangular
matrices put $S(P)=J_mP-PJ_n$. Its left and right multiplication
operators commute, and $S^{m+n-1}=0$: each term in the binomial
expansion has at least $m$ left factors or $n$ right factors.
Entrywise $\delta$ commutes with $S$, because the shifts have only
zero and one as entries. Equation \eqref{fs:derivation-equation}
therefore gives
\[
 0=\delta^eg(\delta)P=(-S)^eg(-S)P.
\]
The operator $g(-S)$ is a nonzero scalar plus a nilpotent, and its
inverse is a polynomial in $S$. Thus $S^eP=0$.

In characteristic $p>0$, the degree $q=[D:\kappa]$ is a $p$-power
and $q\ge e$. The commuting left and right multiplication
operators consequently give
\[
 0=S^q(P)=J_m^qP-PJ_n^q.
\]
In characteristic zero, $D=\kappa$ and $\delta=0$, so the same
conclusion holds with $q=1$. Multiplication by $t$ is itself an
actual horizontal map of the polynomial section. Hence its
$q$th power, represented after specialization by $J_n^q$, is
central in the entire ordinary endomorphism ring and has index
$\lceil n/q\rceil$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{fs:elementary-dichotomy}]
Lemma~\ref{fs:elementary-forms} lists every nonzero simple kernel.
For two fields, either they are incomparable, or one contains the
other. Lemmas~\ref{fs:incomparable} and \ref{fs:large-nested} give
the required polynomial objects in the incomparable and the
nested degree-at-least-four cases. Lemma~\ref{fs:one-corner}
handles every one-vertex kernel. Constant Morita equivalence
returns each polynomial object to the original coefficient
algebra, preserving projectivity, all ordinary endomorphisms,
and the parameter. Setting every inactive component to zero is
an actual full subcategory, so these computations are unchanged
by those components.

For nested degrees one, two, and three, finite type follows from
Lemma~\ref{fs:small-degrees}, constant Morita equivalence, and the
finitely many inactive pure types. We also need the claimed
realization before Morita reduction. If the kernel is zero, take
$H_0=R_0$. Otherwise the two supporting simple blocks of $R_0$
are distinct. Normalize their central idempotents by the
calculation of Lemma~\ref{fs:simple-quotient}. The derivation on
each diagonal matrix block then takes values in its zero
diagonal kernel corner. It vanishes on every block. Thus the
original pair, before Morita reduction, is bimodule-split:
$E_0=R_0\oplus M_0$.

Put
\[
 B=\Hom_{R_0^{\op}}(M_0,R_0),\qquad
 (a f b)(m)=a f(bm).
\]
The support of $B$ is the reverse ordered pair of distinct blocks,
so $B\otimes_{R_0}B=0$. Let $H_0=R_0\oplus B$ with square-zero
ideal $B$. A section is the identity section plus an $R_0$-linear
map $\nu:P\to M_0\otimes_{R_0}P$. It determines the $B$-action by
\[
 f\cdot p=\sum_j f(m_j)p_j
 \quad\text{when }\nu(p)=\sum_jm_j\otimes p_j.
\]
Right $R_0$-linearity of $f$ makes this well-defined on the tensor
product, and left $R_0$-linearity of $\nu$ makes it balanced in
$B\otimes_{R_0}P$. Conversely, take a right dual basis
$m_j,f_j$ of the finite projective right module $M_0$, so that
$m=\sum_jm_jf_j(m)$. A $B$-action gives
\[
 \nu(p)=\sum_jm_j\otimes(f_j\cdot p).
\]
For $a\in R_0$, right linearity and the dual basis identity give
\[
 f_j a=\sum_k f_j(am_k)f_k.
\]
Consequently
\[
 \nu(ap)=\sum_{j,k}m_j\otimes f_j(am_k)(f_kp)
        =\sum_k am_k\otimes f_kp=a\nu(p).
\]
Moreover $\sum_j f(m_j)f_j=f$ and $\sum_jm_jf_j(m)=m$, so the
two constructions are inverse.
The vanishing $B\otimes_{R_0}B=0$ makes the square-zero relation
automatic. An underlying map preserves $\nu$ if and only if it
commutes with every $f\in B$, so all Hom groups are identified.
Since $R_0$ is semisimple, every finite $H_0$-module has projective
underlying $R_0$-module and is included in this realization.
Finally $B$ is nilpotent and $H_0/B=R_0$ is semisimple, whence
$J(H_0)=B$. This proves the assertion about $H_0$ in all finite
cases.
\end{proof}

\subsection{Lifting the parameter and decreasing the projective top}

\begin{lemma}\label{fs:polynomial-lift}
Let $N$ be a maximal proper subbimodule of the nonzero kernel of
$\xi$, and let
$F=\rho\sigma_N:\mathcal C_\xi\to\mathcal C_{\xi_0}$ be its
elementary quotient. Every polynomial object of $\xi_0$ lifts to
a section on a finite projective $R[t]$-module. Its specialization
modulo $t^n$ is an actual object $X_n$ of $\mathcal C_\xi$, and
multiplication by $t$ is an actual horizontal endomorphism whose
image is the elementary parameter. Consequently, alternative
\textup{(ii)} of Proposition~\ref{fs:elementary-dichotomy} is
incompatible with a uniform bound on the ordinary endomorphism
Loewy lengths of all indecomposables of $\mathcal C_\xi$.
\end{lemma}

\begin{proof}
Put $I=J(R)[t]\subset R[t]$, and choose $s$ with $J(R)^s=0$.
Then $I^s=0$ and $R[t]/I=R_0[t]$. Lift a defining idempotent of
the polynomial module $P_0$ through $I$ by the formula preceding
Lemma~\ref{fs:simple-quotient}. This gives a finite projective
$R[t]$-module $P$ with $P/IP\cong P_0$.

The elementary middle term $E_0$ is an actual quotient of $E$.
Right exactness of tensor products therefore gives a surjection
\[
 E[t]\otimes_{R[t]}P\longrightarrow
 E_0[t]\otimes_{R_0[t]}P_0.
\]
Projectivity of $P$ lifts the elementary section, precomposed
with $P\to P_0$, to a map $h:P\to E[t]\otimes_{R[t]}P$.
Its anchor $a=(\pi\otimes1)h$ induces the identity on $P/IP$.
Thus $(a-1)P\subseteq IP$, and $R[t]$-linearity implies
$(a-1)^s=0$. The finite geometric series gives $a^{-1}$.
The map
\begin{equation}\label{fs:anchor-correction}
 \eta=ha^{-1}
\end{equation}
is an actual section and still reduces to the prescribed
elementary section.

For each $n$, set $P_n=P/t^nP$. Specializing the defining
idempotent exhibits $P_n$ as a summand of a finite free
$R[t]/(t^n)$-module. Since $R[t]/(t^n)$ is finite free over $R$,
$P_n$ is a finite projective $R$-module. Specializing the identity
$(\pi\otimes1)\eta=1$ gives a section on $P_n$, and hence an
object $X_n$. The identifications of its underlying top and
section with the elementary specialization are the quotient
identities
\[
 P_n/J(R)P_n\cong P_0/t^nP_0,
 \qquad F(X_n)\cong(P_0,\eta_0)/(t^n).
\]
These statements follow from the specialized idempotent and
section identities. Since
$\eta$ is $R[t]$-linear, multiplication by $t$, and therefore
by every $t^q$, is horizontal on $X_n$.

Suppose now that the elementary polynomial object is from
alternative~(ii), with its fixed integer $q$. Let $u_n$ be the
actual endomorphism given by $t^q$ on $X_n$. Its image $z_n$ is
central in the entire elementary endomorphism ring and has index
$r_n=\lceil n/q\rceil$. In particular it is central in the
actual image
\[
 B_n=\im\bigl(\End_{\mathcal C_\xi}(X_n)
                   \longrightarrow\End_{\mathcal C_{\xi_0}}(F X_n)\bigr)
\]
of the whole ordinary endomorphism ring. Lemma~\ref{lem:central-corner}
therefore selects an actual indecomposable summand of $X_n$ whose
ordinary endomorphism ring has Loewy length at least $r_n$.
Taking $n=qH+1$ contradicts the proposed bound $H$.
\end{proof}

\begin{lemma}\label{fs:rank-one-commutant}
Let $H_0$ be a $\kappa$-algebra acting on a nonzero finite
$\kappa$-space $W$. Suppose that its full commutant
$L=\End_{H_0}(W)$ is a division ring and that $W$, with the
evaluation action of $L$, has dimension one over $L$. Then $W$
is a simple $H_0$-module.
\end{lemma}

\begin{proof}
Let $K$ be the image of $H_0$ in $\End_\kappa(W)$. The two actions
commute, so
\[
 K\subseteq\End_L(W)\cong L^{\op}.
\]
It follows that $K$ has no zero divisors. It is a finite dimensional
$\kappa$-algebra. For $0\ne k\in K$, multiplication by $k$ on $K$
is injective, hence surjective; its inverse therefore belongs to
$K$. Thus $K$ is a division ring. If $r=\dim_K W$, then
\[
 L=\End_{H_0}(W)=\End_K(W)\cong\Mat_r(K^{\op}).
\]
Since $L$ is a division ring, $r=1$. This says exactly that $W$
is simple for the image of $H_0$, and therefore for $H_0$ itself.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed-shape}]
If infinitely many object classes have bounded projective-top
dimension, then infinitely many indecomposable classes have that
bound. Otherwise a finite indecomposable list, with each
multiplicity bounded by $d$, would give only finitely many direct
sums. By passing to an infinite subfamily, the top dimension can
be taken to be one fixed positive integer $d$.

Fix $O$ and $H$. Among all pairs satisfying the asserted uniform
bound and admitting such an infinite family of indecomposables,
choose one for which
\begin{equation}\label{fs:descent-measure}
 (d,\ell_O M)
\end{equation}
is lexicographically minimal. This is a well-founded choice:
first minimize the positive integer $d$, then the nonnegative
integer $\ell_OM$. Its kernel is nonzero, since a zero-kernel
pair has its unique section on each projective and only finitely
many indecomposable projective types. Choose a maximal proper
subbimodule $N\subsetneq M$; finite $O$-length ensures its
existence.

Apply Lemma~\ref{fs:simple-quotient} to $\xi_N$. Its elementary
quotient cannot satisfy alternative~(ii), by
Lemma~\ref{fs:polynomial-lift}. Proposition~\ref{fs:elementary-dichotomy}
therefore gives a finite elementary category, and
Lemma~\ref{fs:simple-quotient} gives finitely many indecomposable
types in $\mathcal C_{\xi_N}$. There are only finitely many
subsets of this list. Choose an infinite subfamily of the original
objects whose quotient decompositions have the same nonempty
support $X_1,\ldots,X_r$, and put
\[
 X=\bigoplus_{i=1}^rX_i,\qquad
 X_i=(P_i,\eta_i),\qquad
 P=\bigoplus_iP_i,\qquad
 S=\End_{\mathcal C_{\xi_N}}(X)^{\op}.
\]
Each supported type is included once. Write
\[
 E_i=\End_{\mathcal C_{\xi_N}}(X_i),\quad
 L_i=E_i/J(E_i),\quad W_i=P_i/J(R)P_i,
 \qquad l_i=\dim_\kappa L_i,\quad w_i=\dim_\kappa W_i.
\]
The ring $E_i$ is local, and $W_i\ne0$. Every $E_i$-submodule of
$W_i$ is a $\kappa$-subspace: a scalar in $\kappa$ can be realized
by any lift in $O$, and different lifts differ by an element of
$\mathfrak m$, which annihilates $W_i$. A composition series as
an $E_i$-module consequently gives the exact dimension formula
\begin{equation}\label{fs:weighted-top}
 w_i=m_i l_i,\qquad m_i\in\mathbb Z_{\ge1}.
\end{equation}
Indeed, the unique simple left $E_i$-module is the regular simple
module of its division quotient $L_i$.

By Lemma~\ref{fs:fixing}, the infinite family has preimages in
$\mathcal C_{\xi_X}$, all indecomposable and pairwise
nonisomorphic. Every indecomposable in that whole new category
still satisfies the same bound $H$. Since the $X_i$ are pairwise
nonisomorphic, the semisimple quotient of $S$ is
$\prod_iL_i^{\op}$. Denote its corresponding primitive projective
types by $Se_i$. For each selected object its new underlying
projective has the form
\[
 Q=\bigoplus_i(Se_i)^{a_i},\qquad a_i\ge1,
\]
because precisely these types occur in its quotient support.
Evaluation identifies $P\otimes_SSe_i$ with $P_i$. Therefore its
new and old ordinary top dimensions satisfy
\begin{equation}\label{fs:top-comparison}
 d_{\mathrm{new}}=\sum_i a_i l_i
       \le\sum_i a_i w_i=d.
\end{equation}
Select an infinite subfamily with one fixed new dimension, which
is possible since it lies in $\{1,\ldots,d\}$. If this dimension
is less than $d$, \eqref{fs:descent-measure} has strictly
decreased, contradicting its choice.

If equality holds in \eqref{fs:top-comparison}, positivity of
every $a_i$ and \eqref{fs:weighted-top} force $w_i=l_i$
for every $i$. Thus $W_i$
is a simple $E_i$-module, with action kernel $J(E_i)$. Let $Z_i$
be the elementary image of $X_i$. Fullness of the radical
quotient identifies $\End(Z_i)$ with the complete image of $E_i$
acting on $W_i$. Hence
\[
 \End(Z_i)=L_i,\qquad \dim_{L_i}W_i=1.
\]
Use the algebra $H_0$ of the finite elementary alternative in
Proposition~\ref{fs:elementary-dichotomy}, on the original
underlying $R/J(R)$-modules, before Morita reduction.
Lemma~\ref{fs:rank-one-commutant} makes each $W_i$ a simple
$H_0$-module.

The elementary objects $Z_i$ are still pairwise nonisomorphic,
by the isomorphism reflection in
Lemma~\ref{fs:simple-quotient}. Since $H_0/J(H_0)=R/J(R)$,
its distinct simple modules restrict to distinct simple
$R/J(R)$-modules. Thus the $W_i$ are distinct simple tops.
Each $P_i$ is the corresponding indecomposable projective
cover. Choose one primitive idempotent for each of these
projective types in a decomposition of the regular $R$-module.
Their sum is an actual idempotent $e$, with $P\cong Re$.
Consequently the new kernel is
\begin{equation}\label{fs:kernel-decrease}
 M_X=\Hom_R(P,N\otimes_RP)
 \cong\Hom_R(Re,Ne)\cong eNe.
\end{equation}
Here $N\otimes_RRe\to Ne$ sends $n\otimes re$ to $nre$,
with inverse $ne\mapsto n\otimes e$, and the final isomorphism
evaluates a map at $e$. The projection $n\mapsto ene$ makes
$eNe$ an $O$-module direct summand of $N$. Therefore
\[
 \ell_OM_X\le\ell_ON<\ell_OM.
\]
The first coordinate of \eqref{fs:descent-measure} is unchanged
and its second coordinate has strictly decreased. This is the
remaining contradiction to minimality. The infinite family
cannot exist, proving the theorem.
\end{proof}

\subsection{The consequence for original module length}

\begin{corollary}\label{cor:bounded-length}
Let $A$ be a finite $O$-algebra. If
$\LL\End_A(M)\le H$ for every nonzero indecomposable finite
$A$-module $M$, then, for every $b\ge0$, there are only finitely
many isomorphism classes of finite $A$-modules of $O$-length at
most $b$.
\end{corollary}

\begin{proof}
Let $J_A=J(A)$ and choose $s\ge1$ with $J_A^s=0$. Consider the
category of all radical maps
\[
 f:P_1\longrightarrow P_0,\qquad \im f\subseteq J_AP_0,
\]
between finite projective left $A$-modules, with all commuting
squares as morphisms. It is a lift-pair category. In fact, put
$R=A\times A$, with components indexed by $1,0$, and take the
$R$-bimodule $M$ whose only nonzero corner is
$e_1Me_0=J_A$. Use the split pair
$0\to M\to R\oplus M\to R\to0$. Its section on
$P=P_1\oplus P_0$ is the identity section plus
$P_1\to J_A\otimes_AP_0$. The multiplication map
$J_A\otimes_AP_0\to J_AP_0$ is an isomorphism, because $P_0$
is flat and it is the inclusion obtained by tensoring
$0\to J_A\to A$. The section equation is thus exactly the
commuting-square equation, with no restriction on its maps.

Take a minimal projective presentation $f:P_1\to P_0$ of a
module $M'$. Thus $P_0\twoheadrightarrow M'$ is a projective
cover and $P_1\twoheadrightarrow\ker(P_0\to M')$ is a
projective cover. In particular
\[
 \im f\subseteq J_AP_0,\qquad \ker f\subseteq J_AP_1.
\]
Every homomorphism between two cokernels lifts to a commuting
square: first lift the map from $P_0$ by its projectivity, and
then lift its restriction to the image of $f$ by projectivity
of $P_1$. In particular the map on whole endomorphism rings
\begin{equation}\label{fs:presentation-end}
 \End(f)\longrightarrow\End_A(M')
\end{equation}
is surjective.

Its entire kernel has a nilpotence exponent independent of the
presentation. For a kernel square $(a_1,a_0)$, projectivity of
$P_0$ gives $b:P_0\to P_1$ with $a_0=fb$. The square equation
then gives
\[
 f(a_1-bf)=0.
\]
The image of $a_0$ is contained in $J_AP_0$. The image of $bf$
is contained in $J_AP_1$, since $b$ is $A$-linear; the image of
$a_1-bf$ is contained in $\ker f\subseteq J_AP_1$. Thus both
components of every kernel square have radical image. For a
cokernel-zero square from $f:P_1\to P_0$ to
$f':P'_1\to P'_0$, choose $b:P_0\to P'_1$ with $a_0=f'b$.
Then $f'(a_1-bf)=0$, so
$a_0(P_0)\subseteq J_AP'_0$ and
$a_1(P_1)\subseteq J_AP'_1$.
Each factor of a composable string sends $J_A^r$ times its source
into $J_A^{r+1}$ times its target. Thus every product of $s$ such
rectangular kernel squares is zero.
Lemma~\ref{lem:nilpotent-comparison} now gives
\begin{equation}\label{fs:presentation-height}
 \LL\End(f)\le s\,\LL\End_A(M'),
\end{equation}
and says that this minimal presentation is indecomposable
exactly when its nonzero cokernel is indecomposable.

For any radical map $f:P_1\to P_0$, its cokernel map is a
projective cover, since its kernel lies in $J_AP_0$. Let
$p:Q\twoheadrightarrow\im f$ be a minimal projective cover.
Projectivity of $P_1$ lifts its surjection onto $\im f$ to a map
$a:P_1\to Q$. Since $pa$ is surjective and $\ker p$ is
superfluous, $a$ is surjective. It splits by projectivity of
$Q$, giving $P_1\cong Q\oplus Q'$ and
$f\cong(p,0)$. Consequently every radical map is the direct sum
of the minimal presentation of its cokernel and a pure object
$Q'\to0$. The indecomposable pure objects come from the finite
indecomposable projective list. If $Q'=Ae$ is one of them, its
endomorphism ring is $(eAe)^{\op}$, whose radical is $eJ_Ae$;
the latter is nilpotent of exponent at most $s$, and its quotient
is the division endomorphism ring of the simple top. Thus every
indecomposable object of the full radical-map category has
ordinary endomorphism Loewy length at most $sH$.

Finally suppose that $\ell_O M'\le b$, and put $a=\ell_OA$.
The top of its projective cover $P_0$ is the top of $M'$, so
\[
 \dim_\kappa(P_0/J_AP_0)\le b.
\]
Each indecomposable projective is a summand of $A$ and has a
nonzero top. Hence at most $b$ indecomposable projective
summands occur, counted with multiplicity, and
$\ell_OP_0\le ab$. Its syzygy $\im f$ has $O$-length at most
$ab$. The top of the projective cover $P_1$ of this syzygy
therefore has $\kappa$-dimension at most $ab$. The total
projective-top dimension of the minimal presentation is bounded
by
\[
 \dim_\kappa(P_1/J_AP_1)
 +\dim_\kappa(P_0/J_AP_0)\le(a+1)b.
\]
Theorem~\ref{thm:fixed-shape}, applied to the displayed split
lift pair and the bound $sH$, gives finitely many such
presentations. Isomorphic presentations have isomorphic
cokernels, proving the corollary.
\end{proof}

\section{Constant and twisted connections}\label{sec:connections}

The connection categories used below contain all finite projective objects
and all horizontal maps.  We first establish two algebraic facts about
these categories, then prove the finiteness statement over a field of
constants, and finally pass to the coefficient derivations.

\subsection{Right projective connections}

Let $O$ be a commutative Artin ring, let $R$ be a finite $O$-algebra,
let $M$ be a finite $O$-central $R$--$R$-bimodule, and let
$d:R\longrightarrow M$ be an $O$-linear derivation.  A right
$d$-connection is a finite projective right $R$-module $P$, together
with an $O$-linear map
\[
 \nabla:P\longrightarrow P\otimes_R M,
 \qquad
 \nabla(pr)=\nabla(p)r+p\otimes d(r).
\]
A morphism $F:(P,\nabla)\longrightarrow(P',\nabla')$ is any
$R$-linear map satisfying
\[
 \nabla'F=(F\otimes1_M)\nabla.
\]
We write $\operatorname{Conn}(R,M,d)$ for this category.  On $R^n$,
written as a column module, write $\nabla=d^{(n)}-T$, where
$T\in\Mat_n(M)$.  For an $m\times n$ matrix $F$, the entire
morphism condition is then
\begin{equation}\label{conn:horizontal}
 d(F)+FT-T'F=0.
\end{equation}
All products are compositions in the displayed order.

Every projective right module admits a connection.  Indeed, if
$P=eR^n$, the map $p\mapsto e\,d^{(n)}(p)$ has the required
Leibniz rule.  The difference of any two connections on $P$ is an
$R$-linear map $P\to P\otimes_RM$.  A connection on a projective
complement of $P$ therefore makes $(P,\nabla)$ an actual summand of
a free connection.  Conversely, the image of a horizontal idempotent
inherits the connection, and its inclusion and projection are
horizontal.  Thus the category just defined is the idempotent
completion of the free matrix category \eqref{conn:horizontal}.
In particular, a right corner is $eR$.

It is useful to normalize an origin on a prescribed complete set of
orthogonal idempotents $e_1,\ldots,e_s$.  Put
\[
 a=\sum_i d(e_i)e_i,
 \qquad d'(r)=d(r)+ra-ar.
\]
Differentiating $e_ie_j=0$ for $i\ne j$, and $e_i^2=e_i$, gives
$ae_i-e_ia=d(e_i)$, so $d'(e_i)=0$.  On free frames the change
\begin{equation}\label{conn:origin}
 (d,T)\longmapsto(d',T-aI)
\end{equation}
preserves \eqref{conn:horizontal} term by term and leaves every
morphism unchanged.  It extends to the projective completions.
When $d(e_i)=0$, all frames on
$P=\bigoplus_i(e_iR)^{n_i}$ and all maps between two such modules
are the corresponding corner matrices in $M$ and $R$.

\begin{lemma}[Comparison with left lift pairs]\label{conn:left-right}
Let $0\to M\to E\xrightarrow{\pi}R\to0$ be an $O$-central
lift pair as in Section~\ref{sec:fixed-shape}.  Choose $e\in E$
with $\pi(e)=1$, and put $d_L(r)=re-er$.  Under the covariant
identification of left $R$-modules with right $R^{\op}$-modules,
the category of projective sections of this lift pair becomes
\[
 \operatorname{Conn}(R^{\op},M^{\op},-d_L^{\op}).
\]
This identification preserves all morphisms, their composition,
projective multiplicities, and projective-top dimensions.
\end{lemma}

\begin{proof}
Put $B=R^{\op}$ and let $p\cdot r^{\op}=rp$.  The opposite
bimodule has actions
\[
 b^{\op}m^{\op}a^{\op}=(amb)^{\op}.
\]
The natural map
\[
 \tau:E\otimes_RP\longrightarrow P\otimes_BE^{\op},
 \qquad x\otimes p\longmapsto p\otimes x^{\op}
\]
is balanced: $p\otimes(xr)^{\op}=(rp)\otimes x^{\op}$.
It is bijective, and
\[
 \tau(1_E\otimes F)=(F\otimes1_{E^{\op}})\tau
\]
for every left $R$-linear map $F$.  Consequently it transports
sections and every horizontal map, without changing the additive
map or the order of composition.

For the sign, on free modules write
\[
 \eta(p_j)=e\otimes p_j+\sum_i t_{ij}\otimes p_i,
 \qquad F(p_j)=\sum_i f_{ij}p_i'.
\]
The left section equation has coefficient
\[
 d_L(f_{\ell j})+\sum_i f_{ij}t'_{\ell i}
                         -\sum_i t_{ij}f_{\ell i}=0.
\]
Taking coefficient opposites gives
\[
 d_L^{\op}(\widehat F)+T'\widehat F-\widehat F T=0,
 \qquad \widehat F=(f_{ij}^{\op}),
\]
which is \eqref{conn:horizontal} for $d=-d_L^{\op}$.
The tensor map already covers arbitrary projective summands.
Also $J(R^{\op})=J(R)^{\op}$, so the underlying top is the
same $O$-module.

Conversely, given the right data $(B,M,d)$, form
\begin{equation}\label{conn:extension-bimodule}
 E_d=B\oplus M,\qquad
 b(v,m)=(bv,bm+d(b)v),\qquad
 (v,m)c=(vc,mc).
\end{equation}
Leibniz proves the associativity of the left action, and the two
actions commute.  Projection onto $B$ is a bimodule epimorphism.
For its opposite left lift pair the element $(1,0)^{\op}$ has
derivation $d_L=-d^{\op}$.  The displayed tensor flip therefore
recovers the given right category, including its ordinary
endomorphism rings.
\end{proof}

\begin{lemma}[Matrix absorption over an Artin base]\label{conn:absorption}
If $d(J(R))=M$, then, for every $n\geq1$ and
$T\in\Mat_n(M)$, there exists
\begin{equation}\label{conn:absorbing-gauge}
 g\in1+\Mat_n(J(R))\quad\text{such that}\quad d(g)=Tg.
\end{equation}
Writing $S=\ker d$, one has
\[
 S\twoheadrightarrow R/J(R),\qquad
 J(S)=S\cap J(R),\qquad
 \operatorname{Conn}(R,M,d)\simeq\proj S,
\]
where $\proj S$ denotes finite projective right $S$-modules.
\end{lemma}

\begin{proof}
Put $J=J(R)$.  We induct on $\ell_O(M)$.  For $M=0$ take
$g=1$.  Otherwise choose a maximal proper subbimodule $M_1$ and
put $L=M/M_1$.  The subbimodules $JL$ and $LJ$ vanish: if, for
example, $JL=L$, iteration would give $J^qL=L$ for $J^q=0$.
Let $d_L:R\to L$ be the quotient derivation, and put
$R_1=\ker d_L$.  Because $d_L(J)=L$, subtraction of a suitable
element of $J$ shows that $R_1\to R/J$ is onto.  Its kernel is
nilpotent, and hence
\begin{equation}\label{conn:smaller-radical}
 J(R_1)=R_1\cap J,
 \qquad d(J(R_1))=M_1.
\end{equation}
For the second equality, lift $m\in M_1$ to $j\in J$ with
$d(j)=m$; then $d_L(j)=0$.  The algebra $R_1$ contains the image
of $O$ since $d(o1)=0$, and it is finite over $O$.

Choose $H\in\Mat_n(J)$ entrywise with $d_L(H)=-\overline T$.
For $F=1+H$ set
\[
 T_1=(d(F)+FT)F^{-1}.
\]
If $J^q=0$, then $\Mat_n(J)^q=0$ and
$F^{-1}=\sum_{a=0}^{q-1}(-H)^a$.  The exponent $q$ is
independent of $n$.  Since $JL=LJ=0$, reduction to $L$ gives
$\overline{T_1}=d_L(H)+\overline T=0$.
Apply induction to $(R_1,M_1,d|_{R_1})$ to obtain
$g_1\in1+\Mat_n(J(R_1))$ with $d(g_1)=T_1g_1$.
Then $g=F^{-1}g_1$ satisfies
\[
 \begin{aligned}
 d(g)
 &=-F^{-1}d(F)F^{-1}g_1+F^{-1}d(g_1)\\
 &=-F^{-1}d(F)F^{-1}g_1
   +F^{-1}(d(F)+FT)F^{-1}g_1
 =Tg.
 \end{aligned}
\]

For any $r\in R$, choose $j\in J$ with $d(j)=d(r)$.
Then $r-j\in S$, proving $S\to R/J$ is onto, with nilpotent
kernel $S\cap J$; this proves the radical equality.  Equation
\eqref{conn:absorbing-gauge} is an isomorphism from the zero frame
to $T$.  Between zero frames every rectangular morphism is a
matrix over $S$.  Passing to actual idempotent summands therefore
gives the asserted equivalence.  More explicitly, idempotents
lift inside $S$ along $S\to R/J$; if $e\in S$ is such an
idempotent, then
\[
 d(eJe)=eMe,\qquad J(eRe)=eJe.
\]
Thus the statement includes all right projective corners.
\end{proof}

\subsection{Central targets and bounded endomorphism length}

We use the height $h(\mathcal A)$ defined in
Section~\ref{sec:preliminaries}, always with the full ordinary
endomorphism rings, and assign value $0$ to a category with no
nonzero objects.

\begin{lemma}[The local necessary condition]\label{conn:local-height}
Let $\kappa$ be a separably closed field, let $A$ be a finite
local $\kappa$-algebra, and let $M$ be a finite
$\kappa$-central $A$-bimodule.  For any $\kappa$-derivation
$\partial:A\to M$,
\[
 h(\operatorname{Conn}(A,M,\partial))<\infty
 \quad\Longrightarrow\quad \partial(J(A))=M.
\]
\end{lemma}

\begin{proof}
Write $J=J(A)$ and $F=A/J$.  By Lemma~\ref{lem:division-fields},
$F/\kappa$ is a finite purely inseparable field extension.
Take a simple quotient bimodule $L=M/M_1$.  As in
Lemma~\ref{conn:absorption}, $JL=LJ=0$.  The multiplication
map $F\otimes_\kappa F\to F$ has nilpotent kernel: in positive
characteristic its kernel is generated by the finitely many
elements $a\otimes1-1\otimes a$, each killed by a sufficiently
large $p$-power.  Its quotient is a field.  Hence its unique
simple module is $F$, and $L$ is the standard $F$-bimodule.

The restriction $\partial_L|_J$ is a bimodule map, so its image
is either $0$ or $L$.  Suppose first that it is $0$.
Then $\partial_L$ induces a $\kappa$-derivation
$\eta:F\to F$.  Choose $u\in M$ mapping to $1\in L$ and put
$T_n=J_nu$, where $J_n$ is the size-$n$ nilpotent Jordan matrix
with entries $0,1$.  Let $B_n$ be the actual image of
$\End(T_n)$ in $\Mat_n(F)$.  Every $P\in B_n$ satisfies
\begin{equation}\label{conn:jordan-residue}
 \eta(P)=J_nP-PJ_n.
\end{equation}
Moreover $J_n$ is an actual horizontal endomorphism of $T_n$:
$\partial(J_n)=0$ and $J_nT_n=T_nJ_n$.

Set $d_0=[F:\kappa]$.  The entrywise operator $\eta$ commutes
with $\operatorname{ad}(J_n)$, because $J_n$ has entries in
$\kappa$.  Factor the minimal polynomial of $\eta$ as
$z^e q(z)$ with $q(0)\ne0$.  Equation
\eqref{conn:jordan-residue} implies
\[
 (\operatorname{ad}J_n)^e
       q(\operatorname{ad}J_n)(P)=0.
\]
The operator $\operatorname{ad}J_n$ is nilpotent, so
$q(\operatorname{ad}J_n)$ is invertible.  Since $e\leq d_0$,
we obtain $(\operatorname{ad}J_n)^{d_0}(P)=0$.
In characteristic $p>0$, the number $d_0$ is a $p$-power;
the commuting left and right multiplication operators then give
\[
 [J_n^{d_0},P]=(\operatorname{ad}J_n)^{d_0}(P)=0.
\]
In characteristic zero, $F=\kappa$ and $\eta=0$, so the same
conclusion holds with $d_0=1$.

Thus $z=J_n^{d_0}$ is a central nilpotent in the full image
$B_n$, and its nilpotence index is $\lceil n/d_0\rceil$.
The kernel of $\End(T_n)\to B_n$ is contained in
$\Mat_n(J)$ and has nilpotence exponent at most $\LL(A)$.
Lemma~\ref{lem:central-corner} applies to precisely this actual
image: the primitive corner retaining the last nonzero power of
$z$ lifts to an actual indecomposable summand of $T_n$.
Its ordinary endomorphism ring has Loewy length at least
$\lceil n/d_0\rceil$.  This contradicts a uniform bound.

Consequently $\partial_L(J)=L$.  Put $A_1=\ker\partial_L$.
For every frame $T$, choose $H\in\Mat(J)$ with
$\partial_L(H)=-\overline T$.  The invertible matrix $1+H$
transforms $T$ to a frame in $M_1$, by the calculation in
Lemma~\ref{conn:absorption}.  Between any two $M_1$-frames,
reduction of \eqref{conn:horizontal} to $L$ forces every entry
of a rectangular morphism into $A_1$.  This gives an equivalence
with $\operatorname{Conn}(A_1,M_1,\partial|_{A_1})$, including
the projective completions.  Also $A_1$ is local, has residue
$F$, and
\[
 J(A_1)=A_1\cap J,
 \qquad \partial(J(A_1))=\partial(J)\cap M_1.
\]
Induction on $\dim_\kappa M$ gives
$\partial(J(A_1))=M_1$.  Given any $m\in M$, first choose
$j\in J$ with $\partial_L(j)=\overline m$; then
$m-\partial(j)\in M_1\subseteq\partial(J)$.
Therefore $\partial(J)=M$.
\end{proof}

A bimodule $N$ is \emph{centrally generated} if
\[
 N=\sum_i\omega_iR,\qquad r\omega_i=\omega_i r
 \quad(r\in R).
\]
For such a bimodule its left and right annihilators coincide.

\begin{lemma}[A faithful central target]\label{conn:faithful-target}
Let $R$ be a finite local algebra over a field, with commutative
residue division algebra.  A nonzero faithful centrally generated
bimodule $N$ admits no derivation $d:R\to N$ with
$d(J(R))=N$.
\end{lemma}

\begin{proof}
Suppose there is a counterexample of least $\dim R$, and put
$J=J(R)$.  We first exclude every nonzero two-sided ideal
$I\subseteq J$ satisfying $d(I)\subseteq IN$.  For such an
ideal set
\[
 A=\{a\in R:Ia=0\},\qquad
 K=\{n\in N:In=0\}.
\]
These are a two-sided ideal and a subbimodule.  Since $I\subseteq
J$, a last nonzero radical power shows that $A\ne0$.
Since $I\ne0$, $A\ne R$; locality implies $A\subseteq J$.
For $i\in I$ and $a\in A$,
\[
 i\,d(a)=-d(i)a=0.
\]
The last equality uses central generation: each term of $d(i)a$
has the form $i'\omega_jra=\omega_j(i'r)a=0$.
Thus $d(A)\subseteq K$.  Furthermore,
\[
 rN\subseteq K\ \Longleftrightarrow\ IrN=0
 \ \Longleftrightarrow\ Ir=0
 \ \Longleftrightarrow\ r\in A,
\]
where the middle equivalence uses faithfulness.  Hence $R/A$
acts faithfully on $N/K$.  This target is nonzero, since
$N=K$ would give $IN=0$ and then $I=0$.  The induced target
is centrally generated and the induced derivation maps
$J/A$ onto it.  We obtain a smaller counterexample, a contradiction.

Let $C$ be the commutator ideal of $R$.  The residue is
commutative, so $C\subseteq J$.  Expanding $d(x)$ and $d(y)$
in the central generators gives
\[
 d([x,y])=d(x)y-yd(x)+xd(y)-d(y)x\in CN.
\]
Leibniz then gives $d(C)\subseteq CN$.  The preceding exclusion
forces $C=0$, so $R$ is commutative and $N$ is a central
$R$-module.  If $0\ne c\in J\cap\ker d$, the ideal $Rc$
satisfies $d(Rc)\subseteq(Rc)N$, which is also excluded.
Therefore $J\cap\ker d=0$.  Since $d(J)=N$, subtraction of a
radical element shows that $S=\ker d\to R/J$ is onto.
Thus $S$ is an actual subfield, and
\[
 R=S\oplus J,
 \qquad d|_J:J\xrightarrow{\sim}N
\]
is an $S$-linear isomorphism.

Let $P=(d|_J)^{-1}$.  Define an $S$-bilinear operation on $J$ by
\[
 x*y=P(y\,d(x)).
\]
Leibniz and injectivity of $d|_J$ give the two identities
\begin{equation}\label{conn:zinbiel}
 x*y+y*x=xy,
 \qquad
 (x*y)*z=x*(y*z+z*y).
\end{equation}
Indeed the second equality follows because both sides have
derivative $zy\,d(x)$.  If $R_y(x)=x*y$, then
$R_zR_y=R_{yz}$.  Hence every product of $q$ right multipliers
is zero when $J^q=0$.

Choose a minimal nonzero two-sided $*$-ideal $U\subseteq J$.
In the last nonzero layer of the action of the right multipliers
on $U$, choose $0\ne b\in U$ with $b*J=0$.
Put $W=J*(Sb)$.  For $x,y\in J$, identities
\eqref{conn:zinbiel} give
\[
 y*(x*b)=(y*x)*b,
 \qquad
 (x*b)*y=x*(y*b)=(x*y)*b.
\]
Thus $W$ is a two-sided $*$-ideal contained in $U$.
Minimality says $W=0$ or $W=U$.  In the second case
$b\in W$, and $x*b=xb$ because $b*x=0$.  Hence $b=ab$
for some $a\in J$.  The unit $1-a$ forces $b=0$, a
contradiction.  Therefore $J*b=0=b*J$.  Applying $d$ to
$x*b=0$ gives $b\,d(x)=0$ for all $x\in J$.
Since $d(J)=N$, this contradicts faithfulness.  All the
displayed identities hold in every characteristic.
\end{proof}

\begin{lemma}[Annihilator quotients]\label{conn:annihilator}
Let $k$ be a field, let $R,N,d$ be finite $k$-linear data, and
suppose $N$ is centrally generated by $\omega_1,\ldots,\omega_t$.
Put $I=\ann_RN$.  If $I\subseteq J(R)$, the quotient data
\begin{equation}\label{conn:annihilator-data}
 \overline R=R/I,\qquad
 \overline N=N/d(I),\qquad
 \overline d:\overline R\to\overline N
\end{equation}
give a full, essentially surjective functor of connection
categories with a uniformly nilpotent morphism kernel.

The assertion remains true after a field extension $k\subseteq
\kappa\subseteq D$ and replacement of $d_D$ by
\[
 \theta=d_D+\sum_i\omega_i\delta_i,
\]
where the $\delta_i$ are $\kappa$-derivations of $D$ acting on
coefficients.  In this assertion $R,N,d,I$, and the $\omega_i$
are the stated data over $k$.  Moreover
\begin{equation}\label{conn:constant-kernel-quotient}
 \ker\overline d\simeq(\ker d)/((\ker d)\cap I).
\end{equation}
If $I$ contains an idempotent $e$, then $d(e)=0$ and, with
$f=1-e$, the entire target is $N=fNf$.
\end{lemma}

\begin{proof}
Since $IN=NI=0$, differentiation gives
$d(ri)=r\,d(i)$ and $d(ir)=d(i)r$ for $i\in I$.
Thus $d(I)$ is a subbimodule, annihilated on both sides by $I$,
and \eqref{conn:annihilator-data} is well defined.
Lift any two quotient frames and an arbitrary rectangular map
between them to matrices $T,T',F$.  Its error is
\[
 \varepsilon=d(F)+FT-T'F\in\Mat(d(I)).
\]
Choose $h\in\Mat(I)$ with $d(h)=-\varepsilon$.
Because $hT=T'h=0$, the matrix $F+h$ is horizontal.
Every quotient frame lifts entrywise.  The morphism kernel is
$I$-valued; if $I^q=0$, every product of $q$ composable
rectangular maps in the kernel vanishes, independently of their
sizes.  Thus the functor is full on all free frames.
Idempotents in their endomorphism rings lift through this
nilpotent kernel, so the same statements hold for all projective
objects.  The comparisons of local endomorphism rings and their
Loewy lengths are those of Lemma~\ref{lem:nilpotent-comparison}.

For the coefficient version, $\delta_i(I\otimes_kD)\subseteq
I\otimes_kD$, and $\omega_i I=0$.  Consequently for the
correcting matrix $h$ one has
\[
 \theta(h)=d_D(h),\qquad hT=T'h=0.
\]
The error of an arbitrary lift of a quotient horizontal map is
in $d(I)\otimes_kD$, so the same correction proves fullness,
with the same exponent $q$.
Finally, if $d(r)\in d(I)$, subtract $i\in I$ with
$d(i)=d(r)$; this proves \eqref{conn:constant-kernel-quotient}.
For an idempotent $e\in I$, differentiation gives
$d(e)=d(e)e+ed(e)=0$, and $eN=Ne=0$ implies $N=fNf$.
\end{proof}

\begin{proposition}[The central-target criterion]\label{conn:central-height}
Let $\kappa$ be separably closed, let $R$ be a finite
$\kappa$-algebra, and let $N$ be a finite centrally generated
$\kappa$-central bimodule.  For a $\kappa$-derivation $d:R\to N$
the following are equivalent:
\[
 h(\operatorname{Conn}(R,N,d))<\infty,
 \qquad \operatorname{Conn}(R,N,d)\text{ is finite},
 \qquad d(J(R))=N.
\]
In particular, a faithful nonzero central target cannot have
bounded height.
\end{proposition}

\begin{proof}
The last condition implies finiteness by
Lemma~\ref{conn:absorption}; finiteness implies bounded height.
For the converse, induct on $\dim_\kappa R$, and assume $N\ne0$.
Put $I=\ann_RN$.

If $I=0$, use \eqref{conn:origin} to make a complete primitive
idempotent system horizontal.  For a primitive $e\ne0$, the
corner connection category over $eRe$ is a full subcategory:
its free objects have underlying right $R$-modules $(eR)^m$,
and its entire rectangular Hom equation is the corner of
\eqref{conn:horizontal}.  Its projective completion remains
full.  The target $eNe$ is centrally generated by $e\omega_i e$
and is faithful.  Indeed, if $x\in eRe$ annihilates $eNe$,
then $x\omega_i=x(e\omega_i e)=0$ for every $i$, whence
$xN=0$ and $x=0$.  Faithfulness also implies $eNe\ne0$.
The local residue of $eRe$ is a finite purely inseparable field
by Lemma~\ref{lem:division-fields}.  Bounded height and
Lemma~\ref{conn:local-height} make the corner derivation
surjective from its radical to $eNe$, contradicting
Lemma~\ref{conn:faithful-target}.  This excludes the faithful
case.

If $0\ne I\subseteq J=J(R)$, use
Lemma~\ref{conn:annihilator}.  Every indecomposable quotient
object lifts to an indecomposable object, and its entire
endomorphism ring is a quotient by a nilpotent ideal.  The
quotient category therefore inherits the given height bound.
Induction gives
\[
 \overline d(J/I)=N/d(I),
\]
so $N=d(J)+d(I)=d(J)$.

It remains that $I\not\subseteq J$.  An ideal of an Artin
algebra which is not contained in its radical contains a nonzero
idempotent; choose $e\in I$ and put $f=1-e$.  By
Lemma~\ref{conn:annihilator}, $d(f)=0$ and $N=fNf$.
This retains the whole target.  Moreover
\[
 d(frf)=f\,d(r)f,\qquad
 \omega_i r=\omega_i frf,
\]
so the restricted data on $fRf$ are centrally generated.
Their free objects are actual frames on $(fR)^m$, and all
their rectangular maps are the same $f\Mat(R)f$-valued
horizontal maps in the original category.  They therefore
inherit the height bound.  Since $N\ne0$, $e\ne1$, and
$\dim_\kappa fRf<\dim_\kappa R$.  Induction, together with
$J(fRf)=fJf$, gives
\[
 N=d(fJf)\subseteq d(J).
\]
This completes all three cases, including every remaining
off-diagonal component of $N$.
\end{proof}

\subsection{Constants and the stable central algebra}

Fix henceforth an algebraically closed field $k_0\subseteq
\kappa$, where $\kappa$ is separably closed, and a finite
purely inseparable field extension $D/\kappa$.  Let $B_0$ be
a finite-dimensional $k_0$-algebra, let $M_0$ be a finite
$B_0$-bimodule, and let $\beta:B_0\to M_0$ be a
$k_0$-derivation.  The two $k_0$-actions on $M_0$ agree.
Choose bimodule-central elements
$\omega_1,\ldots,\omega_t\in M_0$, and arbitrary
$\kappa$-derivations $\delta_i:D\to D$.  Set
\begin{equation}\label{conn:twisted-data}
 \theta(b\otimes a)=\beta(b)\otimes a
                  +\sum_i\omega_i b\otimes\delta_i(a).
\end{equation}
Centrality and the Leibniz rule make $\theta$ a
$\kappa$-derivation.  For a field extension $K/k_0$ write
\[
 \mathcal C_K=\operatorname{Conn}(B_K,M_K,\beta_K),
 \qquad
 \mathcal T_D=\operatorname{Conn}(B_D,M_D,\theta).
\]
The extension of an ordinary $\kappa$-object to a twisted
$D$-object is denoted by $G$; for a $k_0$-object $C$,
$GC$ abbreviates $G(C\otimes_{k_0}\kappa)$.
Coefficients in $\kappa$
have zero $\delta_i$-derivative, so extension indeed gives a
functor on all horizontal maps.  We may use
\eqref{conn:origin} over $k_0$ to arrange that $\beta$ kills
a fixed complete primitive idempotent system; this changes none
of these categories or their endomorphism rings.

\begin{lemma}[A full stable central subcategory]\label{conn:stable}
Let $C\in\mathcal C_{k_0}$ have underlying projective $P$.
There are finite $k_0$-linear data $(R,N,d_C)$ with $N$
centrally generated such that
\[
 \ker d_C=\End_{\mathcal C_{k_0}}(C).
\]
The ordinary and twisted projective connection categories for
these data embed fully in $\mathcal C_{k_0}$ and
$\mathcal T_D$, respectively. The rank-one zero frame maps to
$C$ or $GC$. In particular, the twisted kernel over $R_D$
is the entire ring $\End_{\mathcal T_D}(GC)$.
\end{lemma}

\begin{proof}
Take the full ambient algebra
$R_0=\End_{B_0}(P)$ and the bimodule
$M_P=\Hom_{B_0}(P,P\otimes_{B_0}M_0)$.
Left action on $M_P$ is postcomposition with $F\otimes1$,
and right action is precomposition with $F$.
On standard projective coordinates, if the frame of $C$ is
$T_C$, the defect derivation is
\[
 d_C(F)=\beta(F)+FT_C-T_CF.
\]
It is a derivation by expanding $d_C(FH)$, and its kernel is
the whole ordinary endomorphism algebra $S_0=\End(C)$.
The maps $p\mapsto p\otimes\omega_i$ lie in $M_P$ and
commute with every $B_0$-linear map.  Denote them again by
$\omega_i$.

Define
\begin{equation}\label{conn:stable-sequence}
 R_{a+1}=\{x\in R_a: d_C(x)\in\sum_i\omega_iR_a\}.
\end{equation}
Centrality and Leibniz imply that each $R_{a+1}$ is a unital
subalgebra of $R_a$, and each contains $S_0$.  The finite
descending sequence stabilizes; write its stable value as $R$
and put $N=\sum_i\omega_iR$.  Then $d_C(R)\subseteq N$ and
$\ker(d_C|_R)=S_0$.

On free objects the proposed embedding sends an $N$-frame $T$
to the original frame $T_CI+T$ on a power of $P$.
For two such frames the original twisted equation is
\begin{equation}\label{conn:stable-rectangles}
 d_C(F)+\sum_i\omega_i\delta_i(F)+FT-T'F=0.
\end{equation}
Suppose the entries of an arbitrary original rectangular
morphism $F$ belong to $R_a\otimes_{k_0}D$.
Coefficient derivations preserve this constant subspace.
Since $T,T'$ have entries in $N_D$, centrality puts each of
the other terms in
$(\sum_i\omega_iR_a)\otimes_{k_0}D$.
The inverse image under the finite linear map $d_C$ commutes
with field extension.  Equation
\eqref{conn:stable-rectangles} therefore forces every entry
into $R_{a+1}\otimes_{k_0}D$.
Starting with $R_0$ and iterating proves that every original
rectangular morphism belongs to $\Mat(R_D)$.
Its horizontal equation is then exactly that of the stable
data.  This proves fullness, including all rectangular sizes.
For ordinary morphisms the calculation is identical with the
coefficient term absent.  Finally, every horizontal idempotent
has its actual image in the original projective category;
splitting these idempotents extends the full embeddings to the
projective completions.  Setting both frames equal to zero
proves the last assertion.
\end{proof}

\begin{proposition}[Reflection of individual endomorphism lengths]
\label{conn:reflection}
If $h(\mathcal T_D)\leq H<\infty$, then every
indecomposable $C\in\mathcal C_{k_0}$ has indecomposable
image $GC$, its endomorphism residue is $D$, and
\[
 \LL\End_{\mathcal C_{k_0}}(C)
 \leq\LL\End_{\mathcal T_D}(GC)\leq H.
\]
\end{proposition}

\begin{proof}
Apply Lemma~\ref{conn:stable} to this particular $C$.
Its kernel $S_0=\End(C)$ is local and
$S_0/J(S_0)=k_0$.  If the stable target $N$ is nonzero,
put $I=\ann_RN$.  This ideal is contained in $J(R)$:
otherwise it contains a nonzero idempotent $e$, and
Lemma~\ref{conn:annihilator} gives $d_C(e)=0$.
Then $e\in S_0$; locality forces $e=1$, which would give
$N=0$.

If $I\ne0$, form the constant quotient
$(R/I,N/d_C(I),\overline d_C)$.
Lemma~\ref{conn:annihilator} gives full comparisons of all
ordinary and twisted Hom spaces with nilpotent kernels.
The new ordinary kernel is
$S_0/(S_0\cap I)$, still local with residue $k_0$.
Every quotient indecomposable lifts to an actual twisted
indecomposable, so the same height bound holds for the quotient.
Each such step strictly reduces the dimension of the constant
algebra.

If a stage has nonzero target and zero annihilator, its
$D$-extension is still faithful: the injective linear map
$R\to\End_{k_0}(N)$ remains injective after extension.
The extended target is centrally generated, and the twisted
derivation is a $\kappa$-derivation on a finite
$\kappa$-algebra.  Its complete category has the inherited
height bound.  The faithful case of
Proposition~\ref{conn:central-height} excludes this stage.
The descent must therefore terminate at zero target.

At that last stage the algebra equals its ordinary kernel,
which is a local nilpotent quotient of $S_0$ with residue
$k_0$.  The entire twisted zero-frame endomorphism algebra
is its $D$-extension, local with residue $D$.
Lift back through the full nilpotent-kernel endomorphism
quotients of Lemma~\ref{conn:annihilator}.
Lemma~\ref{lem:nilpotent-comparison} proves that the initial
ring $\End_{\mathcal T_D}(GC)$ is local with the same
residue $D$.  Thus $GC$ is indecomposable.

The constant map
$S_0\hookrightarrow\End_{\mathcal T_D}(GC)$ is injective.
Every element of $J(S_0)$ is nilpotent, hence belongs to the
radical of the local target ring.  Every nonzero product of
constant radical elements remains nonzero under this injection.
The stated inequality follows.
\end{proof}

\subsection{The ordinary category and constructibility}

The external result used in this subsection is the strong
unboundedness theorem for constructible almost admissible
ditalgebras, in the form of \cite[Corollary~4.2]{CDP2014}.
We verify constructibility for the complete connection category
by specifying the reductions and their full images.

\begin{lemma}\label{lem:connection-fixed-shape}
Let $k$ be algebraically closed, let $R$ be a finite-dimensional
$k$-algebra, let $M$ be a finite $k$-central $R$-bimodule, and let
$d:R\to M$ be a $k$-derivation.  If
$\operatorname{Conn}(R,M,d)$ is infinite, then some fixed
projective multiplicity vector supports infinitely many
pairwise nonisomorphic indecomposable connections.
\end{lemma}

\begin{proof}
First use \eqref{conn:origin} to make a complete primitive
idempotent system horizontal.  Select one representative of
each isomorphism class of indecomposable right projectives and
let $e$ be the sum of their idempotents.  The full corner
$eRe$ is basic and split.  Connections on powers of $eR$ have
precisely the matrices over $eMe$, with all horizontal maps over
$eRe$.  Every underlying projective is a summand of a power
of $eR$; transporting a connection along an underlying
isomorphism and splitting the corresponding horizontal
idempotents gives an equivalence
\[
 \operatorname{Conn}(R,M,d)
 \simeq\operatorname{Conn}(eRe,eMe,d|_{eRe}).
\]
It preserves the multiplicities of the chosen projective
representatives.  We may therefore take $R$ basic split.
Write $1=\sum_{i=1}^s e_i$ and $J=J(R)$.

Use the bimodule $E_d$ of \eqref{conn:extension-bimodule} and
form the finite triangular algebra
\[
 \Lambda=\begin{pmatrix}R&E_d\\0&R\end{pmatrix}.
\]
If $J^q=0$, then
\[
 J(\Lambda)=\begin{pmatrix}J&E_d\\0&J\end{pmatrix},
 \qquad J(\Lambda)^{2q}=0.
\]
In the off-diagonal entry of a product of $2q$ radical
matrices there is at most one $E_d$ factor and $2q-1$
radical factors; at least $q$ occur on one side of $E_d$.
This proves the displayed exponent.  The semisimple quotient
is $(R/J)\times(R/J)$, so $\Lambda$ is again basic split.

Consider the full category of radical maps between finite
right $\Lambda$-projectives.  Keep only the lower $R$ copy
at the source and the upper $R$ copy at the target.  The
maps between them are all $E_d$-matrices, since that entire
off-diagonal bimodule lies in $J(\Lambda)$.  Thus objects
are arbitrary pairs $(A,T)$, and their complete commuting
squares $(H,F)$ satisfy
\begin{equation}\label{conn:anchor-square}
 HA=A'F,\qquad HT+d(H)A=T'F.
\end{equation}
There are no relations on the entries of $A,T$ beyond their
projective corners.

The Drozd equivalence with this full radical-map category is
described in \cite[\S2 and Lemma~5.3]{BPS2011}.  That reference
uses left modules.  Accordingly our starting ditalgebra is
$D_{\Lambda^{\op}}$.  The identification
$\lambda^{\op}p=p\lambda$ keeps exactly the same additive
maps, their composition, and the radical-image condition.
In particular, it gives an isomorphism of ordinary
endomorphism rings.  Deleting the other presentation vertices
gives precisely \eqref{conn:anchor-square}.

We now perform a finite sequence of edge reductions.
The bimodule map
\[
 p:E_d\longrightarrow R/J,\qquad p(v,m)=v+J
\]
kills $JE_d+E_dJ$.  In the Drozd differential the
solid--dotted coefficients are dual to these two radical
products.  Therefore the solid coordinates $a_i$ dual to
the $(e_i,0)$ top entries have zero differential.
Their source and target vertices are disjoint pairs.
Denote their span by $Z$, the semisimple vertex algebra by
$\Sigma$, and the solid and dotted layers by $W_0,W_1$.
If $0=U_0\subseteq U_1\subseteq\cdots\subseteq U_r=W_0$
is a triangular filtration, replace it by
\begin{equation}\label{conn:anchor-filtration}
 0\subseteq Z\subseteq Z+U_1\subseteq\cdots
                    \subseteq Z+U_r=W_0.
\end{equation}
The first differential is zero.  If $A_i$ is generated by
$\Sigma,U_i$, then
\[
 \partial(Z+U_i)=\partial(U_i)
 \subseteq A_{i-1}W_1A_{i-1}
 \subseteq\langle\Sigma,Z+U_{i-1}\rangle W_1
           \langle\Sigma,Z+U_{i-1}\rangle.
\]
The dotted filtration is unchanged, because its defining
degree-zero algebra and its layer have not changed.
Thus all the anchors are initial simultaneously.

Reduce the anchors in the order $a_1,\ldots,a_s$.
At the $i$th step let $\Sigma_i$ be the current vertex
algebra and let $t_i$ be the number of vertices other than
the two ends of $a_i$. The initial algebra for this step is
\[
 B_i=T_{\Sigma_i}(k a_i)\simeq kA_2\times k^{t_i}.
\]
Take the three representations of its edge
\[
 K_i=(k\to0),\qquad I_i=(k\xrightarrow{1}k),
 \qquad C_i=(0\to k),
\]
and the simple $L_j$ at each other vertex, and put
\[
 X_i=K_i\oplus I_i\oplus C_i\oplus\bigoplus_jL_j.
\]
Rank decomposition of the edge map proves that every finite
$B_i$-module belongs to $\add X_i$.
To record all morphisms, write the source of an edge as
$K\oplus I$ and its target as $I\oplus C$.
Between arbitrary multiplicities every commuting square is
exactly
\begin{equation}\label{conn:edge-full-hom}
 F=\begin{pmatrix}u&v\\0&w\end{pmatrix},
 \qquad
 H=\begin{pmatrix}w&z\\0&q\end{pmatrix}.
\end{equation}
The radical between these three types is spanned by
$I\to K$ and $C\to I$; their composite is zero on both
vertices. Distinct product factors of $B_i$ have zero Hom.
Consequently
\[
 \End_{B_i}(X_i)^{\op}=\Sigma_{X_i}\oplus P_{X_i},
 \qquad \Sigma_{X_i}\simeq k^{3+t_i},\qquad P_{X_i}^2=0.
\]
Every component of $P_{X_i}$ at an unchanged vertex is zero.

This is the standard edge reduction of
\cite[Proposition~4.9]{CrawleyBoevey1988}: the selected solid
arrow has zero differential, its ends are distinct, and both
vertex rings are $k$. That proposition gives a layered
reduction and an equivalence of the complete representation
categories. In differential-tensor notation it is the
complete admissible $X_i$-reduction of
\cite[Lemma~2.11]{BPS2016}. Its vertex algebra and both
layers are finite. The split triangular layers are Roiter
by \cite[Lemma~5.6]{BSZ2009}, and
\cite[Proposition~3.9]{BPS2011}, applied to the
zero-differential initial subditalgebra $B_i$, identifies
its image with the objects whose restriction belongs to
$\add X_i$. Thus every finite object is in the image.
Indeed a $B_i$-module isomorphism from its restriction to
$X_i\otimes_{\Sigma_{X_i}}V$ transports the entire
degree-zero action to this tensor product and defines a
reduced object. The entries $v,z$ in
\eqref{conn:edge-full-hom} are retained as radical
coordinates, so all rectangular Hom spaces are preserved.

We check inductively that every subsequent edge reduction
is defined. For $j>i$, the two ends of $a_j$ are disjoint
from those of $a_i$. At these vertices $X_i$ consists of
the unchanged vertex simples. The transported differential
in \cite[Remark~3.3]{BPS2011} is the sum of
$\sigma_{\nu,x}(\partial a_j)$ and the two radical
coaction terms. The first term is zero because
$\partial a_j=0$. Both coaction terms are zero because
$P_{X_i}$ has zero components at these two vertices.
Thus the remaining anchor is still a single solid edge
with zero differential between two distinct $k$-vertices.
The filtration \eqref{conn:anchor-filtration}, with this
edge placed first, makes it initial. This proves the
induction. The differential of every other solid is
transported by the same formula; its original differential
term and its radical coaction terms are retained. Each
step has finite layers, and the composite of the $s$
edge reductions is a full equivalence before deletion.

Delete all $K_i,C_i$ vertices, retaining every $I_i$.
The full image is exactly the locus
where all anchor maps have zero kernel and zero cokernel.
A map between finite projectives is invertible if and only
if its top is invertible: lift a top inverse, and invert the
two errors in the nilpotent radical ideals by finite geometric
series.  Hence this image consists of all pairs $(A,T)$
with $A$ invertible.  For such a pair put
\begin{equation}\label{conn:anchor-normalization}
 T_0=A^{-1}T-A^{-1}d(A).
\end{equation}
The square with $H=A^{-1},F=1$ is an isomorphism to
$(1,T_0)$.  On every rectangular Hom send $(H,F)$ to $F$.
From the first equation of \eqref{conn:anchor-square},
$H=A'FA^{-1}$.  Substitution in its second equation,
using Leibniz and $d(A^{-1})=-A^{-1}d(A)A^{-1}$, gives
\[
 d(F)+FT_0-T_0'F=0.
\]
Conversely this equation reconstructs the unique square
by $H=A'FA^{-1}$.  Multiplication of squares becomes the
same multiplication of the matrices $F$.
We have obtained the complete connection category.

Starting from $D_{\Lambda^{\op}}$, we have used
presentation-vertex deletion, $s$ standard edge reductions,
and deletion of the $K_i,C_i$ vertices.
Edge reduction is among the $F^X$ operations specified on
page~84 of \cite{CDP2014}. Hence this sequence of deletions
and standard edge reductions belongs to the constructible
class of \cite[Definition~4.1]{CDP2014}. Its endpoint is
an almost admissible ditalgebra whose complete category is
equivalent to $\operatorname{Conn}(R,M,d)$.
All identity types $I_i$ remain, including those for which
the corresponding corner of $M$ is zero.
If an endpoint object has dimension $n_i$ at $I_i$, its
underlying right projective is
\[
 P=\bigoplus_i(e_iR)^{n_i},\qquad
 \dim_k(\text{endpoint object})=\sum_i n_i.
\]

Apply \cite[Corollary~4.2]{CDP2014} to this endpoint.
Infinite type gives infinitely many nonisomorphic
indecomposables of one fixed central endolength. For an
indecomposable endpoint module $V$, put
$E_V=\End(V)^{\op}$ and $D_V=E_V/J(E_V)$.
The natural right $E_V$-action on $V$ is given by the
degree-zero components of endomorphisms. Since $k$ is
algebraically closed, $D_V=k$. Every simple $E_V$-module
therefore has $k$-dimension one, and the central factor
$\sqrt{[D_V:Z(D_V)]}$ is one, where $Z(D_V)$ denotes the center.
By the definition in
\cite[Definition~2.11]{CDP2014},
\[
 \operatorname{c\text{-}endol}(V)
 =\ell_{E_V}(V)=\dim_kV=\sum_i n_i.
\]
With this sum fixed, there are finitely many multiplicity vectors.
One of them
supports an infinite subfamily.  Full equivalence transports
indecomposability and nonisomorphism to the original
connection category, as required.
\end{proof}

\begin{corollary}[The ordinary dichotomy]\label{conn:ordinary-dichotomy}
For finite connection data over an algebraically closed field,
the ordinary projective connection category is finite if and
only if the Loewy lengths of its indecomposable ordinary
endomorphism rings are uniformly bounded.
Consequently $h(\mathcal T_D)<\infty$ implies that the
entire category $\mathcal C_{k_0}$ is finite.
\end{corollary}

\begin{proof}
Finiteness gives a uniform bound by taking the maximum over
the finite indecomposable list.  Conversely suppose there
is a bound.  Lemma~\ref{conn:left-right} identifies the right
category with a finite $k$-central left lift-pair category,
whose derivation is $-d^{\op}$.  It preserves the entire
endomorphism rings and the dimensions of projective tops.
Theorem~\ref{thm:fixed-shape} therefore gives finitely many
isomorphism classes at each fixed projective-top dimension.
If the connection category were infinite,
Lemma~\ref{lem:connection-fixed-shape} would supply an
infinite family of indecomposables of one fixed projective
shape, hence of one fixed top dimension.  This is a
contradiction.  The final assertion follows from
Proposition~\ref{conn:reflection} applied to each ordinary
indecomposable.
\end{proof}

\subsection{A complete generator after extension of constants}

Suppose now that $\mathcal C_{k_0}$ is finite.  This has just
been proved whenever $\mathcal T_D$ has bounded height.
Choose the complete list of pairwise nonisomorphic nonzero
ordinary indecomposables $C_1,\ldots,C_r$, and set
\begin{equation}\label{conn:complete-generator}
 C_0=\bigoplus_{j=1}^r C_j,
 \qquad S_0=\End_{\mathcal C_{k_0}}(C_0).
\end{equation}
Then $S_0/J(S_0)\simeq k_0^r$.  Indeed a finite-dimensional
division algebra over an algebraically closed central field
has only scalar elements: the minimal polynomial of each
element splits into linear factors, and a product of nonzero
elements in a division ring is nonzero.

\begin{lemma}\label{conn:generator-base-change}
For every field extension $K/k_0$, the object $C_K$ obtained
from $C_0$ generates all of $\mathcal C_K$:
\[
 \mathcal C_K=\add C_K.
\]
Moreover the constant indecomposables remain pairwise
nonisomorphic indecomposables, and
\[
 \End(C_K)=S_0\otimes_{k_0}K,
 \qquad
 J(\End(C_K))=J(S_0)\otimes_{k_0}K.
\]
\end{lemma}

\begin{proof}
The split semisimple quotient of $B_0$ shows that
\[
 J(B_K)=J(B_0)\otimes_{k_0}K.
\]
The right-hand side is nilpotent and its quotient is the
split semisimple algebra $(B_0/J(B_0))\otimes_{k_0}K$.
Hence constant representatives of the indecomposable
projectives remain representatives after extension, and
every projective over $B_K$ has a constant projective shape.

Fix one such shape $a$.  Let $a_j\ne0$ be the shape of
$C_j$.  The equations
\[
 \sum_j m_ja_j=a,\qquad m_j\in\mathbb Z_{\geq0}
\]
have only finitely many solutions, since each $a_j$ has
positive total multiplicity.  Choose a frame $Z_l$ on the
fixed projective $P_a$ for each of these constant direct
sums.  The space $\mathcal V_a$ of all frames on $P_a$ is
an affine space.  Its group
$\mathcal G_a=\Aut_{B_0}(P_a)$ is the open unit subset of
$\End_{B_0}(P_a)$, with action
\[
 g\cdot T=(\beta(g)+gT)g^{-1}.
\]
The orbit maps $g\mapsto g\cdot Z_l$ are morphisms of
finite type.  Their images are constructible by Chevalley's
theorem \cite[Tag~054K]{Stacks}.  Their finite union contains every
$k_0$-point, because $C_0$ generates the entire ordinary
category.  A nonempty constructible complement over an
algebraically closed field would contain a closed
$k_0$-point.  Therefore the complement is empty.

The finite union of these orbit maps is thus surjective,
and remains so under field extension.  Over an algebraic
closure $\Omega$ of $K$, every nonempty finite-type fibre
has an $\Omega$-point.  It follows that every ordinary
$\Omega$-object of shape $a$ is isomorphic to one of the
extended direct sums $Z_l$.  Thus every ordinary
$\Omega$-object belongs to $\add C_\Omega$.

Let $Y\in\mathcal C_K$ be arbitrary.  Full horizontal
Hom spaces commute with field extension: they are kernels
of the finite linear maps given by
\eqref{conn:horizontal}, restricted to the relevant
projective rectangles.  Composition also commutes with
extension, since it is the actual matrix product.
Consider the finite $K$-linear map
\[
 \begin{aligned}
 \mu_Y:\Hom(C_K,Y)\otimes_K\Hom(Y,C_K)&\longrightarrow\End(Y),\\
 h\otimes g&\longmapsto h g.
 \end{aligned}
\]
Since $Y_\Omega\in\add C_\Omega$, its identity lies in
$\im(\mu_Y\otimes_K\Omega)$.  The class of $1_Y$ in
$\coker\mu_Y$ becomes zero after the faithfully flat
extension to $\Omega$, and hence is already zero.  There
exist actual horizontal maps over $K$ with
\[
 1_Y=\sum_{b=1}^m h_bg_b,
 \qquad h_b:C_K\to Y,\quad g_b:Y\to C_K.
\]
The column $g=(g_b)$ and row $h=(h_b)$ give $hg=1_Y$,
so $Y$ is an actual summand of $C_K^m$.

Finally, Hom base change gives $\End(C_K)=S_0\otimes K$.
The ideal $J(S_0)\otimes K$ is nilpotent and has quotient
$K^r$, proving the radical formula.  The $r$ constant
summand projections have distinct primitive images in
$K^r$; their corners are local and they cannot become
equivalent.  This proves both assertions about the list.
\end{proof}

\begin{lemma}[Restriction and the horizontal adjunction]
\label{conn:adjunction}
There is a faithful functor
$\Psi:\mathcal T_D\to\mathcal C_\kappa$ which reflects
isomorphisms and has a natural isomorphism of full Hom spaces
\begin{equation}\label{conn:full-adjunction}
 \Hom_{\mathcal T_D}(GY,X)
 \simeq\Hom_{\mathcal C_\kappa}(Y,\Psi X)
 \qquad(Y\in\mathcal C_\kappa, X\in\mathcal T_D).
\end{equation}
These functors are defined on the original connection
categories, for every projective object.
\end{lemma}

\begin{proof}
Choose a $\kappa$-basis $b_1,\ldots,b_n$ of $D$, where
$n=[D:\kappa]$.
Let $L_a$ denote multiplication by $a\in D$ in this basis,
and let $\Xi_i$ be the matrix of $\delta_i$.  Leibniz is
exactly the matrix identity
\begin{equation}\label{conn:coefficient-commutator}
 \Xi_iL_a-L_a\Xi_i=L_{\delta_i(a)}.
\end{equation}
On free frames and maps define
\begin{equation}\label{conn:psi-sign}
 \Psi(T)=L_T-\sum_i\omega_i\Xi_i,
 \qquad \Psi(F)=L_F,
\end{equation}
with the coefficient matrices amplified to the appropriate
rectangular sizes.  Centrality of the $\omega_i$ and
\eqref{conn:coefficient-commutator} give
\[
 \begin{aligned}
 \beta(L_F)+L_F\Psi(T)-\Psi(T')L_F
 &=L_{\beta(F)+FT-T'F}
   +\sum_i\omega_i(\Xi_iL_F-L_F\Xi_i)\\
 &=L_{\theta(F)+FT-T'F}.
 \end{aligned}
\]
Thus \eqref{conn:psi-sign} preserves every horizontal map
and its composition.  Restriction of a finite projective
$B_D$-module is projective over $B_\kappa$, since
$B_D$ is a free $B_\kappa$-module of rank $n$.
The displayed equality sends each actual horizontal
idempotent to a horizontal idempotent.  It therefore
defines $\Psi$ on all projective summands.

Let $Y$ have ordinary frame $A$ and let $X$ have twisted
frame $T$.  Expand a $D$-valued rectangular matrix $F$ as
$F=\sum_{a=1}^n b_aF_a$, and let $c(F)$ be the column of
its coefficient matrices.  The extension--restriction
adjunction for the underlying modules identifies all maps
$GY\to X$ with all $B_\kappa$-linear maps from $Y$ to
the restricted target, by $F\mapsto c(F)$.  The source
on the latter side is $Y$ itself.  Expanding coefficients
gives
\begin{equation}\label{conn:column-adjunction}
 \beta(c(F))+c(F)A-\Psi(T)c(F)
       =c\bigl(\theta(F)+FA-TF\bigr).
\end{equation}
Here $\Xi_ic(F)=c(\delta_i(F))$, and each coefficient
of $A$ lies in $\kappa$.  Thus the underlying bijection
restricts to exactly the full horizontal Hom spaces in
\eqref{conn:full-adjunction}.  Naturality and the
idempotent corner equations extend it to every projective
source and target.

Injectivity of the coefficient representation proves
faithfulness.  If $\Psi(F)$ is invertible, the underlying
$\kappa$-linear map of $F$ is bijective, and its inverse
is $B_D$-linear.  Differentiating $FF^{-1}=1$ and using
the horizontal equation gives
\[
 \theta(F^{-1})=-F^{-1}\theta(F)F^{-1}
                   =TF^{-1}-F^{-1}T',
\]
so the inverse is horizontal.  This proves reflection
of isomorphisms.

Only the individual identities
\eqref{conn:coefficient-commutator} enter the construction;
the matrices $\Xi_i$ keep their given order throughout.
Thus arbitrary $\kappa$-derivations are permitted.
\end{proof}

\begin{proposition}[The entire twisted generator algebra]
\label{conn:generator-algebra}
With the complete ordinary generator \eqref{conn:complete-generator},
put
\[
 S=\End_{\mathcal C_\kappa}(C_\kappa),\qquad
 E=\End_{\mathcal T_D}(GC_\kappa),\qquad n=[D:\kappa].
\]
The actual inclusion $S\subseteq E$, with ordinary
composition multiplication, satisfies
\begin{equation}\label{conn:entire-radical}
 E_S\simeq S^n,
 \qquad J(E)=EJ(S),
 \qquad E/J(E)\simeq D^r.
\end{equation}
The last isomorphism is one of $\kappa$-algebras.
The objects $GC_j$ are pairwise nonisomorphic
indecomposables, each with ordinary endomorphism residue $D$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{conn:stable} to the complete $C_0$.
Its ordinary stable connection category is a full
idempotent-complete subcategory of the finite category
$\mathcal C_{k_0}$, so its indecomposable endomorphism
lengths are bounded.  Proposition~\ref{conn:central-height},
applied over $k_0$, gives
\begin{equation}\label{conn:generator-absorption}
 d_C(J)=N,\qquad J=J(R).
\end{equation}
Its kernel is $S_0$.  Subtracting $j\in J$ with
$d_C(j)=d_C(r)$ proves $S_0\to R/J$ is onto.  Therefore
\begin{equation}\label{conn:constant-stable-radical}
 J(S_0)=S_0\cap J,
 \qquad R/J\simeq S_0/J(S_0)\simeq k_0^r.
\end{equation}
After extension to $\kappa$, write
$R_\kappa=R\otimes\kappa$, $J_\kappa=J\otimes\kappa$,
and $N_\kappa=N\otimes\kappa$.  The split quotient in
\eqref{conn:constant-stable-radical} implies
$J(R_\kappa)=J_\kappa$.  Also
\[
 \ker(d_C:R_\kappa\to N_\kappa)=S,
 \qquad J(S)=S\cap J_\kappa.
\]

Every original twisted endomorphism of $GC_\kappa$
belongs to $R_D$ by the rectangular induction in
Lemma~\ref{conn:stable}.  Thus the ring to be computed is
the entire kernel
\[
 E=\ker\bigl(d_C+\sum_i\omega_i\delta_i:R_D\to N_D\bigr).
\]
Identify $R_D$ with the coefficient column space
$R_\kappa^n$, and put
\[
 U=\sum_i\omega_i\Xi_i\in\Mat_n(N_\kappa).
\]
Equation \eqref{conn:generator-absorption} extends to
$d_C(J_\kappa)=N_\kappa$.
Lemma~\ref{conn:absorption}, applied to the arbitrary
matrix $-U$, supplies an actual
\begin{equation}\label{conn:coefficient-gauge}
 g\in1+\Mat_n(J_\kappa),\qquad d_C(g)=-Ug.
\end{equation}
For every column $x$ we have, with all factors in order,
\[
 (d_C^{(n)}+U)(gx)
  =d_C(g)x+g\,d_C^{(n)}(x)+Ugx
  =g\,d_C^{(n)}(x).
\]
The finite geometric-series inverse of $g$ shows that
\begin{equation}\label{conn:right-s-gauge}
 T_g:S^n\xrightarrow{\sim}E,
 \qquad x\longmapsto gx
\end{equation}
is a bijection.  For $s\in S$, actual right
multiplication in $R_D$ is componentwise right
multiplication on coefficient columns.  Consequently
$T_g(xs)=g(xs)=(gx)s=T_g(x)s$.
This proves the asserted right $S$-module isomorphism.

Put $I=J(S)$.  Both $g$ and $g^{-1}$ preserve
$J_\kappa^{\oplus n}$ and are the identity modulo that subspace.
Hence, with $J_D=J\otimes_{k_0}D$,
\[
 E\cap J_D=T_g(I^{\oplus n}).
\]
Because $S\to R_\kappa/J_\kappa\simeq\kappa^r$
is onto, coefficientwise lifting to $S^n$, followed
by $g$, proves that the actual ring homomorphism
\[
 E\longrightarrow R_D/J_D\simeq D^r
\]
is onto.  Its kernel is nilpotent, being contained in
$J_D$, and its quotient is semisimple.  It is therefore
$J(E)$.  Right $S$-linearity in
\eqref{conn:right-s-gauge} now gives
\[
 J(E)=T_g(I^{\oplus n})=T_g(S^n)I=EJ(S).
\]
This computation retains all Hom between the summands
of $C_0$.

The constant projections $e_j$ onto $C_j$ are actual
horizontal idempotents in $S_0\subseteq E$.
By \eqref{conn:constant-stable-radical} their images
in $D^r$ are its distinct coordinate idempotents.
Thus each corner $e_jEe_j$ is local with residue
$D$, and two such idempotents cannot become equivalent.
The corresponding $GC_j$ are therefore the asserted
pairwise nonisomorphic indecomposables.
\end{proof}

\begin{lemma}[Relative projectivity]\label{conn:relative-projectivity}
Let $S\subseteq E$ be unital finite-dimensional algebras
over a field.  Suppose $J(E)\subseteq EJ(S)$.
If a finite right $E$-module $V$ is projective on
restriction to $S$, then it is projective over $E$.
\end{lemma}

\begin{proof}
Take a finite $E$-projective cover $P\twoheadrightarrow V$
with kernel $K$.  Then
\[
 K\subseteq PJ(E)\subseteq PJ(S).
\]
Projectivity of $V_S$ gives an $S$-linear splitting,
and hence an $S$-linear projection $\pi:P\to K$.
It follows that
\[
 K=\pi(K)\subseteq\pi(PJ(S))=KJ(S)\subseteq K.
\]
Iteration gives $K=KJ(S)^q=0$ for $J(S)^q=0$.
The projective cover is an isomorphism.
\end{proof}

\begin{theorem}[Constant and twisted connections]
\label{thm:twisted-connections}
For the data \eqref{conn:twisted-data}, the following
conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $\mathcal C_{k_0}$ is finite;
 \item $h(\mathcal C_{k_0})<\infty$;
 \item $\mathcal T_D$ is finite;
 \item $h(\mathcal T_D)<\infty$.
\end{enumerate}
When they hold, the complete ordinary basic generator
$C_0=\bigoplus_{j=1}^r C_j$ satisfies
\[
 \mathcal C_\kappa=\add C_\kappa,
 \qquad \mathcal T_D=\add(GC_\kappa).
\]
Its $r$ extended summands are the complete pairwise
nonisomorphic indecomposable list in $\mathcal T_D$.
Each has endomorphism residue exactly $D$, and the
whole generator rings satisfy \eqref{conn:entire-radical}.
For each $C_j$,
\[
 \LL\End(C_j)\leq\LL\End_{\mathcal T_D}(GC_j).
\]
All assertions concern finite right projective modules,
all rectangular horizontal maps, and their actual
idempotent summands.  The derivations $\delta_i$ may be
arbitrary $\kappa$-derivations of $D$.
\end{theorem}

\begin{proof}
Corollary~\ref{conn:ordinary-dichotomy} gives
\textup{(i)}$\Longleftrightarrow$\textup{(ii)}, and
Proposition~\ref{conn:reflection} followed by that
corollary gives \textup{(iv)}$\Longrightarrow$\textup{(i)}.
Condition \textup{(iii)} implies \textup{(iv)} by taking
the maximum over the finite list.  It remains to prove
\textup{(i)}$\Longrightarrow$\textup{(iii)} and the
asserted generation.

Under \textup{(i)}, choose the complete generator
\eqref{conn:complete-generator}; Lemma
\ref{conn:generator-base-change} proves that it generates
every ordinary object over $\kappa$.  Put
\[
 A=GC_\kappa,\qquad S=\End(C_\kappa),\qquad
 E=\End_{\mathcal T_D}(A).
\]
For an arbitrary $X\in\mathcal T_D$, set
$V=\Hom_{\mathcal T_D}(A,X)$.
With ordinary composition multiplication this is a
right $E$-module by $v\cdot e=v\circ e$; indeed
$(v\cdot e_1)\cdot e_2=v\cdot(e_1e_2)$.
Naturality of \eqref{conn:full-adjunction} gives an
isomorphism of right $S$-modules
\[
 V_S\simeq\Hom_{\mathcal C_\kappa}(C_\kappa,\Psi X).
\]
The object $\Psi X$ belongs to $\add C_\kappa$.
Its Hom module is a summand of a finite free right
$S$-module, hence projective.
Proposition~\ref{conn:generator-algebra} gives
$J(E)=EJ(S)$, so
Lemma~\ref{conn:relative-projectivity} makes $V$
a projective right $E$-module.

Choose $m$ and an idempotent $p\in\Mat_m(E)$ such
that $V\simeq pE^m$.  The equality
$\End_{\mathcal T_D}(A^m)=\Mat_m(E)$ realizes $p$
as an actual horizontal idempotent.  Split it as
\[
 Q\xrightarrow{i}A^m\xrightarrow{r}Q,
 \qquad ri=1_Q,\quad ir=p.
\]
Writing $H=\Hom_{\mathcal T_D}(A,-)$, choose an
$E$-linear isomorphism $\alpha:HQ\to V$.
Every $E$-linear map $E^m\to HX$ is represented by
an actual map $A^m\to X$, by its values on the
standard basis.  Let $f:A^m\to X$ represent
$\alpha H(r)$, and put $q=fi:Q\to X$.
Then
\[
 H(q)=\alpha H(r)H(i)=\alpha.
\]
By naturality of the adjunction its restriction to
$S$ is $\Hom(C_\kappa,\Psi q)$.
Both $\Psi Q$ and $\Psi X$ belong to
$\add C_\kappa$.  On this category
$\Hom(C_\kappa,-)$ is fully faithful: this is the
matrix equality on finite direct sums, restricted to
the actual idempotent corners.  It therefore detects
$\Psi q$ as an isomorphism.
Lemma~\ref{conn:adjunction} reflects this isomorphism,
so $q:Q\to X$ is invertible.  Since $X$ was arbitrary,
\[
 \mathcal T_D=\add A.
\]
Proposition~\ref{conn:generator-algebra} identifies
the complete indecomposable list and its exact
$D$-residues.  The endomorphism-length inequality
follows from Proposition~\ref{conn:reflection}, now
applicable because \textup{(iii)} has been proved.

The coefficient calculation uses the one matrix
$U=\sum_i\omega_i\Xi_i$ in
\eqref{conn:coefficient-gauge}; the absorption lemma
applies to every such matrix.  The adjunction uses
the separate identities
\eqref{conn:coefficient-commutator}.  These are the
only requirements on the coefficient derivations.
\end{proof}

\begin{remark}[Restoring zero fibres]\label{conn:zero-fibres}
In a subsequent application to maps $u:U\to V(X)$,
splitting a vector-space complement of $\ker u$
separates a pure source summand.  Its unique
indecomposable type has endomorphism field $D$.
If some lower indecomposables have zero $V$-fibre,
write $X=X_+\oplus X_0$ with $V(X_0)=0$.
Then $(U,u,X)$ is the actual direct sum of
$(U,u,X_+)$ and $(0,0,X_0)$, with the usual
inclusions and projections.  The latter types retain
their original endomorphism rings.  Thus the exact
$D$ conclusion for the connection category on the nonzero fibres
extends to the entire restored category when every
original lower indecomposable, including each
zero-fibre one, has original residue $D$.
\end{remark}

\section{Subspaces and matched residue fields}\label{sec:subspaces}

Throughout this section, $O$ is a commutative Artin local ring with
separably closed residue field $\kappa$, and $D/\kappa$ is a finite purely
inseparable field extension. Write $d=[D:\kappa]$.
A finite $O$-linear coefficient category
means an idempotent-complete additive category $\mathcal C$ with an
additive generator and with all morphism modules of finite $O$-length.
Choose representatives $X_1,\ldots,X_s$ of its indecomposable objects.
Let
\[
 V:\mathcal C\longrightarrow\modu D
\]
be an additive $O$-linear functor, where the values are finite right
$D$-spaces and the central $O$-action on them factors through $\kappa$.
All categories below have their entire morphism sets.

\begin{definition}\label{def:match:categories}
The subspace category $\mathcal S(\mathcal C,V)$ has objects $(X,L)$,
where $X\in\mathcal C$ and $L\subseteq V(X)$ is a right $D$-subspace.  Its
morphisms $(X,L)\to(X',L')$ are all $f\in\Hom_{\mathcal C}(X,X')$ such
that $V(f)L\subseteq L'$; composition is composition in $\mathcal C$.
The raw-frame category $\mathcal F(\mathcal C,V)$ has objects
\[
 (U,u,X),\qquad u:U\longrightarrow V(X),
\]
with $U$ a finite right $D$-space and $u$ any $D$-linear map.  A morphism
$(U,u,X)\to(U',u',X')$ is a pair $(s,f)$ satisfying
\begin{equation}\label{eq:match:frame-square}
 V(f)u=u's,
 \qquad s\in\Hom_D(U,U'),\quad f\in\Hom_{\mathcal C}(X,X').
\end{equation}
Its composition is $(s',f')(s,f)=(s's,f'f)$.
The shape of a frame is $(c;n_1,\ldots,n_s)$, where
$c=\dim_DU$ and $X\cong\bigoplus_iX_i^{n_i}$.  For a subspace use
$c=\dim_DL$.  Finiteness at a fixed shape always concerns isomorphisms
over the given fields.
\end{definition}

The monic frames form a category equivalent to
$\mathcal S(\mathcal C,V)$: a morphism on their sources is uniquely
determined by its lower map.  For an arbitrary frame, a $D$-linear
complement to $\ker u$ gives an actual decomposition
\begin{equation}\label{eq:match:source-splitting}
 (U,u,X)\cong(\ker u,0,0)\oplus(U/\ker u,\overline u,X).
\end{equation}
Here the second summand is written using the chosen complement.  Thus
the only additional indecomposable in the raw-frame convention is
$(D,0,0)$, whose endomorphism ring is $D$.  Both categories are
idempotent complete: an idempotent pair splits $U$ and $X$, and
\eqref{eq:match:frame-square} makes $u$ respect the two splittings.

\begin{theorem}[The subspace theorem]\label{thm:subspaces}
Let $\mathcal C,V,D$ be as above.  If the Loewy lengths of the ordinary
endomorphism rings of all nonzero indecomposable objects of
$\mathcal S(\mathcal C,V)$ have a common upper bound, then
$\mathcal S(\mathcal C,V)$ is finite.  The equivalent assertion holds
for $\mathcal F(\mathcal C,V)$.
\end{theorem}

The proof will be completed in Section~\ref{sec:mixed}.  We first
establish the fixed-shape consequence, the capacity bounds, and the
case in which every nonzero fibre has residue field $D$.

\begin{lemma}\label{lem:match:fixed-shape}
Under the boundedness hypothesis of Theorem~\ref{thm:subspaces}, there
are only finitely many isomorphism classes at each fixed shape in
either of the two categories.
\end{lemma}
\begin{proof}
Put $G=\bigoplus_iX_i$, $E=\End_{\mathcal C}(G)$, and $W=V(G)$.
The equivalence $X\mapsto P_X=\Hom_{\mathcal C}(G,X)$ identifies
$\mathcal C$ with the finite right projective $E$-modules, and the
evaluation map gives a natural isomorphism
\[
 P_X\otimes_EW\xrightarrow{\ \sim\ }V(X).
\]
It is an isomorphism for $X=G$, then for finite sums, and then for
their actual idempotent summands.  In particular it intertwines every
morphism of $\mathcal C$ with its actual action on the fibre.

Set $B=E\times D$.  Regard $W$ as a $B$-bimodule $M$ supported in
$e_EMe_D$, with its given left $E$-action and right $D$-action.  A
finite right projective $B$-module is $Q=P_X\oplus U$, and
\[
 Q\otimes_BM=P_X\otimes_EW
\]
is supported at the $D$ factor.  Consequently a section over $Q$ of
the split bimodule pair
\[
 0\longrightarrow M\longrightarrow B\oplus M
   \longrightarrow B\longrightarrow0
\]
is exactly $\id_Q+T$, where $T:Q\to Q\otimes_BM$ is the map $u$ on
$U$ and zero on $P_X$.  The full section-preserving equation is
\eqref{eq:match:frame-square}.  Thus this is an equivalence with the
complete raw-frame category, including all ordinary endomorphisms.

For the left-projective convention of Theorem~\ref{thm:fixed-shape},
use $R=B^{\op}$ and $M^{\op}$.  A right $B$-module $Q$ is a left
$R$-module, and the tensor flip
\[
 Q\otimes_BM\longrightarrow M^{\op}\otimes_{B^{\op}}Q,
 \qquad q\otimes m\longmapsto m^{\op}\otimes q
\]
is well defined: the two images of $qb\otimes m=q\otimes bm$
are identified by the right $B^{\op}$-action on $M^{\op}$.  This
preserves every underlying map and its composition. The resulting
left split pair has derivation zero.
All its data have finite $O$-length.

By \eqref{eq:match:source-splitting}, the assumed bound holds for all
indecomposables of this split-pair category.  If
$L_i=\End(X_i)/J(\End(X_i))$, its projective-top dimension at the
specified shape is
\[
 \dim_\kappa(Q/QJ(B))
 =\sum_i n_i[L_i:\kappa]+c[D:\kappa].
\]
Theorem~\ref{thm:fixed-shape} therefore gives finiteness at this shape.
Restricting to monic frames proves the subspace assertion.
\end{proof}

\subsection{The whole action quotient and capacity}

Call $X_i$ live if $V(X_i)\ne0$.  If $Z$ is a direct sum of the other
coefficient objects, then every frame with target $X\oplus Z$ has the
actual direct summand $(0,0,Z)$.  There are only finitely many such
indecomposable pure targets; their endomorphism rings and residue
fields remain their original ones.  We may therefore first work on
the full additive subcategory of live coefficient objects.

For its generator $G$, let
\[
 E=\End_{\mathcal C}(G),\qquad
 I=\ker\bigl(E\longrightarrow\End_DV(G)\bigr),\qquad
 \Gamma=E/I.
\]
The image $\Gamma$ is a finite-dimensional $\kappa$-algebra, even
when $O$ has no coefficient-field section.  Indeed the central
maximal ideal of $O$ acts by zero on the fibre.  In a live primitive
corner, an element of $I$ cannot be a unit.  Its diagonal component
therefore belongs to the local radical; all components between
different indecomposable types already belong to $J(E)$.  Hence
$I\subseteq J(E)$, and $I^q=0$ for a fixed $q$.

Replace each lower Hom by its complete image on the fibre.  The
functor on raw frames is full: an arbitrary lift of an effective
lower map still satisfies \eqref{eq:match:frame-square}.  On the whole
endomorphism ring its kernel consists precisely of the pairs
$(0,f)$ with entries of $f$ in $I$.  The same exponent $q$ kills this
kernel at every multiplicity, since each entry of a $q$-fold matrix
product is a sum of $q$-fold products in $I$.  Lemma
\ref{lem:nilpotent-comparison} gives
\begin{equation}\label{eq:match:nilpotent-comparison}
 \LL\End_{\rm eff}(X)
 \leq\LL\End_{\rm original}(X)
 \leq q\,\LL\End_{\rm eff}(X).
\end{equation}
Units lift, so the functor reflects isomorphisms and
indecomposability, and preserves primitive residue division rings.
The effective additive category includes all idempotent summands:
idempotents lift through the same nilpotent ideal.

Throughout the capacity, classification, support, and normalization
arguments below, assume that the raw-frame category has finitely many
isomorphism classes at each fixed shape.
Lemma~\ref{lem:match:fixed-shape} supplies this hypothesis under the
boundedness assumption of Theorem~\ref{thm:subspaces}.

We will repeatedly use the following form of the orbit-dimension
argument.  Suppose all $\kappa$-points of an affine cell of dimension
$N$ define objects of one shape, and actual isomorphism implies an
orbit relation under a group of dimension $g$.  Suppose also that
the common scalar $\kappa^\times$ acts trivially on the parameters.
Then fixed-shape finiteness forces $N<g$.  To see the one-dimensional
loss without a smoothness assumption, cover the group by the finitely
many open sets where one chosen $\kappa$-coordinate is nonzero, and
multiply the entire group tuple by its reciprocal.  This leaves its
action unchanged and sets that coordinate to one.  Each orbit is
therefore contained in a finite union of rational images of dimension
at most $g-1$.  Finitely many such orbit closures cannot contain all
points of an affine $N$-cell when $N\geq g$, since $\kappa$ is
infinite.  This is also a direct instance of
Lemma~\ref{lem:orbit-dimension}.

\begin{lemma}[Layer and repeated-grade capacity]\label{lem:match:capacity}
Let $X$ be a live indecomposable coefficient object, put
$W=V(X)$ and
$R=\im(\End_{\mathcal C}(X)\to\End_DW)$,
and let $L=R/J(R)$. Embed $L,D$ in a common algebraic
closure of $\kappa$. Put
\[
 F=LD,\qquad l=[L:\kappa],\quad
 f=[F:\kappa],\qquad
 v=\frac{f^2}{ld}=[F:L][F:D].
\]
If a nonzero layer $J(R)^iW/J(R)^{i+1}W$ has composition length $m$
as an $L$--$D$ bimodule, then $m^2v<4$.  If $W$ has $t$ composition
factors as an $R$--$D$ bimodule, then $tv<4$.
Consequently every nonzero $R$-radical layer is the simple bimodule
$F$.  If $L\ne D$, then $W=F$, $R=L$, and $v$ is either $2$ or $3$.
If $L=D$, then $W$ is uniserial as a left $R$-module and
$\dim_DW\leq3$.
\end{lemma}
\begin{proof}
The fields $L,D$ are finite purely inseparable extensions of
$\kappa$ by Lemma~\ref{lem:division-fields}.  The multiplication map
$L\otimes_\kappa D\to F$ has nilpotent kernel: in positive
characteristic choose a common $p$-power carrying both fields into
$\kappa$, and apply that power to an element of the kernel.  Its
quotient is the field $F$, so the tensor algebra is local with unique
simple module $F$.  In characteristic zero the fields equal
$\kappa$.  Thus the layer
$W_i=J(R)^iW/J(R)^{i+1}W$ has $\kappa$-dimension $mf$.

At lower multiplicity $n$, fix a $D$-linear section of $W_i$ into
$J(R)^iW$ and lift every raw map $A:D^c\to W_i^n$.  An actual
isomorphism preserves the $R$-radical filtration and gives the
necessary equation
\[
 P_{W_i}A=A'Q,
 \qquad P\in\operatorname{GL}_n(L),\quad
 Q\in\operatorname{GL}_c(D),
\]
where $P_{W_i}$ is the actual $L$-action, including any initially
nonsplit bimodule structure.  The parameter dimension is $mfnc$;
the group dimension is $ln^2+dc^2$.  Common $\kappa$-scalars act
trivially.  Hence
\begin{equation}\label{eq:match:layer-capacity}
 ln^2+dc^2-mfnc\geq1.
\end{equation}
Take $c=mfn/(2d)$ after multiplying $n$ to clear denominators.  The
left side becomes $ln^2(1-m^2v/4)$, proving $m^2v<4$.  Since
$v\geq1$, the positive integer $m$ is one.

For the second assertion choose an $R$--$D$ composition flag of $W$.
Such a flag exists because $R\otimes_\kappa D$ is Artinian.  Its
simple factors are $F$; on every copied grade of $W^n$ an actual
lower map induces the same matrix $P\in\Mat_n(L)$.  The action on a
simple grade is unique because the field extensions are purely
inseparable.  In each of $t$ selected grades choose independently a
$D$-subspace of dimension $c=fn/(2d)$, and lift their direct sum by
fixed $D$-linear sections of the flag.  Intersecting this subspace
with the flag recovers the chosen associated-graded subspaces:
the last nonzero grade of a vector cannot be cancelled by vectors
from earlier sections.  Thus actual isomorphism forces the tuple
of subspaces to be carried to the other tuple by the single head
$P\in\operatorname{GL}_n(L)$.
Each Grassmannian cell has dimension $dc(fn/d-c)$ over $\kappa$.
The necessary dimension inequality is therefore
\begin{equation}\label{eq:match:grade-capacity}
 \frac{tf^2n^2}{4d}<ln^2,
 \qquad\text{or equivalently}\qquad tv<4.
\end{equation}
These are rational choices of dimensions made integral by scaling;
no extension of the field of isomorphism is being made.

If $L\ne D$, then $v\geq2$, so $t=1$.  The radical of $R$ kills
this simple bimodule, and faithfulness gives $J(R)=0$.  Hence
$R=L$ and $W=F$.  The integer $v$ is a power of the characteristic,
and $1<v<4$ leaves only $2$ and $3$; one of $L,D$ is then contained
in the other.

If $L=D$, each $R$-radical layer has right $D$-dimension one.  Its
left residue action is a $\kappa$-embedding $D\to D$, hence is the
identity.  It is thus simple even as a left $R$-module.  For any
nonzero left $R$-submodule $H\subseteq W$, whether or not it is
$D$-stable, choose $i$ with $H\subseteq J(R)^iW$ but
$H\nsubseteq J(R)^{i+1}W$.  Simplicity gives
$J(R)^iW=H+J(R)^{i+1}W$.  The quotient by $H$ equals its product
with $J(R)$ and is zero by nilpotence.  Thus $H=J(R)^iW$.
Finally \eqref{eq:match:grade-capacity}, with $v=1$, gives $t\leq3$.
\end{proof}

\begin{lemma}[Zero-cross capacity]\label{lem:match:zero-cross}
Suppose two selected fibre coordinates belonging to different
coefficient types have own residue fields $L_1,L_2$, dimensions
$f_i$ over $\kappa$, and all actual
coefficients between them vanish in both directions.  Each may be
a grade of an invariant flag, provided the diagonal action on that
grade is the indicated residue action.  Set
$l_i=[L_i:\kappa]$ and $v_i=f_i^2/(l_i d)$.  Then
\begin{equation}\label{eq:match:zero-cross}
 v_1+v_2<4.
\end{equation}
\end{lemma}
\begin{proof}
Write $W_i$ for the selected right $D$-space or flag quotient, so that
$\dim_\kappa W_i=f_i$, with its indicated $L_i$-action.
Choose right $D$-linear sections for the flag quotients.
Take every raw map from $D^c$ to $W_1^a\oplus W_2^b$, setting all
other input coordinates to zero. On these two rows an actual
isomorphism supplies heads in
$\operatorname{GL}_a(L_1)$ and $\operatorname{GL}_b(L_2)$ and a
source matrix in $\operatorname{GL}_c(D)$.  The selected cross terms
are zero; exterior rows can only impose further conditions.  The
parameter and group dimensions are respectively
$c(f_1a+f_2b)$ and $l_1a^2+l_2b^2+dc^2$.  Hence
\[
 l_1a^2+l_2b^2+dc^2-c(f_1a+f_2b)\geq1.
\]
At $a=f_1c/(2l_1)$ and $b=f_2c/(2l_2)$, with denominators cleared,
the left side is $dc^2(1-(v_1+v_2)/4)$, which proves the claim.
\end{proof}

\subsection{All matched own actions and rectangular images}

For the remainder of this section every live coefficient object has
residue field $D$, identified as a $\kappa$-field.  This identification
has no choice: a purely inseparable field admits at most one
$\kappa$-embedding into another field.  Give each fibre an ordered
right $D$-basis adapted to its uniserial radical flag, with the top
first.  A basis position will be called a grade.  A coefficient
object with one, two, or three grades will be called a singleton,
double, or triple, respectively.

\begin{lemma}\label{lem:match:own}
In these bases the complete own action rings are exactly
\begin{align*}
 r=1:&\quad D,\\
 r=2:&\quad DI_2\oplus DE_{21},\\
 r=3:&\quad DI_3\oplus DE_{21}\oplus DE_{32}\oplus DE_{31},
\end{align*}
or, in the remaining length-three case,
\begin{equation}\label{eq:match:derivative-corner}
 \left\{aI_3+b(E_{21}+E_{32})+cE_{31}
                    -\delta(a)E_{32}:a,b,c\in D\right\},
\end{equation}
where $\delta:D\to D$ is a $\kappa$-derivation.  In the last case
every amplified rectangular own map is exactly
\begin{equation}\label{eq:match:rectangular-own}
 R(A,B,C)=
 \begin{pmatrix}A&0&0\\ B&A&0\\ C&B-\delta(A)&A\end{pmatrix},
\end{equation}
where $A,B,C$ are arbitrary $D$-matrices of the same rectangular
size and $\delta$ acts entrywise.
\end{lemma}
\begin{proof}
Every matrix is lower triangular with a common diagonal entry
$a\in D$, and the radical is strictly lower triangular.  In length
two its nonzero $(2,1)$ coordinate is multiplied by $a$ when we
multiply by any actual lift of $a$.  Hence the radical is $DE_{21}$.
Subtracting this actual radical part from a lift gives $aI_2$.

In length three, $J(R)^2W\ne0$, so $J(R)^2\ne0$.  It is supported
at $(3,1)$, and multiplication by arbitrary actual residue lifts
gives $J(R)^2=DE_{31}$.  The image of $J(R)$ in its two adjacent
coordinates $(2,1),(3,2)$ is a $D$-subspace: for an actual lift $r_a$
and $j\in J(R)$,
\[
 (r_aj)_{21}=a j_{21},\qquad (r_aj)_{32}=a j_{32}.
\]
Both coordinate projections are nonzero.  If this image has
dimension two, the radical is the entire strict lower triangle,
and subtraction gives all scalar diagonals.

Otherwise choose an actual radical element with both adjacent
entries nonzero and use a cyclic basis $(v,Nv,N^2v)$ to make it
$N=E_{21}+E_{32}$.  The radical is then
$DN\oplus DE_{31}$.  For an arbitrary lift
$aI_3+uE_{21}+vE_{32}+wE_{31}$, subtract the actual element
$uN+wE_{31}$.  The result
\[
 \sigma(a)=aI_3+\eta(a)E_{32}
\]
is the unique lift with zero strict first column.  Uniqueness proves
additivity.  Since $E_{32}^2=0$, multiplication proves
$\eta(ab)=a\eta(b)+\eta(a)b$.  For $a\in\kappa$, the scalar matrix
already lies in $R$, so $\eta(a)=0$.  Taking $\delta=-\eta$ gives
\eqref{eq:match:derivative-corner}.  This constructs a genuine
coefficient-field section; no separable splitting theorem is used.
It need not be central, since
$[\sigma(a),N]=-\delta(a)E_{31}$.

The full rectangular Hom is obtained by putting arbitrary elements
of the own ring in each multiplicity entry, which gives
\eqref{eq:match:rectangular-own}.  Its complete multiplication is
\begin{equation}\label{eq:match:own-product}
 R(A,B,C)R(X,Y,Z)
 =R\bigl(AX,BX+AY,CX+(B-\delta(A))Y+AZ\bigr).
\end{equation}
Indeed the $(3,2)$ block of the left side is
$(B-\delta(A))X+A(Y-\delta(X))$; the prescribed block on the
right is $BX+AY-\delta(AX)$.  These are equal by
$\delta(AX)=\delta(A)X+A\delta(X)$.  The $(2,1)$ and $(3,1)$
blocks are respectively $BX+AY$ and
$CX+(B-\delta(A))Y+AZ$, and the diagonal is $AX$.  This also
checks the order of all multiplicity matrices.
\end{proof}

For distinct coefficient objects $X,Y$, write
$B_{YX}=\im\Hom_{\mathcal C}(X,Y)\subseteq\Mat_{r_Y\times r_X}(D)$.
This is the whole effective image.  A supported position $(i,j)$
dominates $(u,v)$ if $i\leq u$ and $j\geq v$.  A step is a supported
position not strictly dominated by another supported position.  Let
$S(B_{YX})$ be the sum of the individual $D$-coordinate lines
strictly dominated by a step.

\begin{lemma}[Strict saturation before scalar linearity]
\label{lem:match:saturation}
For every distinct $X,Y$ one has $S(B_{YX})\subseteq B_{YX}$.
Consequently $B_{YX}$ is a $D$-subspace.  It has a basis consisting
of individual matrix units and matrices with two nonzero entries,
one in each of two distinct rows and columns, in increasing order.
The only image with more than one two-coordinate direction whose
individual coordinate lines are absent
is a full-support plane in the three diagonal coordinates of two
distinct triples, containing no coordinate axis.  Such a plane has
exactly three two-coordinate directions and any two form a basis.
\end{lemma}
\begin{proof}
Every own action contains the actual shift
$N_r=\sum_{i=1}^{r-1}E_{i+1,i}$.  Left multiplication moves entries
down and right multiplication moves them left.  If $(i,j)$ is a
step of a matrix $\phi$ with nonzero coefficient there, then
$N_{r_Y}^{r_Y-i}\phi N_{r_X}^{j-1}$ has only its bottom-left entry
nonzero: any other surviving entry would dominate the step.  A
genuine residue lift multiplies this entry by any $a\in D$, without
a further tail.  Thus its entire individual line is present.
Whenever lower tails have already been obtained, the same operation
with residue lifts fills an isolated next coordinate; the additional
tails can be subtracted inside the image.  For a single step this
gives every strict dominated coordinate by descending induction on
the rectangle, using $N_{r_Y}^{u-i}\phi N_{r_X}^{j-v}$ at $(u,v)$.

For two steps choose $\phi$ with both coefficients nonzero.  Such a
choice uses only $\kappa$-linearity and the infinitude of $\kappa$.
Write $L\phi=N_{r_Y}\phi$ and $R\phi=\phi N_{r_X}$.
The table uses a $3\times3$ array with positions outside the actual
rectangle omitted. After the bottom-left line and the
previously listed tails have been removed, the eight ordinary
patterns are exhausted by the following table.  Each listed
coefficient is a nonzero original step coefficient.
\begin{center}
\begin{tabular}{ll}
\toprule
Steps&Successive operations and new individual lines\\
\midrule
$(1,1),(2,2)$&$R:E_{21}$; $L:E_{32}$\\
$(1,1),(2,3)$&$R^2:E_{21}$; $LR:E_{32}$; $R:E_{22}$; $L:E_{33}$\\
$(1,1),(3,2)$&$L:E_{21}$\\
$(1,1),(3,3)$&$L:E_{21}$; $R:E_{32}$\\
$(1,2),(3,3)$&$L^2:E_{32}$; $LR:E_{21}$; $L:E_{22}$; $R:E_{11}$\\
$(2,1),(3,2)$&only the bottom-left line $E_{31}$ is required\\
$(2,1),(3,3)$&$R:E_{32}$\\
$(2,2),(3,3)$&$L:E_{32}$; $R:E_{21}$\\
\bottomrule
\end{tabular}
\end{center}
The deletion rule includes smaller rectangles: a line outside them
is not required, and its operation is omitted.  For example, in the
second row $R^2\phi$ isolates the coefficient at $(2,3)$ at $(2,1)$;
$LR\phi$ isolates it at $(3,2)$ modulo $(3,1)$; $R\phi$ then
isolates $(2,2)$; and $L\phi$ isolates $(3,3)$.  All rows use only
these shifts and subtraction of the previously obtained lower lines.

The remaining two-step pattern is $(1,2),(2,3)$.  In a $2\times3$
rectangle write
\[
 \phi=\begin{pmatrix}x&a&0\\y&z&b\end{pmatrix},\qquad ab\ne0.
\]
The actual products are
\[
 \phi N_3^2=bE_{21},\qquad
 N_2\phi=xE_{21}+aE_{22},\qquad
 \phi N_3=aE_{11}+zE_{21}+bE_{22}.
\]
They fill $DE_{21},DE_{22},DE_{11}$ in that order.  This proves the
rectangular case.

Consider its $3\times3$ case.  Here $(B_{YX})_{13}=0$.  Choose
$\phi$ with $\phi_{12}=a\ne0$, $\phi_{23}=b\ne0$.  For a suitable
$c\in\kappa^\times$ the actual cross map
\[
 \psi=\phi N_3+cN_3\phi
\]
is lower triangular with invertible diagonal $(a,b+ca,cb)$.
Only finitely many $c$ are excluded.  If $g\in B_{XY}$, then
$g\psi$ belongs to the own radical of $X$.  Multiplication by the
lower triangular inverse of $\psi$ shows that $g$ is strictly
lower triangular.  The diagonal entries of $g\phi$ then give
$g_{21}a=g_{32}b=0$, so $B_{XY}\subseteq DE_{31}$.

If $B_{XY}=0$, take multiplicities $X^2\oplus Y^2$ and source
$U=D\oplus D\oplus D^2\oplus D\oplus D$.
Let $e_1,e_2$ be the standard columns of $D^2$. Use the following
five independent source blocks, with $\lambda\in\kappa$:
\begin{center}
\begin{tabular}{cl}
\toprule
Block&Nonzero grade entries\\
\midrule
1&$X_1:e_1$\\
2&$X_2:e_2$\\
3&$X_3:I_2$, $Y_1:I_2$\\
4&$Y_2:e_1+e_2$\\
5&$Y_3:e_1+\lambda e_2$\\
\bottomrule
\end{tabular}
\end{center}
The grades used by different blocks are disjoint. In block 3 the
two cross coefficients are zero, because $(B_{YX})_{13}=0$ and
$B_{XY}=0$. Let $H=(H_{rs})$ be an arbitrary source isomorphism
between parameters $\lambda,\mu$. Reading the indicated rows gives
\[
 P_X=P_Y=H_{33}=:P,\qquad
 Pe_1=e_1H_{11},\qquad Pe_2=e_2H_{22},
\]
\[
 P(e_1+e_2)=(e_1+e_2)H_{44},\qquad
 P(e_1+\lambda e_2)=(e_1+\mu e_2)H_{55}.
\]
The first two one-dimensional equations give
$P=\operatorname{diag}(a,b)$ with $ab\ne0$. The fourth block gives
$a=b$, and the fifth gives $H_{55}=a$ and $a\lambda=a\mu$.
Thus $\lambda=\mu$. The other source blocks occupy different
grades, so these equations hold with all source blocks and lower
tails retained. These are actual monic
objects of one shape, contradicting Lemma~\ref{lem:match:fixed-shape}.
It follows that $B_{XY}=DE_{31}$, since a nonzero coefficient is
filled by genuine residue multiplication.

Now $E_{31}\phi=\phi_{11}E_{31}+aE_{32}$ and
$\phi E_{31}=bE_{21}+\phi_{33}E_{31}$ supply independent adjacent
radical entries in the two own corners.  Together with their
existing shifts these make both own radicals full strict triangles.
The operations $L^2\phi$ and $R^2\phi$ first give $E_{32}$ and
$E_{21}$ modulo $E_{31}$.  Next $E_{21}\phi$ gives $E_{22}$,
$E_{32}\phi$ gives $E_{33}$, and $\phi E_{21}$ gives $E_{11}$,
after subtracting the obtained tails.  This fills the entire
exceptional strict cone.

Three steps are possible only at $(1,1),(2,2),(3,3)$; every matrix
in the image is then lower triangular.  Its diagonal image is
already a $D$-subspace, because actual residue lifts act there by
scalar multiplication.  Suppose it were the line generated by
$(\alpha_1,\alpha_2,\alpha_3)$, with all $\alpha_i\ne0$.
An actual lift of this vector is invertible lower triangular, so
the reverse image is strictly lower triangular.  Use the graph
frames
\[
 \begin{pmatrix}I_3\\ L_\lambda\end{pmatrix},
 \qquad L_\lambda=\operatorname{diag}(0,1,\lambda),
 \qquad\lambda\in\kappa.
\]
An arbitrary full lower isomorphism and source isomorphism satisfy
\begin{equation}\label{eq:match:three-diagonal-family}
 A+GL_\lambda=P,\qquad
 B+CL_\lambda=L_\mu P.
\end{equation}
Write the own heads of $A,C$ as $a,c\in D^\times$ and
$\operatorname{diag}B=t(\alpha_1,\alpha_2,\alpha_3)$.  Since $G$
is strictly lower triangular, the diagonal of $P$ is $(a,a,a)$.
The three diagonal equations in the second equality give,
successively, $t\alpha_1=0$, $c=a$, and $a\lambda=a\mu$.
Thus $\lambda=\mu$, another contradiction at a fixed shape.
The diagonal image has dimension at least two.  For any one
diagonal coordinate there is a vector retaining it and killing
another coordinate: otherwise its nonzero coordinate functional
would be proportional to both others, making the image a line.
A lift of such a vector has at most two steps, and the preceding
calculations fill the strict cone below the retained coordinate.
Doing this for all three coordinates proves strict saturation.

Only now use a possibly noncentral section from
\eqref{eq:match:derivative-corner}.  The difference between $aI$ and
the actual $\sigma(a)$ is $\delta(a)E_{32}$.  Its product on either
side of a cross map has every coordinate strictly below a supported
coordinate and hence lies in the already filled strict cone.
It follows that external scalar multiplication by $a$ preserves the
whole image.  Thus $B_{YX}$ is $D$-linear.

Modulo its independent strict-cone lines, the image occupies its
step coordinates.  One step gives an individual line.  Two steps
give either two individual lines or a single full-support tied line.
For three steps the dimension is at least two.  Dimension three
gives three individual lines.  A plane containing an axis is that
axis plus a tied line on the other two coordinates.  A plane
containing no axis has an equation
\[
 \alpha z_1+\beta z_2+\gamma z_3=0,
 \qquad\alpha\beta\gamma\ne0.
\]
Its intersections with the three coordinate planes are exactly its
three two-coordinate directions.  This proves the complete list.
Every strict-cone line is independently present, and distinct
$e_Y\Gamma e_X$ are independent blocks; no tied coefficient has
been replaced by two independent ones.
\end{proof}

Call an actual individual matrix unit a prime, and a matrix spanning
one of the nonprime two-coordinate directions a thin double.
Normalize the coefficient at its first, smaller row and column to
one.  The own tied direction $E_{21}+E_{32}$ is included in this
terminology.  All own radicals and cross images are now $D$-linear,
although a ring in \eqref{eq:match:derivative-corner} need not be.
Let $J$ be their sum.  It is the actual radical of $\Gamma$, with
$J^{q_J}=0$ for a fixed exponent $q_J$.

At arbitrary multiplicities the complete cross Hom is
$\Mat_{m\times n}(B_{YX})$.  If $b_1,\ldots,b_t$ is the basis just
constructed, every element is uniquely
\begin{equation}\label{eq:match:full-cross-rectangle}
 \sum_{a=1}^t C_a\otimes b_a,
 \qquad C_a\in\Mat_{m\times n}(D),
\end{equation}
with the $C_a$ independent.  The own rectangles are exactly
\eqref{eq:match:rectangular-own} or their explicitly listed scalar
forms.  All products are ordinary block-matrix products.

\subsection{Support restrictions obtained from actual subspaces}

Put $p<q$ if an element of $J$ has a nonzero coefficient from grade
$p$ to grade $q$.  This is a strict partial order.  Indeed each prime
or thin double is an order-preserving partial injection on the
ordered grade bases.  A prescribed composable coordinate path in
such matrices has exactly one surviving contribution in the
product, so it is nonzero.  This proves transitivity.  A support
cycle would similarly produce an actual radical product with a
nonzero own diagonal entry, which is impossible.  The own shifts
give the chain of grades within each coefficient object.  Write
$p\parallel q$ for incomparable grades; this means that both actual
coefficient directions are zero.

\begin{lemma}[Necessary head equations]\label{lem:match:head-markers}
Give coefficient object $X_i$ multiplicity $n_i$.  For each source
block choose a subspace of a sum of grade spaces, using at most one
grade of each coefficient object and pairwise incomparable grades
within that block.  Suppose different source blocks use disjoint
grades.  Then every actual isomorphism of the resulting frames
carries all these subspaces to their counterparts by the tuple of
residue heads $P_i\in\operatorname{GL}_{n_i}(D)$.
Consequently all triple grades are mutually comparable, and there
is no two- or three-cycle of incomparabilities in which each
coefficient object has distinct grades at its two incidences.
\end{lemma}
\begin{proof}
Let $f_a$ be an injective matrix presenting the subspace in source
block $a$, and write $H$ for an arbitrary full source isomorphism.
Read \eqref{eq:match:frame-square} on input block $a$ and its
support rows.  The cross terms from this input vanish by
incomparability; no other source block occupies those rows.  Hence
\begin{equation}\label{eq:match:marker-equation}
 \left(\bigoplus_iP_i\right)f_a=f'_aH_{aa}.
\end{equation}
The left side is injective, so $H_{aa}$ is invertible.  Thus the
assertion is a necessary consequence of every actual isomorphism,
including one that mixes the source summands.

If a grade of one triple were incomparable with a grade of another,
give both triples multiplicity $2n$.  Use a
$\operatorname{Gr}_D(2n,4n)$ cell on this pair and four independent
$\operatorname{Gr}_D(n,2n)$ cells on their other grades.  The
parameter dimension is
\[
 (4+1+1+1+1)dn^2=8dn^2,
\]
equal to the head-group dimension $d((2n)^2+(2n)^2)$.  The common
scalar stabilizer contradicts fixed-shape finiteness.  The own
chains were already ordered, so all triple grades form a total
order.

For an incomparability cycle of length $k=2$ or $3$, give every
coefficient object on it multiplicity $n$, and put a
$\operatorname{Gr}_D(n,2n)$ cell on each edge.  At the two incidences
of each object the grades are distinct, so the source supports are
disjoint.  Both parameter and group dimensions are $kdn^2$.
Equation~\eqref{eq:match:marker-equation} and the scalar stabilizer
again contradict fixed-shape finiteness.
\end{proof}

\begin{lemma}[The global double restriction]
\label{lem:match:global-double}
For every triple $A$,
\begin{equation}\label{eq:match:H4}
 \#\{a\text{ a grade of }A:
       \text{some grade of some double is incomparable with }a\}
 \leq1.
\end{equation}
The quantifier ranges jointly over all doubles and all their grades.
\end{lemma}
\begin{proof}
Suppose distinct grades of $A$ have the two forbidden incidences.
First let the doubles be distinct, say $B,C$.  Take multiplicities
$A^{4n},B^{2n},C^{2n}$.  The following five independent cells have
disjoint grade supports:
\begin{center}
\begin{tabular}{lc}
\toprule
Cell&Dimension over $\kappa$, divided by $dn^2$\\
\midrule
$\operatorname{Gr}_D(2n,4n)$ at the unused $A$ grade&4\\
$\operatorname{Gr}_D(3n,6n)$ at the first incomparable pair&9\\
$\operatorname{Gr}_D(3n,6n)$ at the second incomparable pair&9\\
$\operatorname{Gr}_D(n,2n)$ at the unused $B$ grade&1\\
$\operatorname{Gr}_D(n,2n)$ at the unused $C$ grade&1\\
\bottomrule
\end{tabular}
\end{center}
On each paired cell require that the projection to $D^{4n}$ be
injective and the projection to $D^{2n}$ be surjective.  These
conditions define a nonempty open set: take a $3n$-dimensional
subspace of $D^{4n}$ and the graph of a surjection from it to
$D^{2n}$.  They do not change its dimension.  The total parameter
dimension is $24dn^2$, equal to
$d((4n)^2+(2n)^2+(2n)^2)$.  Lemma~\ref{lem:match:head-markers} and
the scalar stabilizer exclude this case.

If the two incidences use the two different grades of a single
double, they are the forbidden two-cycle.  It remains to treat a
single double $B$ and the same grade $b$ used twice.  Order the
incomparable $A$ grades as $a_i<a_j$; let $a_k$ be the remaining
grade and $c$ the other grade of $B$.  Give $A$ multiplicity $4n$,
and give $B$ multiplicity $4n$ with a fixed vector-space
decomposition $D^{4n}=B^{(1)}\oplus B^{(2)}$, each summand of
dimension $2n$. Its full residue head is
\[
 P_B=\begin{pmatrix}U&V\\ W&Z\end{pmatrix}
       \in\operatorname{GL}_{4n}(D).
\]
Choose the following source blocks; $A_0,E_1,E_2$ are inclusion
matrices, $A_2,A_3$ are injective, and $B_1,C_1$ are surjective.
Write $\iota_1,\iota_2$ for the artificial summand inclusions.
\begin{center}
\begin{tabular}{cccl}
\toprule
Block&Source dimension&$A$ entries&$B$ entries\\
\midrule
1&$2n$&$a_k:A_0$&zero\\
2&$3n$&$a_i:A_2$&$b:\iota_1B_1$\\
3&$3n$&$a_j:A_3$&$b:\iota_2C_1$\\
4&$n$&zero&$c:\iota_1E_1$\\
5&$n$&zero&$c:\iota_2E_2$\\
\bottomrule
\end{tabular}
\end{center}
The two paired cells and the three marks again have dimensions
$(9,9,4,1,1)dn^2$.  The combined frame is monic: the first three
blocks have injective projections to distinct $A$ grades, and the
last two use complementary summands at $c$.

The only zero coefficients used below are
\[
 a_j\longrightarrow a_i=0,
 \qquad a_i\leftrightarrow b=0,
 \qquad a_j\leftrightarrow b=0.
\]
These statements hold in every one of the following cases; no
reordering of the actual grades is made:
\begin{center}
\begin{tabular}{ccc}
\toprule
$(i,j)$&Repeated grade&Reason for the first zero coefficient\\
\midrule
$(1,2)$&$b=B_1$ or $B_2$&the own lower-triangular flag\\
$(1,3)$&$b=B_1$ or $B_2$&the own lower-triangular flag\\
$(2,3)$&$b=B_1$ or $B_2$&the own lower-triangular flag\\
\bottomrule
\end{tabular}
\end{center}
For an arbitrary actual isomorphism, let $H=(H_{rs})$ be its entire
source matrix.  The indicated input columns and output rows of
the full equation give
\begin{align}
 0&=A'_2H_{23},& VC_1&=B'_1H_{23},\label{eq:match:repeat-zero}\\
 P_AA_2&=A'_2H_{22},& UB_1&=B'_1H_{22},\label{eq:match:repeat-pair1}\\
 P_AA_3&=A'_3H_{33},& ZC_1&=C'_1H_{33},\label{eq:match:repeat-pair2}\\
 P_AA_0&=A'_0H_{11}.&&\label{eq:match:repeat-mark}
\end{align}
The first equation uses source 3 at $a_i$; the second uses source 3
at the first projection of $b$.  Injectivity of $A'_2$ gives
$H_{23}=0$, and surjectivity of $C_1$ then gives $V=0$.  Since
$P_B$ is invertible, $U$ and $Z$ are invertible.  The lower block
$W$ remains: for example source 2 at the second projection of $b$
gives $WB_1=C'_1H_{32}$.  Other own tails and cross rectangles give
further equations, none of which change
\eqref{eq:match:repeat-pair1}--\eqref{eq:match:repeat-mark}.

Put $U_r=\im E_r$.  Reading sources 4 and 5 at $c$ gives the whole
subspace equality
\[
 P_B(U_1\oplus U_2)=U'_1\oplus U'_2.
\]
Because $V=0$, projection to the first summand and then restriction
to the second give
\[
 UU_1=U'_1,\qquad ZU_2=U'_2,
\]
where invertibility and equal dimensions upgrade inclusions to
equalities.  The retained block only adds $WU_1\subseteq U'_2$.
Equations \eqref{eq:match:repeat-pair1} and
\eqref{eq:match:repeat-pair2} also make $H_{22},H_{33}$ invertible.
Thus every actual isomorphism implies an orbit relation for the
five independent cells under the diagonal tuple
\[
 (P_A,U,Z)\in
 \operatorname{GL}_{4n}(D)\times
 \operatorname{GL}_{2n}(D)\times
 \operatorname{GL}_{2n}(D).
\]
This group has dimension $24dn^2$ and the common scalar acts
trivially. This necessary orbit relation gives the same capacity
contradiction. The three cases exhaust any two
incidences, proving \eqref{eq:match:H4}.
\end{proof}

\subsection{Actual products, synchronized paths, and the pair budget}

For coefficient objects $A,B$, write $J(A,B)$ for the radical
morphisms from $A$ to $B$: this is the entire cross image when
$A\ne B$, and the own radical when $A=B$.  A thin direction
$h\in J(A,B)$ is called long if, for at least one fixed coefficient
object $C$, it belongs to the linear product space
\begin{equation}\label{eq:match:fixed-middle}
 J(C,B)J(A,C)
 =\operatorname{span}_D\{gf:f\in J(A,C),\ g\in J(C,B)\}.
\end{equation}
It is short otherwise. The intermediate object $C$ is fixed in
each product space, and both factors are radical. A thin direction is
strong when it is the unique nonprime thin direction in its whole
coefficient space, and weak when it belongs to the three-direction
plane of Lemma~\ref{lem:match:saturation}.

\begin{lemma}[Pure products through a fixed object]
\label{lem:match:thin-products}
If a thin direction belongs to \eqref{eq:match:fixed-middle}, it is,
up to a nonzero scalar, a single product of two thin doubles.  Both
factor coefficient spaces have a unique thin direction, and both
coordinate paths survive.  Recursively, every long thin direction
is an actual product of strong short thin doubles, with two
surviving coordinate paths of equal length.
\end{lemma}
\begin{proof}
A coordinate of a thin double is nonprime: if its individual unit
were available, subtraction would make the other unit available as
well.  Expand both factors in prime/thin bases.  A term contributing
to a nonprime output coordinate cannot have a prime factor or only
one surviving path; either would produce the forbidden individual
unit.  Its factors are therefore thin doubles with both paths
surviving.

Their two middle support sets coincide.  If the first factor space
had three thin directions, replace the chosen direction by the one
retaining one participating coordinate and using the third
coordinate.  The second factor kills that third middle coordinate,
so the product has precisely the forbidden individual output
coordinate.  This is impossible.  Replacing the second factor in
the corresponding way proves that its space also has a unique thin
direction.

For the fixed $C$, all terms that contribute to any nonprime
coordinate are now proportional to the product of these two unique
directions.  The remaining terms lie on available prime lines.
The pure two-coordinate product cannot have one prime coordinate,
because subtracting that coordinate would isolate its nonprime
one.  It therefore has no prime-coordinate component.  The desired
thin double also has no such component, so equality modulo the
prime-coordinate space is actual proportionality.  Normalizing
the first coordinate gives an actual two-factor product.

When a factor is long, apply this assertion to that factor and
replace it by two radical factors.  Both of its paths are
subdivided simultaneously.  Each replacement increases the number
of factors in the same nonzero radical product; $J^{q_J}=0$
prevents $q_J$ factors.  The process terminates at short factors.
Every factor space produced in this process has its unique thin
direction, so all terminal factors are strong.  The simultaneous
subdivisions keep the two paths equal in length.
\end{proof}

\begin{lemma}[Reduced choice and synchronized replacement]
\label{lem:match:synchronous}
Choose a thin basis in each three-direction plane so that every
long direction is retained.  Such a choice exists.  Suppose an
occurrence $u\to w$ of a selected short thin double has
$u<v<w$.  Let its designated mate be $\overline u\to\overline w$.
Then the endpoint coefficient objects are distinct triples $A,B$,
the coefficient object containing $v$ differs from both, and the
selected pair is weak.  It is the only selected short pair from
$A$ to $B$.  If $u^*,w^*$ are the remaining third grades of these
triples, there are paths
\begin{equation}\label{eq:match:H3-paths}
 \begin{split}
 P&=(x_0=u,x_1,\ldots,x_m=w),\\
 P^*&=(y_0=u^*,y_1,\ldots,y_m=w^*)
 \end{split}
\end{equation}
such that for every $0\leq i<m$ the two occurrences
$x_i\to x_{i+1}$ and $y_i\to y_{i+1}$ are the designated mates of
one selected strong short pair.  Some $0<j<m$ has $x_j=v$.
\end{lemma}
\begin{proof}
First, without making any choices, take thin or prime matrices with
nonzero coefficients at $u\to v$ and $v\to w$.  Their product is
nonzero at $u\to w$, a nonprime coordinate.  The proof of
Lemma~\ref{lem:match:thin-products} makes both factors thin and
their whole factor spaces unique-direction spaces.  Their product
is a long thin direction.  It cannot be the direct short direction.
The endpoint space consequently has at least two different thin
directions, so it is the three-direction diagonal plane between
distinct triples.  The long direction uses $u\to w$ and the
remaining third coordinate $u^*\to w^*$; the direct mate uses the
other coordinate.  The middle object cannot be either endpoint,
since one factor space would then equal this three-direction
endpoint space and also have a unique thin direction.

The first two factors give two paths through the same middle
object, at grades $v$ and $v^*$.  Recursively factor every long
factor as in Lemma~\ref{lem:match:thin-products}.  Each subdivision
simultaneously replaces the two occurrences of one factor.  Thus
the two paths have equal length at every stage, their grades at
each time belong to the same coefficient object, and their steps
are designated mates of the same factor.  The original $v,v^*$
remain at a common internal time.  Radical nilpotence terminates
the process in strong short factors.  These factors occur in any
thin basis, since their coefficient spaces have only one thin
direction.  This proves the synchronized assertion independently
of the remaining basis choice.

To make that choice, suppose all three directions of a diagonal
plane were long.  Take the first short factors in their
factorizations.  Their source sets are $\{1,2\}$, $\{1,3\}$,
$\{2,3\}$.  Their target coefficient objects are distinct: a
unique-direction space cannot supply two different source sets.
At a shared source grade their two first targets cannot be
comparable.  If one preceded the other, the latter short
occurrence would skip that grade, and the result just proved
would force its coefficient space to have three directions,
contrary to uniqueness.  Equality would identify the target
objects.  The three shared sources therefore give an
incomparability cycle on the three target objects, with distinct
incidence grades at each.  Lemma~\ref{lem:match:head-markers}
excludes it.  At least one direction of every plane is short.
Omit a short direction and retain the other two; this retains all
long directions.  For a selected short occurrence that skips a
grade, the endpoint plane contains the constructed long
direction, so at most one of its two selected directions is short.
All the other assertions were proved by the preceding actual
products.
\end{proof}

An occurrence means one labelled coordinate of one selected short
thin double.  Different selected pairs retain different occurrence
labels even when two endpoints happen to coincide.  Each occurrence
has exactly the one designated mate in its selected pair.  In
particular the unselected third direction of a plane supplies no
additional pairing equation.

\begin{lemma}[The full pair budget]\label{lem:match:pair-budget}
Occurrences with a common source have distinct mate sources.
A double grade has at most one outgoing occurrence, and a triple
grade at most two.  At most two selected short pairs begin in a
triple.  All these assertions hold dually for targets and incoming
occurrences.
\end{lemma}
\begin{proof}
Suppose two selected short pairs used the same source set.  If their
target coefficient objects were equal, that source set would
determine the same thin direction by the local list, so the pairs
would not be distinct.  Let their targets be distinct objects
$B,C$.  Compare their targets at one common source grade.  If the
target in $B$ precedes the target in $C$, use the displayed actual
short double into $B$ as the first factor and a prime or thin basis
map with a nonzero coefficient from that grade of $B$ to the grade
of $C$ as the second. Their product is nonzero at the direct
nonprime output coordinate. A prime second factor or a single
surviving path would produce an available individual unit there.
Thus the second factor is thin and both paths survive.
The product has precisely
the original two source grades.  In the endpoint plane that source
set determines the direct selected direction, making it long, a
contradiction.  The reverse comparison gives the reverse
contradiction.  Equality would identify $B,C$.  Applying this
argument at each of the two source grades gives the forbidden
two-cycle of incomparabilities between $B$ and $C$.  Thus mate
sources are distinct.  There is only one possible other grade in
a double and only two in a triple, proving the degree bounds.

If three selected short pairs began at a triple $A$, their source
sets would be exactly $\{1,2\},\{1,3\},\{2,3\}$.  The following
cases exhaust their target coefficient objects.
\begin{center}
\begin{tabular}{@{}p{.45\linewidth}p{.49\linewidth}@{}}
\toprule
Target pattern&Obstruction proved below\\
\midrule
One pair is an own pair&two different exceptional grades in
 \eqref{eq:match:H4}\\
All three have the same external target&at most two directions
 in a thin basis\\
Exactly two have the same external target&an incomparability
 two-cycle\\
Three external targets, with a shared-source comparison&two
 retained long directions displace a short direction\\
Three external targets, without such a comparison&an
 incomparability three-cycle\\
\bottomrule
\end{tabular}
\end{center}

An own pair must be $a_1\to a_2$, $a_2\to a_3$.  Let $x$ be the
target of $a_1$ in the pair with source set $\{1,3\}$.  If
$a_2<x$, that short arrow skips $a_2$ in its source object; if
$x<a_2$, the own short arrow skips $x$ with equal endpoint
objects.  Both are forbidden by
Lemma~\ref{lem:match:synchronous}.  Hence $x\parallel a_2$.
The target $y$ of $a_2$ in the pair with source set $\{2,3\}$
likewise satisfies $y\parallel a_3$.  Their target objects cannot
be triples, since all triple grades are comparable, or singletons,
since they receive a pair.  They are doubles.
Equation~\eqref{eq:match:H4} excludes the two exceptional grades
$a_2,a_3$, whether these doubles or their grades are repeated.

If all three external targets coincide, the selected basis in that
coefficient space would contain three thin directions, whereas
Lemma~\ref{lem:match:saturation} allows at most two.  Suppose
exactly two targets coincide at $B$.  Its image is a three-direction
diagonal plane.  Name their source sets $\{r,s\}$ and $\{r,t\}$;
the third pair has source set $\{s,t\}$ and targets $d_s,d_t$ in
another object $D_0$.  These letters name incidences and do not
permute the ordered grades.  If $b_s<d_s$, the short arrow to
$D_0$ skips $b_s$ and its actual product through $B$ forces the
factor space $A\to B$ to have a unique thin direction.  If
$d_s<b_s$, a selected short arrow to $B$ skips $d_s$, and
Lemma~\ref{lem:match:synchronous} allows only one selected short
pair from $A$ to $B$.  Both contradict the displayed two pairs.
Equality is impossible because $B\ne D_0$.  At the other grade,
the alternatives $b_t<d_t$ and $d_t<b_t$ give, respectively, the
same unique-factor contradiction and the same one-short-pair
contradiction.  Thus $b_s\parallel d_s$ and $b_t\parallel d_t$,
a forbidden two-cycle.

Suppose there are three different external targets and a comparison
at some common source.  Name the pairs
$\{r,s\}\to B$, $\{r,t\}\to C$, and
$\{s,t\}\to D_0$, with $b_r<c_r$.  The product through $B$
gives a long direction in $A\to C$ with source set exactly
$\{r,s\}$: both paths of the displayed first factor survive.
The endpoint image is the three-direction diagonal plane, while
its displayed selected short direction has source set
$\{r,t\}$.  Compare $c_s,d_s$.  If $c_s<d_s$, the product for
the short arrow into $D_0$ through $C$ would make the
three-direction space $A\to C$ a unique-direction factor space.
If $d_s<c_s$, take the displayed double into $D_0$ as first factor.
Its two surviving paths give another long direction in $A\to C$
with source set exactly $\{s,t\}$.  It differs from the already
obtained long direction $\{r,s\}$.  The reduced basis must retain
both, and therefore cannot retain the displayed short direction
$\{r,t\}$.  At grade $t$, $c_t<d_t$ forces uniqueness of the same
factor space, and $d_t<c_t$ produces that same second source set
$\{s,t\}$ and the same reduced-basis contradiction.  Equalities
would identify $C,D_0$.  Thus both corresponding target pairs are
incomparable, a forbidden two-cycle.

Finally, with three distinct external targets and no comparison at
any shared source, the three shared sources give the forbidden
three-cycle directly.  Each target object uses its two distinct
grades in its two incidences.  This proves the outgoing pair
budget.

For the incoming assertions reverse the support order and send
every occurrence $p\to q$ to $q\to p$, reversing the grade order
within each coefficient object.  Matrix transposition with these
reversed basis orders sends primes to primes and thin doubles to
thin doubles, and exchanges
$J(C,B)J(A,C)$ with the reversed fixed-middle product.  It
preserves strong directions, shortness, the reduced choice, the
nilpotence bound, and the two- and three-cycle prohibitions.
Equation~\eqref{eq:match:H4} is unchanged.  The outgoing proof
just given applies to these reversed combinatorial and product
data and gives the stated incoming bounds.
\end{proof}

The selected occurrences satisfy the following properties:
\begin{description}[leftmargin=2.8em,labelwidth=2.2em]
\item[H0.] All occurrences strictly increase in a finite poset;
the grades of each coefficient object form its ordered chain, and
all triple grades are mutually comparable.
\item[H1.] A pair is $p_1\to q_1$, $p_2\to q_2$ with
$p_1<p_2$, $q_1<q_2$, its sources in one object and its targets in
one object.  The labels and the single designated-mate relation
are retained.
\item[H2.] Each double grade has at most one incoming and one
outgoing occurrence; each triple grade has at most two of each.
At most two pairs begin at a triple and at most two end there.
Common sources have distinct mate sources, and common targets have
distinct mate targets.
\item[H3.] Every selected short occurrence that skips a comparable
grade satisfies the equal-length designated-mate replacement
\eqref{eq:match:H3-paths}.  Its endpoint objects are distinct
triples, its pair is weak, the middle object is different from
both endpoints, and it is their only selected short pair.
\item[H4.] The global restriction \eqref{eq:match:H4} holds across
all doubles together.
\end{description}

\subsection{Integral normalization}

\begin{lemma}[Conserved paired flows over every abelian group]
\label{lem:match:integral-flow}
Let $G_0$ be any abelian group.  Assign a weight in $G_0$ to every
selected short occurrence, give designated mates opposite weights,
and suppose the sum of incoming weights equals the sum of outgoing
weights at every grade.  Then every weight is zero.
\end{lemma}
\begin{proof}
At a double grade a nonzero incoming occurrence forces its unique
outgoing occurrence to exist and have the same weight; the converse
holds as well.  A singleton has no occurrence, since a pair needs
two distinct source grades and two distinct target grades.
Extending through double grades therefore partitions the nonzero
occurrences into paths whose endpoints are triples and whose
interiors consist of double grades.  Strict increase in a finite
poset ensures that the extensions terminate.  Call these elementary
paths and give each its common nonzero weight.  Two such paths
cannot use the same interior double grade, although they may use
the two different grades of one double object.

Order all triple grades by H0.  For a triple grade $v$ let $I(v)$
and $O(v)$ be the sums of elementary-path weights ending and
starting there.  Conservation gives $I(v)=O(v)$.  Sum this
conservation law over all triple grades strictly before $v$.
Paths with both endpoints in this initial segment cancel; the
remaining paths either end at $v$ or strictly cross it.  Hence
\begin{equation}\label{eq:match:strict-cut}
 \sum_{P:\,s(P)<v<t(P)}w(P)=-I(v)=-O(v).
\end{equation}
This is an equality in the arbitrary abelian group $G_0$.

Suppose an elementary path of length at least two strictly crosses
$v$.  If all its interior double grades were comparable with $v$,
some consecutive vertices $x,y$ would satisfy $x<v<y$.  H3 would
make both endpoints of this occurrence triples.  That is
impossible on such a path, whose internal vertices are doubles.
Thus a long elementary path crossing $v$ contains a double grade
incomparable with $v$.  By the global H4, at most one grade of any
fixed triple can be crossed by any long elementary path.  In
particular, if two grades of that triple have nonzero outgoing
totals, \eqref{eq:match:strict-cut} ensures that at least one is
crossed by a nonzero direct occurrence.

Assume some weight is nonzero and choose the earliest triple grade
$c$ with a nonzero outgoing occurrence. Every nonzero outgoing
occurrence at a double grade lies on an elementary path starting
at an earlier triple grade. Thus no grade before $c$ has a nonzero
outgoing occurrence. No nonzero elementary
path ends there, since its start would be earlier.  Conservation
and the degree bound give exactly two outgoing weights $n,-n$,
with $n\ne0$.  Their mates are nonzero; their sources cannot be
earlier than $c$, and H2 makes those sources distinct.  Therefore
$c=c_1$ is the first grade of its triple, with mate sources $c_2$
and $c_3$.  These two pairs exhaust that triple's outgoing pair
budget.  Each of $c_2,c_3$ has a unique outgoing occurrence and
its weight is nonzero.

At least one of $c_2,c_3$ is crossed by a nonzero direct occurrence;
call the crossed grade $v$.  By H3 its strong replacement path
passes through $v$ and must use the unique outgoing occurrence
there.  The mate of that occurrence starts at $c_1$.  In the
equal-length replacement of \eqref{eq:match:H3-paths}, the
companion path therefore passes through $c_1$ at the same internal
time.  Its first source grade is strictly before $c_1$.  Its first
occurrence has weight zero by the choice of $c_1$, and so does its
designated mate, the first occurrence on the other replacement
path.

Let $B$ be their common source triple.  The direct crossing pair
has nonzero weights, so both its source grades are at or after
$c_1$.  H3 uses the remaining third source grade for the companion,
which is strictly earlier than $c_1$.  Thus the actual ordered
grades of $B$ give the following configuration:
\begin{equation}\label{eq:match:descending-configuration}
 \begin{array}{ll}
 \text{(i)}&\text{no grade before }b_1\text{ has a nonzero outgoing
 occurrence};\\
 \text{(ii)}&\text{a zero strong pair starts at }\{b_1,b_i\},
                       \quad i\in\{2,3\};\\
 \text{(iii)}&\text{a nonzero weak pair starts at }\{b_2,b_3\}.
 \end{array}
\end{equation}
Here $b_1<b_2<b_3$ is the original grade order.

We now descend from any such configuration.  Its two displayed
pairs exhaust the pair budget.  Both $b_2$ and $b_3$ have nonzero
outgoing totals, since the additional strong weight is zero.
Let $\{j\}=\{2,3\}\setminus\{i\}$.  Grade $b_j$ has only a
weak outgoing occurrence.  It cannot be directly crossed: H3
would require a strong outgoing occurrence on a replacement path
through it.  Equation~\eqref{eq:match:strict-cut} and H4 nevertheless
force a nonzero direct crossing of at least one of $b_2,b_3$;
it must cross $b_i$.

Its strong replacement uses the unique strong occurrence from
$b_i$, namely the zero occurrence in (ii).  The synchronized
companion passes through $b_1$ internally, so it begins strictly
before $b_1$.  Its first occurrence and its mate have weight zero
by (i).  Both sources of the nonzero direct pair are at or after
$b_1$.  H3 supplies their third source before $b_1$, and hence a
strictly earlier triple with the same configuration
\eqref{eq:match:descending-configuration}, with whichever index
$i\in\{2,3\}$ actually occurs.  This is a strict descent in a
finite total order, which is impossible.  Thus no nonzero weight
exists.
\end{proof}

Let $\mathcal P$ be the finite set of all grades, and let $\mathcal Q$
be the set of selected short pairs.  Define the integer map
\begin{equation}\label{eq:match:integer-map}
 M:\mathbb Z^{\mathcal P}\longrightarrow\mathbb Z^{\mathcal Q},
 \qquad
 M_{j\bullet}=e_{p_1}-e_{q_1}-e_{p_2}+e_{q_2}
\end{equation}
for the pair $p_1\to q_1$, $p_2\to q_2$.  In particular an own
short pair has the row $(1,-2,1)$ on its triple.

\begin{corollary}\label{cor:match:integer-right-inverse}
The map $M$ is surjective over $\mathbb Z$.  It has an integer right
inverse $B$, with $MB=I_{\mathcal Q}$.
\end{corollary}
\begin{proof}
Take the actual abelian group $G_0=\coker M$.  Let $z_j$ be the
image of its $j$th standard generator.  Give the first occurrence
of pair $j$ weight $z_j$ and the second weight $-z_j$.  The equation
that the quotient map kills each column of $M$ is exactly the
conservation law at that grade.  Lemma~\ref{lem:match:integral-flow}
gives $z_j=0$ for every $j$, so the cokernel is zero.  For each
standard basis vector of the free target choose an integral
preimage and make it a column of $B$.  This proves the assertion
over the integers, including all possible torsion in the cokernel.
\end{proof}

Write selected short double $j$ as
\[
 E_{q_1p_1}+\lambda_jE_{q_2p_2},\qquad\lambda_j\in D^\times.
\]
Under the active diagonal change of grade coordinates
$T=\operatorname{diag}(x_v)$, followed by normalization of its
first coefficient, its second coefficient becomes
\[
 \lambda'_j=\lambda_j\prod_vx_v^{M_{jv}}.
\]
Choose
\begin{equation}\label{eq:match:Laurent-normalization}
 x_v=\prod_{j\in\mathcal Q}\lambda_j^{-B_{vj}}.
\end{equation}
Then every $\lambda'_j$ is one.  These are Laurent monomials with
integral exponents. Every retained long
thin direction is an actual product of normalized strong short
ones by Lemma~\ref{lem:match:thin-products}.  Each surviving
coordinate path is a product of ones, so its two normalized
coefficients are also one.  The omitted third direction of a
plane is a constant linear combination and can have coefficient
$-1$.

An own tied direction $N=E_{21}+E_{32}$ may be long.  Its equality
of adjacent coefficients then follows from its actual short
factorization, without adding its row to $M$.  In every tied
corner the change therefore satisfies
\[
 x_2/x_1=x_3/x_2=r\in D^\times.
\]
It sends \eqref{eq:match:derivative-corner} to the same form with
$\delta'=r\delta$.  This remains a $\kappa$-derivation even when
$\delta(r)\ne0$. Ordinary conjugation of the represented action
replaces the functor by
\[
 V^T(f)=T_YV(f)T_X^{-1},\qquad u\longmapsto T_Xu.
\]
All original pairs $(s,f)$ and their compositions are unchanged.
This is an equivalence preserving the entire ordinary endomorphism
ring.

After this coordinate change the selected radical basis matrices
and primitive identity matrices have entries in the prime field.
The matrices are linearly independent over $D$, so some coordinate
minor is nonzero in the actual characteristic.  Every product is
again a prime-field matrix.  Solving for its unique basis
coefficients with that minor shows that the multiplication
coefficients also belong to the prime field.

\subsection{The constant matrix category and its common nilpotent ideal}

Let $\mathcal I$ index the tied length-three corners, including
those with $\delta_i=0$.  Enlarge each such own action to
\begin{equation}\label{eq:match:widened-corner}
 \widehat R_i=
 \{aI_3+uE_{21}+vE_{32}+wE_{31}:a,u,v,w\in D\},
\end{equation}
and keep every other own action and every entire cross image.
Denote the resulting matrix algebra by $\widehat\Gamma$.
The added adjacent operations on a cross image move each
coefficient strictly down or left.  Strict saturation therefore
keeps every such product inside the original cross image.
In a tied corner, direct multiplication gives
\begin{align}
 &(aI+uE_{21}+vE_{32}+wE_{31})(bN+cE_{31})
       =abN+(ac+vb)E_{31},\label{eq:match:conductor-left}\\
 &(bN+cE_{31})(aI+uE_{21}+vE_{32}+wE_{31})
       =abN+(ac+bu)E_{31}.\label{eq:match:conductor-right}
\end{align}
Products of cross maps returning to an own corner already belonged
to the original radical. These facts show that $\widehat\Gamma$
is a subalgebra of the matrix algebra and that $J$ is its
two-sided ideal.
Its multiplication and exponent $q_J$ are unchanged.

For $i\in\mathcal I$, define the global map, zero on all other
primitive blocks, by
\begin{equation}\label{eq:match:dual-number-map}
 q_i:\widehat\Gamma\longrightarrow D[\varepsilon]/(\varepsilon^2),
 \qquad
 q_i(aI+uE_{21}+vE_{32}+wE_{31})=a+(v-u)\varepsilon.
\end{equation}
It is a unital algebra map.  Inside the corner the difference
coefficient in a product is $(v-u)x+a(v'-u')$; cross return
products have tied adjacent coefficients and map to zero.
For multiplicity matrices the identical calculation, with the
order of factors retained, is
\[
 (V-U)X+A(V'-U').
\]
Write $q_i=\pi_i+\beta_i\varepsilon$.  Thus $\pi_i$ is the
primitive residue map and $\beta_i$ is a derivation into the
one-dimensional bimodule on which both actions are $\pi_i$.

Together with the residue maps at the unchanged corners, these
maps give
\begin{equation}\label{eq:match:common-ideal}
 \widehat\Gamma/J\cong
 \prod_{i\in\mathcal I}D[\varepsilon]/(\varepsilon^2)
 \times\prod_{i\notin\mathcal I}D.
\end{equation}
In particular $(J(\widehat\Gamma))^2\subseteq J$ and
$J(\widehat\Gamma)^{2q_J}=0$.  The old radical $J$ is a common
nilpotent ideal; it is generally smaller than
$J(\widehat\Gamma)$.  The complete original effective algebra is
the exact simultaneous pullback
\begin{equation}\label{eq:match:pullback}
 \Gamma=
 \{f\in\widehat\Gamma:
   \beta_i(f)+\delta_i(\pi_i(f))=0
                      \text{ for all }i\in\mathcal I\}.
\end{equation}
This follows from $v-u=-\delta_i(a)$ in each tied own corner.
It holds entry by entry in every amplified rectangular Hom,
and imposes no relation between distinct cross images.

Choose an algebraic closure $k_0$ of the prime field inside
$\kappa$.  It exists because $\kappa$ is separably closed.  The
normalized radical matrices, the primitive identities, and the
new $E_{32}$ matrices have prime-field entries.  Their
multiplication, proved above to remain inside their span, has
prime-field coefficients by the nonzero-minor argument.
They therefore define a finite-dimensional split basic
$k_0$-algebra $\widehat\Gamma_0$ whose scalar extension to $D$ is
$\widehat\Gamma$.  The grade space and its actual matrix action
give a finite left $\widehat\Gamma_0$-module $F_0$ with
$F_0\otimes_{k_0}D=V(G)$ after the coordinate change.  The maps
$\pi_i,\beta_i,q_i$ have the same $k_0$-models.  For example the
original tied radical has the constant basis $N,E_{31}$ and the
widening adds $E_{32}$, so no value $\delta_i(a)$ was made a
constant structure coefficient.  All $\delta_i$ vanish on
$\kappa$, and in particular on $k_0$.

\begin{proposition}[Equivalence with the complete connection category]
\label{prop:match:connections}
There are finite constant data $B_0,M_0,\beta$ over the
algebraically closed field $k_0$, central bimodule elements
$\omega_i\in M_0$, and $\kappa$-derivations $\delta_i$ of $D$
such that the entire effective raw-frame category is equivalent
to the twisted connection category for
\begin{equation}\label{eq:match:twisted-derivation}
 \theta=\beta+\sum_{i\in\mathcal I}\omega_i\delta_i.
\end{equation}
The equivalence preserves every rectangular Hom and each whole
ordinary endomorphism ring.
\end{proposition}
\begin{proof}
Set
\[
 B_0=\widehat\Gamma_0\times k_0,
 \qquad M_0=F_0\oplus\bigoplus_{i\in\mathcal I}k_0\omega_i.
\]
The last factor of $B_0$ is the source vertex.  On $F_0$ the target
algebra acts on the left and the source field on the right; the
other two actions vanish.  On $k_0\omega_i$ both actions are via
$\pi_i$, and the source vertex acts by zero.  Consequently
$b\omega_i=\omega_i b=\pi_i(b)\omega_i$ for every $b\in B_0$:
these are central elements of the bimodule.  Define the constant
derivation by
\[
 \beta(b)=\sum_i\beta_i(b)\omega_i.
\]
The Leibniz identity follows from the dual-number maps.  Extend
these data to $D$.  Coefficientwise $\delta_i$ in the constant
basis is a derivation; multiplication by $\omega_i$ extracts
$\pi_i$, so its contribution is
$\delta_i(\pi_i(b))\omega_i$.  This proves that
\eqref{eq:match:twisted-derivation} is a derivation.

Use finite right projectives as in Section~\ref{sec:connections}.
Each primitive idempotent of $B_0$ is killed by $\theta$.  A
standard underlying projective therefore has precisely source
dimension $c$ and target multiplicities $n_i$.
Put $F=F_0\otimes_{k_0}D$ and
$P_{\rm tar}=\bigoplus_i(e_i\widehat\Gamma)^{n_i}$, and define
\[
 \mathcal V(P_{\rm tar})
   =P_{\rm tar}\otimes_{\widehat\Gamma}F,\qquad
 \mathcal V(f)=f\otimes1_F.
\]
The total projective is $P_{\rm tar}\oplus D^c$ over
$\widehat\Gamma\times D$. Tensor evaluation identifies
$\mathcal V(P_{\rm tar})$ with the sum of its target grade spaces.
Its arbitrary
connection matrix has exactly the variables
\[
 u:D^c\longrightarrow\mathcal V(P_{\rm tar}),
 \qquad T_i\in\Mat_{n_i}(D)\quad(i\in\mathcal I).
\]
Indeed the $F_0$ component is supported from the source vertex to
the target value, and each $\omega_i$ component is supported at
the residue of its one target vertex.  There are no other
components of $M_0$.  The complete underlying rectangular map is
a pair $(f,s)$ with $f$ any map over $\widehat\Gamma$ and $s$ any
source matrix.  Its horizontal equations, using
$\theta(F)+FT-T'F=0$, are exactly
\begin{align}
 \mathcal V(f)u&=u's,\label{eq:match:connection-fibre}\\
 \beta_i(f)+\delta_i(\pi_i(f))
   +\pi_i(f)T_i-T'_i\pi_i(f)&=0
            \qquad(i\in\mathcal I).\label{eq:match:connection-head}
\end{align}
Thus the zero slice $T_i=0$ has precisely the original full Hom
condition \eqref{eq:match:pullback} and the original frame square.

It remains to put every object and every rectangular map on this
slice.  In tied corner $i$ put $a_i=E_{32}$.  These actual elements
of $\widehat\Gamma$ satisfy $a_ia_j=0$ for all $i,j$, and
$q_j(a_i)=\delta_{ij}\varepsilon$.  For an arbitrary collection
of square multiplicity matrices $T_i$, set
\[
 n(T)=\sum_iT_i a_i,\qquad g_T=1-n(T),\qquad
 g_T^{-1}=1+n(T).
\]
The equality $n(T)^2=0$ holds for arbitrary multiplicity matrices $T_i$.
One has
\[
 \pi_i(g_T)=I,
 \qquad \beta_i(g_T)=-T_i,
 \qquad \delta_i(\pi_i(g_T))=0.
\]
Equations \eqref{eq:match:connection-fibre} and
\eqref{eq:match:connection-head} therefore make $(g_T,1)$ an
actual connection isomorphism
\begin{equation}\label{eq:match:zero-slice-gauge}
 (u,T)\longrightarrow(\mathcal V(g_T)u,0).
\end{equation}

For any rectangular horizontal $f:(u,T)\to(u',T')$ put
$f_0=g_{T'}fg_T^{-1}$.  Applying the genuine algebra map $q_i$
entrywise gives
\begin{align*}
 q_i(f_0)
 &=\pi_i(f)+
   [\beta_i(f)+\pi_i(f)T_i-T'_i\pi_i(f)]\varepsilon\\
 &=\pi_i(f)-\delta_i(\pi_i(f))\varepsilon.
\end{align*}
Thus $f_0$ is exactly an original pullback morphism.  The fibre
equation becomes
\[
 \mathcal V(f_0)\mathcal V(g_T)u=\mathcal V(g_{T'})u's.
\]
Conversely conjugation by $g_{T'}^{-1}$ and $g_T$ carries every
original rectangular morphism to a unique horizontal one, by the
same displayed equality in reverse.  The source matrix is
unchanged.  In a composition the middle $g$ and $g^{-1}$ cancel,
so these bijections respect the ordinary multiplication of
endomorphisms.

Finally each primitive corner of $\widehat\Gamma$ is local by
\eqref{eq:match:common-ideal}, and its primitive idempotents,
together with the source idempotent, form a complete set.  Every
finite right projective is isomorphic to a sum of these standard
ones.  Their idempotents are $\theta$-constant.  The connection
category and the original frame category both contain the actual
splittings of all horizontal idempotents.  The equivalence on
standard projective shapes just proved therefore includes all
finite projectives and all their connection summands.  In
particular it is full and essentially surjective on the entire
categories, and
\[
 \End_{\rm conn}(u,T)\cong
 \End_{\rm frame}(\mathcal V(g_T)u)
\]
as whole ordinary rings, with no additional kernel.
\end{proof}

\begin{theorem}[The matched case]\label{thm:matched}
Assume the hypotheses of Theorem~\ref{thm:subspaces}, and suppose
that every live indecomposable $X\in\mathcal C$ has
\[
 \End_{\mathcal C}(X)/J(\End_{\mathcal C}(X))\cong_\kappa D.
\]
Then both $\mathcal S(\mathcal C,V)$ and
$\mathcal F(\mathcal C,V)$ are finite.  Every indecomposable raw
frame other than an old zero-fibre pure target has residue field
exactly $D$ as a $\kappa$-field.  The zero-fibre pure targets retain
their original residue fields.  In particular, if every original
lower indecomposable, including every zero-fibre one, has residue
$D$, then every indecomposable in the entire resulting category
has residue $D$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:match:fixed-shape} gives actual fixed-shape
finiteness, which supplies all capacity hypotheses used above.
If there is no live coefficient object, every frame is a direct
sum of old pure targets and pure sources, so all assertions follow
at once.  Otherwise, split zero-fibre targets and pass to the whole faithful action
quotient.  Inequality~\eqref{eq:match:nilpotent-comparison}
preserves the uniform bound in the effective category.  The own
classification, strict saturation, support restrictions, and
integral normalization construct the constant data of
Proposition~\ref{prop:match:connections}.  They have finite
$k_0$-dimension; $k_0$ is algebraically closed; the elements
$\omega_i$ are bimodule-central; the derivations are
$\kappa$-linear on the finite purely inseparable extension $D$;
and the category includes all right projective shapes, all
rectangular horizontal maps, and all actual summands.

The whole-ring equivalence in
Proposition~\ref{prop:match:connections} transfers the given
endomorphism bound to this entire twisted connection category.
Theorem~\ref{thm:twisted-connections} therefore gives finite type
and primitive residue fields exactly $D$. Thus the effective live
raw-frame category is finite with those residues.

The full nilpotent quotient reflects isomorphisms and
indecomposability and preserves each primitive residue field.
It therefore returns the same assertions to the original live
category. The indecomposable pure source $(D,0,0)$ in this raw
category has endomorphism ring $D$. Adding the finitely many old
zero-fibre pure targets gives the entire raw-frame category with
their original residues. Restricting to monic frames gives the
subspace assertion. If every original residue is $D$, this last
step preserves $D$ at every primitive.
\end{proof}

\section{The mixed cases}\label{sec:mixed}

We retain the notation of Section~\ref{sec:subspaces}.  Throughout
the proof of Theorem~\ref{thm:subspaces} the ordinary endomorphism
rings of indecomposable subspace objects have a uniform Loewy-length
bound.  Lemma~\ref{lem:match:fixed-shape} consequently supplies
finiteness at every fixed shape.  These hypotheses are also understood
in the intermediate capacity statements below.  When the coefficient
categories change, we prove that these two properties pass to the new
categories.  We use the full ordinary morphism sets throughout.

Initially split the zero-fibre coefficient objects and take the whole
action quotient described before Lemma~\ref{lem:match:capacity}.
Its kernel has one nilpotence exponent at all multiplicities.  At the
end we restore the pure objects and lift through this quotient.  Call
a live coefficient object \emph{matched} when its residue field is
$D$.  Write $\mathcal B$ for the full additive category of these
objects.  Its own actions, all its cross images, and its actual thin
support maps are those proved in Section~\ref{sec:subspaces}.

\subsection{A terminal result for division own actions}

The following result will be used only after the entire effective
own actions have been shown to be division rings.

\begin{proposition}[The Schurian terminal case]
\label{prop:mix:schurian}
Let $\mathcal E$ be a finite $O$-linear coefficient category, let
$S/\kappa$ be a finite field extension, and let
$W:\mathcal E\to\modu S$ be $O$-linear, with the central action
factoring through $\kappa$.  Suppose there are finitely many
isomorphism classes of subspaces at each fixed shape.  After splitting
the zero-fibre types, suppose every primitive corner of the whole
effective action algebra is a division ring.  Then
$\mathcal S(\mathcal E,W)$ and $\mathcal F(\mathcal E,W)$ are finite.
\end{proposition}
\begin{proof}
Choose a basic generator $G=\bigoplus_{i=1}^tG_i$ of the active
category and put
\[
 E_0=\End_{\mathcal E}(G),\qquad
 I=\ker(E_0\longrightarrow\End_S W(G)),\qquad
 \Lambda=E_0/I,\qquad V=W(G).
\]
In each active local corner the kernel is proper, and therefore
radical.  All off-diagonal entries between different primitive types
are radical as well.  Thus $I\subseteq J(E_0)$, and $I^r=0$ for a
fixed $r$.  This same exponent kills its rectangular multiplicity
matrices.  The quotient on raw frames is full, since the frame square
depends only on the action on $W$.  Its whole endomorphism kernel is
nilpotent; units and idempotents lift, and different primitive types
do not become isomorphic.  We may work with $\Lambda$, recomputing
all dimensions in this effective algebra.  By assumption its entire
primitive corners are division rings.

Set
\begin{equation}\label{eq:mix:peak-ring}
 A=\Lambda^{\op},\qquad N=\Hom_S(V,S),\qquad
 \Gamma=\begin{pmatrix}A&N\\0&S\end{pmatrix},
 \qquad a^{\op}\phi=\phi\circ a.
\end{equation}
The left $A$-module $N$ is faithful.  Indeed, for $a\ne0$ choose
$v$ with $av\ne0$, and then an $S$-functional $\phi$ with
$\phi(av)\ne0$.  Each primitive component $e_iN$ is nonzero.
Let $e_*$ denote the last idempotent of $\Gamma$.  If a nonzero
element of a right ideal has nonzero $A$-component $a$, multiplication
by a suitable off-diagonal element produces a nonzero element of
$\Gamma e_*$.  An element with zero $A$-component already belongs
to $\Gamma e_*$.  Hence this last column is an essential right
ideal.  As a right module it is a finite direct sum of copies of the
simple projective $e_*\Gamma=S$.  Consequently
\[
 \soc(\Gamma_\Gamma)=\Gamma e_*.
\]
Thus $\Gamma$ is right peak.  Its primitive own corners are division
rings, so it is Schurian; its semisimple quotient has one division
factor for each primitive type, so it is basic.  It is Artinian and
PI because it is finite-dimensional over the central field
$\kappa$.  These verifications apply over the possibly imperfect
field $\kappa$.

For lower multiplicities $n=(n_i)$ and source dimension $m$, the
raw-frame space is the affine $\kappa$-space
\[
 \mathcal X(n,m)=
 \Hom_S\left(S^m,W\left(\bigoplus_iG_i^{n_i}\right)\right).
\]
Source-kernel splitting shows that the fixed-shape hypothesis gives
finitely many rational orbits in this space.  The acting group is the
entire effective automorphism group times $\operatorname{GL}_m(S)$.
It is open in the corresponding endomorphism spaces.  Simultaneous
$\kappa^\times$-scalars act trivially.  The orbit-dimension argument
preceding Lemma~\ref{lem:match:capacity} therefore gives, for every
nonzero nonnegative integral shape,
\begin{equation}\label{eq:mix:dimension-form}
 \dim_\kappa\End_{\mathrm{eff}}\left(\bigoplus_iG_i^{n_i}\right)
 +m^2\dim_\kappa S
 -m\sum_i n_i\dim_\kappa W(G_i)\geq1.
\end{equation}
Equivalently, finitely many orbit
closures cover the dense affine $\kappa$-points, so one orbit map is
dominant; its fibres contain the common scalar group.

Write
\[
 F_i=e_iAe_i,\quad f_i=\dim_\kappa F_i,\quad
 f_*=\dim_\kappa S,\quad
 d_{ij}=\dim_{F_j}(e_iAe_j),\quad
 d_{i*}=\dim_S(e_iN).
\]
The dimensions are right dimensions, so
$d_{ij}f_j=\dim_\kappa(e_iAe_j)$ and
$d_{i*}f_*=\dim_\kappa W(G_i)$.  If $d'_{ij}$ and
$d'_{i*}$ denote the corresponding left $F_i$-dimensions,
then the required symmetrizing equalities are
\[
 d_{ij}f_j=f_i d'_{ij},\qquad d_{i*}f_*=f_i d'_{i*}.
\]
The sum of all ordered block dimensions is unchanged by
passing to $A=\Lambda^{\op}$.  Thus the form in
\eqref{eq:mix:dimension-form} is exactly
\begin{equation}\label{eq:mix:KS-form}
 q(n,m)=\sum_i f_i n_i^2+f_*m^2
       +\sum_{i\ne j}d_{ij}f_j n_i n_j
       -\sum_i d_{i*}f_*n_i m.
\end{equation}
The positive cross sum is over \emph{all ordered pairs} $i\ne j$.
Formula~\eqref{eq:mix:dimension-form}
says that \eqref{eq:mix:KS-form} is weakly positive.  The implication
$(e)\Rightarrow(a)$ of Klemp--Simson's Theorem~A
\cite{KlempSimson1990}, for basic Artinian Schurian right-peak
PI-rings, gives finite socle-projective type for $\Gamma$.  Its
hypotheses are the ring properties verified above.

We give the full return to the frame category.  For an effective
coefficient object $X$, put
\[
 P_X=\Hom(X,G),\qquad p\cdot a^{\op}=a\circ p.
\]
This is a finite right projective $A$-module, and evaluation gives
the natural isomorphism
\begin{equation}\label{eq:mix:dual-evaluation}
 P_X\otimes_A N\xrightarrow{\ \sim\ }\Hom_S(W(X),S),
 \qquad p\otimes\phi\longmapsto\phi\circ W(p).
\end{equation}
It is an isomorphism on $G$, hence on finite sums and actual
summands.  A raw frame $u:U\to W(X)$ dualizes to the right
$\Gamma$-module
\[
 (P_X,U^*,u^*:P_X\otimes_A N\longrightarrow U^*).
\]
These are exactly the prinjective modules, meaning those whose
$A$-component is projective.  Every ordinary square is dualized to
the complete module square.  Thus this is an anti-equivalence, and
the ordinary endomorphism ring is replaced only by its opposite.

Let $(P,Y,g)$ be any prinjective module, and form the adjoint and
its image
\[
 \overline g:P\longrightarrow\Hom_S(N,Y),\qquad
 Z=\im\overline g.
\]
The module $(Z,Y,\mathrm{ev})$ is socle-projective: its adjoint is
injective, so a nonzero submodule with zero peak component cannot
exist.  Let $c:Q\twoheadrightarrow Z$ be a projective cover.
The epimorphism $P\twoheadrightarrow Z$ lifts to $l:P\to Q$.
Since $\im l+\ker c=Q$ and $\ker c$ is superfluous, $l$ is
surjective.  Projectivity of $Q$ splits it, and gives the actual
decomposition
\begin{equation}\label{eq:mix:prinjective-splitting}
 (P,Y,g)\cong
 (Q,Y,\mathrm{ev}\circ(c\otimes1))\oplus(P_0,0,0).
\end{equation}
The first summand is determined, up to isomorphism, by
$(Z,Y,\mathrm{ev})$, because projective covers are unique and
respect direct sums.  A finite socle-projective generator therefore
gives a finite prinjective generator after adjoining the finitely
many pure top projectives $(P_0,0,0)$.

On the minimal-cover part the image comparison
is full, and a kernel map sends $P$ into $P'J(A)$.  A product of
$\max\{1,\LL(A)\}$ such maps is zero.  On the entire prinjective category
the kernel also contains identities of pure top projectives and
is not nilpotent; these are exactly the summands already separated
in \eqref{eq:mix:prinjective-splitting}.  The pure peak
$(0,S,0)$ is different: under duality it is the pure source
$(S,0,0)$ of raw frames.  Finally lift through the original full
nilpotent action quotient and restore the finite zero-fibre pure
targets.  This proves both assertions.  The return asserts finite
type, retaining the original nilpotent endomorphism ideals.
\end{proof}

\subsection{Unmatched fields and independent mixed rectangles}

\begin{lemma}\label{lem:mix:unmatched}
For each unmatched live coefficient object its entire effective
own ring is a field $L$, its fibre is $F=LD$, and precisely one of
the following occurs:
\[
 \begin{array}{c|c|c|c}
 &\text{characteristic}&\text{field relation}&\text{fibre and own ring}\\
 \hline
 \mathrm{UP}&p=2\text{ or }3&D\subset F, [F:D]=p&F_D, F\\
 \mathrm{DOWN}&p=2\text{ or }3&L\subset D, [D:L]=p&D_D, L.
 \end{array}
\]
In every characteristic other than $2$ and $3$ all live objects
are matched.
\end{lemma}
\begin{proof}
With the notation of Lemma~\ref{lem:match:capacity}, put
$v=[F:L][F:D]$.  Since $L\ne D$, $v\geq2$.  The repeated-grade
inequality $tv<4$ forces $t=1$.  The own radical kills the unique
simple bimodule, and faithfulness makes that radical zero.  Thus
the whole own ring is $L$ and the fibre is $F$.  The integer $v$
is a power of the characteristic and satisfies $1<v<4$, so it is
$2$ or $3$.  Its two positive integer factors have prime product;
one is one.  Accordingly $F=L$ or $F=D$, giving the displayed
alternatives.  This uses the capacity statement for the actual
radical layers.
\end{proof}

\begin{lemma}[All mixed rectangles]\label{lem:mix:rectangles}
Let $U$ be unmatched and $B$ matched, with fibre $D^r$ in its
ordered radical basis, $1\leq r\leq3$.  The whole image of
$\Hom(U,B)$ is a terminal sequence of rows, each of which is the
entire $D$-linear space from $V(U)$ to $D$, independently of all
other rows.  The whole image of $\Hom(B,U)$ is an initial sequence
of columns, each the entire space from $D$ to $V(U)$,
independently of all other columns.  Empty sequences are allowed.
The assertions hold as full rectangles at all multiplicities.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:match:own}, the actual own action of $B$
contains $N_r=\sum E_{i+1,i}$ and has actual lifts of every
$a\in D$ whose only additional entries are strictly lower
triangular.  This includes the derivation form
\eqref{eq:match:derivative-corner}.

In the UP case choose a nonzero $D$-functional $\tau:F\to D$.
The pairing $(x,y)\mapsto\tau(xy)$ is nondegenerate: for
$x\ne0$, choose $z$ with $\tau(z)\ne0$ and take $y=x^{-1}z$.
Thus $\Hom_D(F,D)$ is a one-dimensional right $F$-space.
The cross image into $B$ is consequently an $F$-subspace of
$F^r$ invariant under $N_r$.  This cyclic $F[t]$-module is
$F[t]/(t^r)$, whose submodules are the ideals $(t^j)$.
These are exactly the terminal coordinate spaces.  In particular
every retained row can be prescribed independently as any
$D$-functional.  On the reverse image left $F$-multiplication
and right multiplication by $N_r$ give, in the same way, all
independent initial columns.

In the DOWN case the image into $B$ is initially only an
$L$-subspace $H\subseteq D^r$.  Choose its first possible
nonzero position $k$ and a vector with coefficient $\lambda\ne0$
there.  Applying $N_r^{r-k}$ gives $\lambda e_r$.  Actual
residue lifts fill $De_r$.  Suppose that all positions after $j$
have already been filled independently.  The vector
$N_r^{j-k}h$ has leading term $\lambda e_j$; subtract its later
coordinates to obtain that term alone.  An actual lift of $a$
then gives $a\lambda e_j$ plus later terms, which can again be
subtracted.  This fills $De_j$.  Descending induction gives the
entire terminal space.  For the reverse image the row-vector
calculation with right multiplication by $N_r$ moves the leading
position to the left.  Starting at the leftmost position and
subtracting the already filled earlier terms gives the entire
initial space.  The possible derivation term is among those
removable strict terms.  Putting these actual maps independently
in each multiplicity entry proves every asserted rectangle.
\end{proof}

We record a useful nonvanishing argument.  If $H_{ji}$ is a
nonzero complete image between unmatched objects, then
\begin{equation}\label{eq:mix:span-kernel}
 \sum_{h\in H_{ji}}\im h=V(U_j),\qquad
 \bigcap_{h\in H_{ji}}\ker h=0.
\end{equation}
The sum and intersection are respectively nonzero and proper
subbimodules of the simple endpoint bimodules.  Therefore two
composable nonzero images have a nonzero product space.  The
argument applies successively to those product spaces, which
retain the endpoint field actions.

The enlarged support has one vertex for each whole unmatched
fibre and one for each matched grade.  Give it an arrow whenever
an actual radical map has that nonzero coefficient.  This support
is acyclic.  A cycle entirely on unmatched vertices contradicts
\eqref{eq:mix:span-kernel}: it gives a nonzero radical product in
a division own corner.  A cycle entirely on matched grades was
excluded in Section~\ref{sec:subspaces}.  In a mixed cycle,
compress every segment between successive unmatched vertices.
For a segment with matched interior, choose at each internal step
the actual prime or thin double containing the prescribed
transition.  Each such matrix has at most one output for each
input coordinate.  The chosen product has exactly one path from
the prescribed initial coordinate, with nonzero coefficient.
Lemma~\ref{lem:mix:rectangles} isolates that initial coordinate
and the final coordinate by full independent mixed maps.
The resulting unmatched-to-unmatched product is nonzero.
Equation~\eqref{eq:mix:span-kernel} now excludes the compressed
cycle.  A derivation lift contributes no unavailable path: its
extra position $E_{32}$ is already a coordinate of the actual
radical map $E_{21}+E_{32}$.

\begin{proposition}[The cubic case]\label{prop:mix:cubic}
Theorem~\ref{thm:subspaces} holds in characteristic $3$.
\end{proposition}
\begin{proof}
An unmatched fibre has capacity value $3$ and a matched grade has
value $1$.  Lemma~\ref{lem:match:zero-cross} excludes zero mixed
coefficients in both directions.  The acyclic support and
Lemma~\ref{lem:mix:rectangles} consequently make each such pair
comparable by a full independent rectangle.

Take a linear extension of the enlarged support.  Regard a whole
unmatched fibre with its multiplicity as one $D$-space block, and
each matched grade with its multiplicity as another block.  Put
all matched grades into one group and all unmatched fibres into
the other group; in particular every matched coefficient object
belongs wholly to the first group.  For a monic frame with rows
$f_i:U\to V_i$ define
\[
 K_0=U,\qquad K_i=\bigcap_{h\leq i}\ker f_h,
 \qquad K_{i-1}=L_i\oplus K_i.
\]
Then $U=\bigoplus_iL_i$, the restriction $f_i|_{L_i}$ is
injective, and $f_i(L_h)=0$ for $h>i$.

Process output rows $j$ in increasing order.  In row $j$, process
earlier indices $i$ in decreasing order, taking only the indices
in the other group.  Extend the current map $f_j|_{L_i}$ along
the injection $f_i|_{L_i}$ to a $D$-map $A_{ji}:V_i\to V_j$.
The required rectangle is actual and independent of the other
matched grades.  Replace
\begin{equation}\label{eq:mix:cubic-row}
 f_j\longmapsto f_j-A_{ji}f_i.
\end{equation}
The two coefficient objects are different, so this is an
ordinary lower unit $1-h$ in a single off-diagonal summand
corner, with $h^2=0$ and inverse $1+h$.

The following two invariants prove that this eliminates all
opposite-group entries, including arbitrarily interleaved
orders.  Every processed row $i$ is zero on source summands of
the other group and on every later $L_h$; its map on $L_i$ has
not changed, because earlier rows vanish there.  During the
decreasing pass for row $j$, using row $i$ affects only source
$L_h$ with $h\leq i$ in the group of $i$.  It changes no source
summand of the group of $j$, and restores no already cleared
summand with $h>i$.  Any affected smaller index is handled
later in that pass.  These assertions follow directly by
substituting the first invariant into \eqref{eq:mix:cubic-row}.

At the end the sum of source summands in either group maps only
to the target blocks of that group.  The two target projections
are sums of original whole coefficient-object projections, so
they are actual morphisms.  Together with the source projections
they give an actual direct sum of a matched and an unmatched
frame.  Every correction was a mixed rectangle from
Lemma~\ref{lem:mix:rectangles}.

The full matched supported category is finite by
Theorem~\ref{thm:matched}.  The full unmatched supported category
has entire own division rings by Lemma~\ref{lem:mix:unmatched}.
Its fixed-shape finiteness is inherited by restriction, so
Proposition~\ref{prop:mix:schurian} makes it finite.  The union
of their finite indecomposable lists generates every object by
the displayed decomposition.  Cross morphisms between the two
groups remain present.  Source-kernel splitting and the original
full nilpotent action comparison complete the return.
\end{proof}

\subsection{Subfunctors, minimal covers, and changes of variables}

We give the categorical comparisons needed for the quadratic case.
For a finite additive $O$-linear upper category $\mathcal A$ and
an additive $O$-linear family of finite functors $H_X$ on
$\mathcal A$, write $\mathcal S_{\mathcal C}(H)$ for the category
of pairs $(X,Z)$ with $Z\subseteq H_X$ a subfunctor.  Its
morphisms are all actual $f:X\to X'$ with $H(f)Z\subseteq Z'$.
A fixed shape records the lower multiplicities
and, when necessary, the finitely many evaluation dimensions.
At fixed lower multiplicities those dimensions are bounded.

\begin{lemma}[The image comparison]\label{lem:mix:image}
Let $p:P\to H_X$ range over maps from finite projective functors
on a finite upper category.  On the full subcategory for which
$P\twoheadrightarrow\im p$ is a projective cover, taking the
image is full and dense and has a uniformly nilpotent kernel on
all morphisms.  Every other object is a minimal-cover object
plus a zero map on a projective summand.  These extra pure
projectives have only finitely many indecomposable types.

Image transposition for a bifunctor finite on two finite
generators, with the appropriate opposite convention, transports
both fixed-shape finiteness and bounded ordinary indecomposable
endomorphism Loewy length in both directions.  A fixed new shape
corresponds to finitely many bounded old shapes.
\end{lemma}
\begin{proof}
Choose a generator of the upper category and its finite Artin
functor algebra $\Omega$.  A lower map preserving the images
induces a map $\im p\to\im p'$ and lifts to a projective map
$P\to P'$; this is exactly the complete morphism equation.
A kernel map has zero lower component and projective component
with image in $\ker p'\subseteq\rad P'$.  Module linearity
makes an $r$-fold product land in $J(\Omega)^rP'$ in the left
convention, or $P'J(\Omega)^r$ in the right convention.
Thus $r=\max\{1,\LL(\Omega)\}$ is a uniform exponent,
independent of multiplicity; when $\Omega=0$, all upper
projectives and the comparison kernel are zero.
Lemma~\ref{lem:nilpotent-comparison} applies to
the whole ordinary endomorphism rings; fullness then gives
isomorphism and indecomposability reflection.

For arbitrary $P\twoheadrightarrow Z$, let $Q\twoheadrightarrow Z$
be the projective cover.  Lifting gives $P\to Q$, whose image
together with the superfluous cover kernel is $Q$.  The lift is
therefore surjective and splits because $Q$ is projective.
The complement maps to zero.  This proves the decomposition
and also explains why the image kernel on the unseparated
category is not nilpotent: it contains the identities of these
pure projectives.

Here are explicit shape bounds.  Evaluate a finite functor at
the fixed upper generator and use its $O$-length.  If
$P=\bigoplus_jP_j^{b_j}$ minimally covers a subfunctor of
$H_X$, then
\begin{equation}\label{eq:mix:cover-shape}
 \sum_j b_j\leq\ell_O(\im p)\leq\ell_O(H_X).
\end{equation}
The first inequality follows because the top of the cover is
the top of its image and every simple has positive $O$-length.
For a bifunctor $R$ on finite categories with old objects
$c_1,\ldots,c_s$, fixing the new lower object $Y$ gives the
more explicit bound
\begin{equation}\label{eq:mix:transpose-shape}
 \sum_i a_i\leq
 \ell_O\left(\bigoplus_{i=1}^s R(c_i,Y)\right)
\end{equation}
for the old minimal-cover multiplicities.  There are only
finitely many integral vectors satisfying this bound.
Projective covers are unique up to isomorphism, and the full
nilpotent comparisons reflect isomorphisms, so a finite set of
old shapes suffices to give finiteness at the new shape.
For a fixed old object $X$ and representatives $d_j$ of the
other category, the other minimal-cover multiplicities have
sum at most $\ell_O(\bigoplus_jR(X,d_j))$.  This finite bound,
uniqueness of covers, and isomorphism reflection prove the
reverse assertion.  A pure projective component is a summand
of the corresponding fixed object and has bounded
multiplicities.  For raw vector-space frames, pure source
kernels are also separated; at a fixed source dimension their
dimension is bounded, and in the monic convention it is bounded
by the fibre dimension.

Finally, for a full endomorphism quotient with kernel exponent
$r$ and quotient Loewy length $h$ the original Loewy length is
at most $rh$, while passage to the quotient does not increase
it.  The separated pure types have a fixed finite maximum.
Opposite rings have the same radical powers.  This proves the
height assertions as well as the shape assertions.
\end{proof}

\begin{lemma}[The exact restriction interval]
\label{lem:mix:restriction}
Suppose first that $H_X$ is covariant on $\mathcal A$, and fix
a full additive subcategory $\mathcal A_0$.  For a subfunctor
$L\subseteq H_X|_{\mathcal A_0}$ define
\begin{align}
 T_L(a)&=\sum_{b\in\mathcal A_0,\,\alpha:b\to a}
                       H_X(\alpha)L(b),\label{eq:mix:trace}\\
 Q_L(a)&=\bigcap_{b\in\mathcal A_0,\,\beta:a\to b}
                       H_X(\beta)^{-1}L(b).
                       \label{eq:mix:cotrace}
\end{align}
The sums and intersections may be taken on a finite generator.
Then $T_L\subseteq Q_L$, both restrict to $L$, and all
subfunctors with restriction $L$ are exactly the inverse images
of arbitrary subfunctors of $Q_L/T_L$.
This is an equivalence of the complete subfunctor categories,
with literally the same lower maps and ordinary endomorphism
rings.  The restriction category embeds fully by $L\mapsto T_L$.
For contravariant functors the assertion holds with every upper
arrow reversed.  The residual functor kills all maps factoring
through $\mathcal A_0$.
\end{lemma}
\begin{proof}
Composition proves that $T_L,Q_L$ are subfunctors.  If
$\alpha:b\to a$ and $\beta:a\to c$ with $b,c\in\mathcal A_0$,
then $H_X(\beta\alpha)L(b)\subseteq L(c)$; hence $T_L\subseteq Q_L$.
The identities at objects of $\mathcal A_0$ give both
restriction equalities.  Any subfunctor $Z$ restricting to $L$
satisfies $T_L\subseteq Z\subseteq Q_L$, and the inverse-image
construction gives the converse.

Every actual lower map preserving $L$ preserves both sums and
intersections by naturality.  Its quotient map preserves
$Z/T_L$ if and only if it preserves $Z$: any ambiguity is in
the target $T_{L'}$, which is already contained in $Z'$.
This proves the equality of all morphism equations and their
compositions.  A lower map preserves $T_L$ if and only if its
restriction preserves $L$, proving fullness of the trace
embedding.  Evaluation of the residual at $\mathcal A_0$ is
zero, so every map factoring through that subcategory acts by
zero.  Reversing arrows proves the contravariant version.
Fixed normalized restriction objects keep their old underlying
lower object; consequently this operation preserves fixed-shape
finiteness and bounded ordinary height, using the trace embedding
for the restriction and the displayed equivalence for the
residual category.  Finiteness of the restriction category is
needed only when it is subsequently used as a finite coefficient
category.
\end{proof}

\subsection{The ordered quadratic restriction and its complete flags}

For the remainder of the section suppose that the characteristic is
$2$ and that at least one unmatched object occurs.  Write $d=[D:\kappa]$.
We keep the hypotheses stated at the beginning of the section.

\begin{lemma}\label{lem:mix:quadratic-order}
The unmatched objects admit an order $1,\ldots,m$ such that for
each $i<j$ exactly the direction $i\to j$ has nonzero image.
Every nonzero image is either a full $D$-linear rectangle or a
weak image of one of the following forms: the multiplication
copy of $F$ between two UP objects with the same field $F$, or
$\lambda L\subseteq D$, $\lambda\ne0$, between two DOWN
objects with the same field $L$.  A nonzero image between
different fields or different types is full.
\end{lemma}
\begin{proof}
For a fixed UP field $F=D(u)$, $u^2=c$, the bimodule
$\End_D(F)$ is a two-dimensional left $F$-space.  On it the
difference between right and left multiplication by $u$ is a
nonzero $F$-linear operator with square zero.  Indeed its square
is right multiplication by $c$ plus left multiplication by $c$,
and it is nonzero because not every $D$-linear map commutes with
$u$.  Its kernel is the one-dimensional multiplication copy of
$F$.  A bimodule subspace is invariant under this operator, so
its only nonzero proper possibility is this kernel.  This
proves the same-field assertion.

For different UP fields $F_1,F_2$, their quadratic polynomials
remain irreducible over each other: a root in the other field
would identify the two subfields in the purely inseparable
closure.  Thus $F_2\otimes_DF_1$ is their degree-four
compositum, a field.  Its action on $\Hom_D(F_1,F_2)$ makes
that space a one-dimensional module over the compositum.  A
nonzero subbimodule is therefore the whole rectangle.

For DOWN fields the image is a subspace of
$\Hom_D(D,D)=D$.  For the same $L$ it is an $L$-subspace of
the two-dimensional $L$-space $D$, hence either $\lambda L$
or all of $D$.  Distinct index-two subfields $L_1,L_2$ generate
$D$: the field $L_1L_2$ properly contains $L_1$, and
$[D:L_1]=2$.  Stability under the two field actions consequently
makes a nonzero image all of $D$.  In a mixed UP--DOWN image,
the UP-side action makes the full rectangle a one-dimensional
$F$-space, so again a nonzero image is full.

Both unmatched capacity values are $2$.
Lemma~\ref{lem:match:zero-cross} therefore excludes zero
images in both directions.  Equation~\eqref{eq:mix:span-kernel}
shows that a composable chain of nonzero images has nonzero
product space, and the acyclic-support argument excludes every
return.  Thus the relation is total, antisymmetric, and
transitive, giving the asserted order.
\end{proof}

Consider a finite $D$-space $U$.  At an UP point with field $F_i$
the marking is an $F_i$-subspace
$M_i\subseteq F_i\otimes_DU$.  Define its $D$-core and
$D$-support by
\[
 C_i=\max\{C\subseteq U:F_i\otimes_D C\subseteq M_i\},
 \qquad
 S_i=\min\{S\subseteq U:M_i\subseteq F_i\otimes_D S\}.
\]
At a DOWN point with field $L_i$ the marking is an
$L_i$-subspace $M_i\subseteq U$; set
\[
 C_i=\max\{C\subseteq M_i:C\text{ is a }D\text{-subspace}\},
 \qquad S_i=DM_i.
\]
The extrema exist by sums and intersections; in the UP case
$S_i$ is the span of the $D$-coefficients of vectors in $M_i$.
A full cross $i\to j$ imposes exactly
\begin{equation}\label{eq:mix:strong-condition}
 S_i\subseteq C_j.
\end{equation}
For UP--UP all $D$-functionals on the source first factor and
all vectors in the target first factor are available; their
rank-one products generate $F_j\otimes_DS_i$.  For UP--DOWN
the functionals generate $S_i$, which, being $D$-stable, must
lie in $C_j$.  For DOWN--UP multiplication and $D$-span
generate $F_j\otimes_DS_i$.  For DOWN--DOWN they generate
$S_i$.  These four calculations prove both implications in
\eqref{eq:mix:strong-condition}.  A weak image imposes ordinary
inclusion after its nonzero scalar has been normalized.

We next prove the two elementary flag decompositions used twice
in the quadratic argument.

\begin{lemma}[Quadratic flag projectors]\label{lem:mix:projectors}
The following are classifications by actual simultaneous
flag-preserving idempotents.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $F=D(u)$, $u^2=c\in D$, $[F:D]=2$, and let $E$
be an $F$-space with a finite $D$-flag.  It is a direct sum
of $F$-lines, each having flag values zero, possibly a single
proper $D$-line, and the whole $F$-line.  The entire own
endomorphism field of a line is $F$ for a direct full jump
and $D$ when a proper $D$-line occurs.
\item Let $D=L(u)$, $u^2=c\in L$, $[D:L]=2$, and let $E$
be an $L$-space with a $D$-flag in $D\otimes_LE$.  It is a
direct sum of $L$-rank-one objects, with a single full
$D$-line jump, and $L$-rank-two objects, with a generic
$D$-line followed at a strictly later stage by the full
$D$-plane.  The entire own fields are respectively $L$ and
$D$.
\end{enumerate}
\end{lemma}
\begin{proof}
Append zero and the full ambient space as end stages, allowing
repetitions.  For (i), write the flag as $Z_t$, choose
$v\ne0$ in its first nonzero stage $Z_i$, and let $j$ be the
first stage containing $uv$.  The vectors $v,uv$ are
$D$-independent.  Choose a $D$-functional $\psi$ such that
\begin{equation}\label{eq:mix:psi}
 \psi(Z_{j-1})=0,\qquad \psi(uv)=1,\qquad\psi(v)=0.
\end{equation}
If $j>i$, the last condition follows from the first.  If
$j=i$, then $Z_{j-1}=0$, so the two independent vectors can
be prescribed separately.  Thus the three conditions are
consistent in both cases.  Put
\[
 \phi(x)=\psi(ux)+u\psi(x),\qquad p(x)=v\phi(x).
\]
The identities $u^2=c$ and $2=0$ give
$\phi(ux)=u\phi(x)$, and \eqref{eq:mix:psi} gives
$\phi(v)=1$.  Therefore $p$ is an $F$-linear idempotent onto
$Fv$.  Before stage $i$ the flag is zero.  For $i\leq t<j$,
$\psi(Z_t)=0$, so $p(Z_t)\subseteq Dv\subseteq Z_t$.
For $t\geq j$, the stage contains $Fv$.  Thus every stage
splits into its intersection with $Fv$ and its intersection
with $\ker p$.  Induct on $\dim_F E$.  A proper nonzero
intersection with $Fv$ is a single $D$-line; two independent
$D$-vectors would span $Fv$.  Multiplication by an $F$-scalar
normalizes that line.  Its full stabilizer in $F$ is $D$;
with no proper line the stabilizer is all of $F$.

For (ii), write the flag as $Q_t$ and choose its first nonzero
stage $Q_i$.  If it contains a nonzero $L$-vector $v\in E$,
an $L$-linear projection $E\to Lv$ has $D$-extension
preserving every stage: its image $Dv$ lies in $Q_i$ and all
later stages.  This splits a rank-one object.
Otherwise choose $q=x+uy\ne0$ in $Q_i$, with $x,y\in E$.
They are $L$-independent, since a dependence would make $Dq$
contain an $L$-vector.  Put $P=D\{x,y\}$ and let $j$ be
the first stage containing $P$.  Since $Q_i\cap E=0$,
$j>i$.  For every $i\leq t<j$ the intersection $Q_t\cap P$
is precisely $Dq$, being a nonzero proper subspace of a
$D$-plane.  Choose a $D$-functional $\ell$ on $D\otimes_LE$
with
\[
 \ell(Q_{j-1})=0,\qquad\ell(x)=u,\qquad\ell(y)=1.
\]
The prescriptions agree on $Q_{j-1}\cap P=Dq$, since
$\ell(q)=u+u=0$.  Write $\ell|_E=a+ub$ with $L$-linear
$a,b:E\to L$, and define
\[
 p(v)=b(v)x+a(v)y.
\]
It fixes $x,y$ and is an $L$-idempotent onto $Lx\oplus Ly$.
For $z\in Q_{j-1}$ its extended coefficient maps satisfy
$a_D(z)=u b_D(z)$, so
$p_D(z)=b_D(z)(x+uy)\in Dq$.  Later stages contain the
image plane and earlier stages are zero.  This again splits
the whole flag and permits induction on $\dim_LE$.
In the rank-two basis the proper line is $D(1,u)$, and its
entire $L$-linear stabilizer is
\begin{equation}\label{eq:mix:regular-quadratic}
 \left\{\begin{pmatrix}r&s\\cs&r\end{pmatrix}:r,s\in L\right\}
 \cong D,
 \qquad
 M(r,s)M(t,w)=M(rt+csw,rw+st).
\end{equation}
The two entry stages are strictly different by the construction.
The list is finite for any fixed number of flag stages, and
the projectors prove exhaustion of all objects.
\end{proof}

\begin{lemma}[The full quadratic flag category]
\label{lem:mix:flag-category}
Let $\mathcal G$ be the category of all systems of markings on
the ordered unmatched points, with the cross conditions just
described and all preserving $D$-linear maps.  It is finite.
Its indecomposables are the following actual objects:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $1\leq t\leq m+1$, the cut $Y_t$, with underlying
space $D$, zero marks before $t$, and full marks from $t$
onwards.  Its whole endomorphism ring is $D$.
\item In a homogeneous UP segment with field $F=D(u)$, the
objects $Z_{ab}$, $1\leq a<b\leq m+1$, with underlying
space $D^2$ and marks zero before $a$, $F(1,u)$ for
$a\leq i<b$, and full afterwards.  Their whole own field
is $F$.
\item In a homogeneous DOWN segment with field $L$, the
objects $W_{ab}$ with underlying space $D$ and marks zero
before $a$, $L$ for $a\leq i<b$, and full afterwards.
Their whole own field is $L$.
\end{enumerate}
The generic interval $[a,b)$ must lie in one homogeneous
segment and must not contain both endpoints of any full skip.
This admissibility condition removes precisely the forbidden
objects and changes none of the Hom spaces between surviving
ones.

Write $G_{ab}$ for either kind of generic atom and let $r_{ab}$
be its underlying $D$-dimension, equal to $2$ in UP and $1$ in
DOWN.  The whole Hom table is
\begin{equation}\label{eq:mix:flag-hom}
\begin{array}{c|c|c}
\text{source and target}&\text{condition}&\text{whole Hom}\\\hline
Y_t\to Y_s&t\geq s&D\\
Y_t\to G_{ab}&t\geq b&D^{r_{ab}}\text{ (all columns)}\\
G_{ab}\to Y_t&a\geq t&(D^{r_{ab}})^*\text{ (all rows)}\\
G_{ab}\to G_{ce}&c\leq a<e\leq b&
                F\text{ in UP, or }L\text{ in DOWN}\\
G_{ab}\to G_{ce}&a\geq e&\Mat_{r_{ce}\times r_{ab}}(D).
\end{array}
\end{equation}
In the last row $c<e\leq a<b$ makes the other endpoint
inequalities automatic.  All omitted spaces are zero.  The
overlap row occurs only in the same homogeneous segment.
At arbitrary multiplicities every entry of the displayed
rectangle is independent, and all compositions are ordinary
$D$-matrix products.  A disjoint rectangle factors, as a sum
of rank-one products, through cuts; an overlap field map
does not factor through any cut.
\end{lemma}
\begin{proof}
Cores and supports are increasing along weak inclusions and
full crosses.  At a full adjacent cross $i\to i+1$, choose
\[
 U=S_i\oplus E\oplus T,\qquad S_i\oplus E=C_{i+1}.
\]
Every earlier mark is supported on $S_i$, and every later
mark contains the full scalar extension, or the full
$D$-space, $C_{i+1}$.  Therefore the restriction is the direct
sum of its left part on $S_i$, a cut on $E$, and its right
part on $T$.  This is a decomposition of the present
restriction; the exterior matched values are retained.
Repeating at all full adjacent crosses leaves segments of
one type and one field.  In a DOWN segment normalize adjacent
weak lines $\lambda_iL$ successively by nonzero $D$-scalar
coordinate changes.  A weak skip then contains the composed
$L$-line and equals it.  UP weak lines already are the
multiplication field.  Full skips remain full.

For an all-weak UP segment apply part (ii) of
Lemma~\ref{lem:mix:projectors} with smaller field $D$ and
larger field $F$.  It gives exactly the $D$-cuts and the
$D$-rank-two generic objects in the statement.  For an
all-weak DOWN segment apply part (i) with smaller field $L$
and larger field $D$.  Each $D$-line has marks zero,
optionally $L$, and then $D$, giving the cut and generic
objects listed above.  Both are simultaneous ordinary
decompositions.  A generic proper mark has $D$-core zero
and full $D$-support.  Hence a full skip violates
\eqref{eq:mix:strong-condition} exactly when both endpoints
lie in its generic interval.  Every cut obeys the condition.
Since it is closed under direct summands, it selects precisely
the admissible generic atoms.  Morphisms between them are
still all preserving $D$-maps.

To prove \eqref{eq:mix:flag-hom}, test such a map at every
zero, generic, and full stage.  A nonzero map from a generic
source to a generic target requires $a\geq c$: otherwise
it must kill a mark of full $D$-support.  It also requires
$b\geq e$: otherwise a full source value maps into a target
with zero $D$-core.  Under these inequalities an overlap
requires preservation of the common generic marking. In UP write
$F=D(u)$ with $u^2=\gamma\in D$. The equation
\[
 M\binom{I}{uI}=\binom{I}{uI}Z
\]
with $D$-blocks gives
$M=\left(\begin{smallmatrix}P&Q\\\gamma Q&P\end{smallmatrix}\right)$
and $Z=P+uQ$, the entire regular $F$-rectangle.  In DOWN
it says exactly that all entries lie in $L$.  In the disjoint
case every nonzero source stage lands in a full target
stage, so every $D$-matrix is allowed.  A $D$-column in
$F(1,u)$ is zero, and a $D$-row annihilating $F(1,u)$ is
zero; the corresponding DOWN assertions say that a nonzero
$D$-line cannot lie in $L$ and that $L$ spans $D$.  These
facts give all cut-to-generic and generic-to-cut zeros and
full spaces.  The cut-to-cut test is just $t\geq s$.

These equations are entrywise at all multiplicities.  They
are equations for actual $D$-maps, so compositions are their
actual products.  If $a\geq e$, choose any cut index
$e\leq t\leq a$.  Every rectangle is a sum of a column
times a row through $Y_t$.  Factoring an overlap through a
cut would require these same incompatible inequalities
$e\leq t\leq a<e$.  This proves the last assertion.
The zero marking $Y_{m+1}$ is included: it may have
nonzero exterior values later.
\end{proof}

\subsection{The first transpose, exceptional grades, and actual windows}

For an original raw frame $u:U\to V(X)$, Yoneda gives
\begin{equation}\label{eq:mix:first-transpose}
 \Hom_{\mathcal C}(X,-)\longrightarrow
 H_U(-)=\Hom_D(U,V(-))\cong V(-)\otimes_DU^*.
\end{equation}
If $(s,f)$ is a frame morphism, precomposition gives the
commutative square from the primed representable to the
unprimed representable and from $H_{U'}$ to $H_U$.
Thus taking the image reverses morphisms.  In the new lower
variable $U^*$ the functor is covariant, and in the old
upper category $\mathcal C$ it is covariant.  Lemma
\ref{lem:mix:image} applies to all representables, including
their actual summands, and supplies the full comparison, its
uniform radical bound, the finite pure types, and the
finite sets of old shapes.

Restrict this covariant functor to all unmatched objects.
The restriction category is precisely $\mathcal G$ in
Lemma~\ref{lem:mix:flag-category}.  Apply
Lemma~\ref{lem:mix:restriction} to this whole subcategory.
The remaining finite bifunctor is
\begin{equation}\label{eq:mix:R-bifunctor}
 R:\mathcal G\times\mathcal B\longrightarrow\modu D,
 \qquad R_g(b)=(Q_g/T_g)(b),
\end{equation}
covariant in both actual variables.  We retain the actual
category $\mathcal B$, including maps which now act by zero.

Call a matched grade exceptional to an unmatched point when
the two mixed coefficient directions both vanish.

\begin{lemma}\label{lem:mix:exceptional}
Relative to any quadratic unmatched point, a matched
coefficient object has at most one exceptional grade, and
a matched triple has none.
\end{lemma}
\begin{proof}
Suppose that two selected grades of one matched object are
exceptional.  Write $l,f,d$ for the own-field, fibre, and
target-field dimensions of the unmatched point.  On
multiplicity $b$, the selected matched coordinates of every
actual isomorphism have the form
\[
 \begin{pmatrix}Q&0\\T&Q\end{pmatrix},
 \qquad Q\in\operatorname{GL}_b(D),\quad T\in\Mat_b(D).
\]
All possible $T$ are allowed in this necessary group. Put arbitrary
raw frames into the unmatched multiplicity $a$ and these
two matched grades, setting all other rows to zero.  The
parameter dimension is $c(fa+2db)$, while the necessary
group dimension is $la^2+2db^2+dc^2$.  Common
$\kappa$-scalars stabilize the parameters.  Fixed-shape
finiteness therefore forces
\[
 la^2+2db^2+dc^2-c(fa+2db)\geq1.
\]
For UP take $l=f=2d$, $a=b=1$, $c=2$; for DOWN take
$l=d/2$, $f=d$, $a=2$, $b=1$, $c=2$.  In each case the
left side is zero, a contradiction.

Now let grade $q$ of a matched triple be exceptional.  Take
equal underlying $D$-dimensions $W=D^n$ for the unmatched
fibre and for each matched grade.  In UP take unmatched
multiplicity $a$, so $n=2a$ and its head group is
$\operatorname{GL}_a(F)$.  In DOWN its head group is
$\operatorname{GL}_n(L)$.  Every full actual isomorphism is
contained in the coefficient form
\begin{equation}\label{eq:mix:exceptional-full-matrix}
 \begin{pmatrix}
 P&R_1&R_2&R_3\\
 C_1&Q&0&0\\
 C_2&T_{21}&Q&0\\
 C_3&T_{31}&T_{32}&Q
 \end{pmatrix},\qquad R_q=C_q=0.
\end{equation}
Here $P$ is the entire unmatched field matrix in its
$D$-realization and $Q$ is the common matched head.
All old tails and all mixed blocks are retained; any extra
relations only restrict this displayed set.

For the other two indices $i,j$ choose arbitrary
$n/2$-dimensional $D$-subspaces with inclusions $E_i,E_j$.
The frame has a main source $W$ with identity entries at
the unmatched row and at grade $q$, and has two separate
marker columns $E_i,E_j$ at their respective grades.
It is monic.  Let $H$ be a completely arbitrary source
isomorphism, with main index $0$.  Primes denote the target
marker inclusions.  Multiplication of the complete matrix
\eqref{eq:mix:exceptional-full-matrix} by these three
columns gives the following exhaustive equations, with
duplicate main-row equations combined:
\[
\begin{array}{c|l}
q&\text{equations}\\\hline
1&
\begin{gathered}
H_{00}=P=Q,\quad H_{02}=R_2E_2=0,\quad H_{03}=R_3E_3=0,\\
C_2+T_{21}=E'_2H_{20},\quad C_3+T_{31}=E'_3H_{30},\\
QE_2=E'_2H_{22},\quad T_{32}E_2=E'_3H_{32},\\
0=E'_2H_{23},\quad QE_3=E'_3H_{33}
\end{gathered}\\[2.5ex]
2&
\begin{gathered}
H_{00}=P=Q,\quad H_{01}=R_1E_1=T_{21}E_1,\quad
H_{03}=R_3E_3=0,\\
C_1=E'_1H_{10},\quad C_3+T_{32}=E'_3H_{30},\\
QE_1=E'_1H_{11},\quad T_{31}E_1=E'_3H_{31},\\
0=E'_1H_{13},\quad QE_3=E'_3H_{33}
\end{gathered}\\[2.5ex]
3&
\begin{gathered}
H_{00}=P=Q,\quad H_{01}=R_1E_1=T_{31}E_1,\quad
H_{02}=R_2E_2=T_{32}E_2,\\
C_1=E'_1H_{10},\quad C_2=E'_2H_{20},\\
QE_1=E'_1H_{11},\quad T_{21}E_1=E'_2H_{21},\\
0=E'_1H_{12},\quad QE_2=E'_2H_{22}.
\end{gathered}
\end{array}
\]
In every case $P=Q$ and
$QE_s=E'_sH_{ss}$ for each marker $s$.  Since $Q$ is
invertible, these equations carry both marker subspaces
to their counterparts.  Possible main-from-marker blocks
$H_{0s}$ are present in the table and do not change either
conclusion.  In UP the product of the two
$\operatorname{Gr}_D(a,D^{2a})$ cells has dimension
$2da^2=\dim_\kappa\operatorname{GL}_a(F)$.  In DOWN,
choosing $n$ even, the two
$\operatorname{Gr}_D(n/2,D^n)$ cells have total dimension
$dn^2/2=\dim_\kappa\operatorname{GL}_n(L)$.  The common
scalar stabilizer gives a contradiction in both cases.
Thus no triple grade is exceptional.
\end{proof}

For a matched grade $q$, the unmatched points mapping to it
form an initial segment, and those receiving a map from it
form a final segment.  Indeed composing an unmatched image
with the independent mixed rectangle and using
\eqref{eq:mix:span-kernel} gives a nonzero coefficient at
the required endpoint.  The two segments are disjoint by
acyclicity.  Define
\begin{equation}\label{eq:mix:window-endpoints}
 l_q=\max(\{i:i\to q\}\cup\{0\}),\qquad
 r_q=\min(\{i:q\to i\}\cup\{m+1\}).
\end{equation}
The exceptional indices are exactly $l_q<i<r_q$.

\begin{lemma}[The actual windows]\label{lem:mix:windows}
At a matched grade $q$ the bifunctor \eqref{eq:mix:R-bifunctor}
has values
\begin{align}
 R(Y_t)(q)&=D\quad\Longleftrightarrow\quad l_q<t\leq r_q,
                                  \label{eq:mix:cut-window}\\
 R(G_{ab})(q)&=D^{r_{ab}}\quad\Longleftrightarrow\quad
                      l_q<a<b\leq r_q,\label{eq:mix:generic-window}
\end{align}
and zero otherwise.  The identifications intertwine every
actual morphism in both variables.  Each generic value has
at most one live grade in any matched coefficient object,
none in a triple, and the whole matched own radical acts
by zero on it.  Every admissible generic interval that is
active anywhere has length at most two.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:mix:rectangles} gives all independent
$D$-functionals and columns at every comparable pair.
Therefore the trace at $q$ is the $D$-support of its
incoming marks and the cotrace is the $D$-core required by
all outgoing marks.  For $Y_t$ the trace is zero precisely
when $l_q<t$, and the cotrace is full precisely when
$t\leq r_q$.  For a generic marking the core is zero and
the support is the entire underlying $D$-space.  Its trace
is zero precisely when $l_q<a$, and its cotrace is full
precisely when $b\leq r_q$.  This proves both formulas
as trace/cotrace equalities.
Every retained coordinate is the original coordinate,
and every map is its induced scalar, row, column, or
matrix action.  Sums, intersections, and quotients are
natural, proving the all-morphism assertion.

An active generic makes $q$ exceptional to every point
of its nonempty interval.  Lemma~\ref{lem:mix:exceptional}
therefore gives at most one active grade per matched
object and excludes triples.  All entries of its own
radical go strictly between different grades.  Since all
but at most one grade have vanished, this entire radical
acts by zero; the remaining own action is scalar $D$.

Suppose an admissible $[a,b)$ with $b-a\geq3$ is active
at $q$.  Its strict subinterval $[a+1,b-1)$ is nonempty,
admissible, and active there by the same window formula.
The complete Hom table gives zero in both directions
between these two generic objects.  Restrict to them
as lower types and evaluate the residual functor on the
matched object containing $q$.  Its entire own action
on these values is scalar $D$, by the preceding paragraph.
Taking the upper trace of an arbitrary $D$-subspace
therefore recovers exactly that subspace at this object.
It embeds the complete two-type subspace category with
the same ordinary endomorphism rings and the same lower
shape.  Both types have capacity value $2$ relative to
$D$, contradicting Lemma~\ref{lem:match:zero-cross}.
Thus the long generic is inactive everywhere.
This argument bounds active admissible generic intervals;
it places no bound on the length of an arbitrary cut
window when a full skip makes the long generic inadmissible.
\end{proof}

\subsection{The second transpose and the full reflected duality}

An arbitrary subfunctor of $R_g$ on $\mathcal B$ has a
minimal projective cover
\[
 \Hom_{\mathcal B}(b,-)\longrightarrow R_g.
\]
Yoneda identifies this transformation with an element
$z\in R(g,b)$.  If $\alpha:g\to g'$ and $\beta:b'\to b$,
the complete element equation is
\begin{equation}\label{eq:mix:second-element-square}
 R(\alpha,1_b)z=R(1_{g'},\beta)z'.
\end{equation}
Transpose on the other variable by taking the image of
\[
 \Hom_{\mathcal G}(g,-)\longrightarrow R(-,b).
\]
Equation~\eqref{eq:mix:second-element-square} reverses its
morphisms: the lower map is now $\beta:b'\to b$.
Lemma~\ref{lem:mix:image} gives the full comparison with
lower category the actual $\mathcal B$ and upper functor
\begin{equation}\label{eq:mix:second-covariance}
 H_b(g)=R(g,b),\qquad H_b\text{ is covariant on }\mathcal G.
\end{equation}
Both comparisons use minimal covers and separate their pure
projective types.  Their fixed-shape bounds are
\eqref{eq:mix:cover-shape}--\eqref{eq:mix:transpose-shape};
their ordinary height losses are bounded independently of
multiplicity.  In particular the present category still has
bounded indecomposable ordinary height and finite classes at
each fixed shape.

For fixed $b$, put $V_t=H_b(Y_t)$. With the present cut labels,
covariance gives $V_{m+1}\to\cdots\to V_1$.
We now reverse the flag category by duality.

\begin{lemma}[Reflected annihilator duality]
\label{lem:mix:reflection}
Reflect unmatched points by $i\mapsto m+1-i$.  On cuts
and generic intervals set
\begin{equation}\label{eq:mix:reflected-indices}
 t\longmapsto m+2-t,\qquad
 [a,b)\longmapsto[m+2-b,m+2-a).
\end{equation}
Taking the underlying $D$-dual and the annihilators
specified below gives an additive anti-equivalence between
the full original flag category and the full reflected
one.  It includes every weak map, every full rectangle,
all admissibility conditions, and every composition.
Precomposing \eqref{eq:mix:second-covariance} with this
anti-equivalence makes $H$ contravariant on the reflected
category.  It leaves the actual lower category $\mathcal B$
and its residue fields unchanged.
\end{lemma}
\begin{proof}
At an UP point write $F=D(u)$ with $u^2=\gamma\in D$.
Take the annihilator of
$M\subseteq F\otimes_DU$ in $F\otimes_DU^*$ under the
ordinary $F$-bilinear evaluation pairing.  Double
annihilators recover $M$.  For every actual $D$-map $f$,
$f_FM\subseteq M'$ if and only if
$f_F^*(M'^\perp)\subseteq M^\perp$.  The generic line
$F(1,u)$ has annihilator $F(u,1)$; exchanging the two
$D$-coordinates gives its displayed normal form.  For
the preceding stabilizer matrix and the exchange matrix,
\[
 M=\begin{pmatrix}a&b\\\gamma b&a\end{pmatrix},\qquad
 B=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 M^tB=BM.
\]
Thus the entire transposed regular field action is identified
with the original one.

At a DOWN point $D=L(u)$ choose the $L$-functional
$\tau:D\to L$ with $\tau(1)=0$, $\tau(u)=1$.
The pairing $\tau(xy)$ is nondegenerate, since for $x\ne0$
one can take $y=x^{-1}u$.  For $M\subseteq U$ define
\[
 M^\perp=\{\phi\in U^*:\tau(\phi(m))=0
                                  \text{ for every }m\in M\}.
\]
The map $U^*\to\Hom_L(U,L)$, $\phi\mapsto\tau\phi$,
is an isomorphism by nondegeneracy, so this operation has
the double-annihilator property.  Consequently, for every
$D$-linear $f$,
\[
 fM\subseteq M'\quad\Longleftrightarrow\quad
 f^*(M'^\perp)\subseteq M^\perp.
\]
The generic line $L\subset D$ is its own annihilator.
Each different DOWN field may use its own functional
$\tau$; no inseparable field trace is used.

In both cases the exact core/support identities, using
$D$-annihilators, are
\begin{equation}\label{eq:mix:dual-core-support}
 C(M^\perp)=S(M)^{\perp_D},\qquad
 S(M^\perp)=C(M)^{\perp_D}.
\end{equation}
For UP, expansion in a $D$-basis of $F$ gives the first
identity, and double annihilators give the second.  For
DOWN a functional belongs to the $D$-core exactly when
every $D$-multiple of it annihilates $M$.  The equations
$\tau(a\phi(m))=0$ for all $a\in D$ are equivalent to
$\phi(m)=0$, by the nondegenerate pairing.  This is
precisely annihilation of $DM=S(M)$; again double
annihilators give the second identity.

It follows that the full-cross condition
$S_i\subseteq C_j$ becomes $S'_j\subseteq C'_i$.
Reflection makes it the forward full-cross condition
again.  Every full skip is therefore reflected with all
its object constraints.  Weak inclusions become the
reflected weak inclusions; an arbitrary complete rectangle
becomes its complete transpose.  Transpose reverses every
ordinary product, and the displayed equivalences hold
for every preserving map.  We obtain an actual
anti-equivalence
$\mathcal G_{\mathrm{ref}}^{\op}\simeq\mathcal G$.
Precomposition is an equivalence of the corresponding
upper functor categories and preserves every subfunctor
and every lower morphism.  It hence preserves whole
ordinary endomorphism rings.  The old window $(l,r]$
becomes
\begin{equation}\label{eq:mix:reflected-window}
 (m+1-r,m+1-l].
\end{equation}
The lower object is untouched.  In particular its
original residue is still the same $\kappa$-field $D$.
\end{proof}

Rename the reflected category and labels as $\mathcal G$.
From now on $H_X$ is contravariant on it and
\begin{equation}\label{eq:mix:increasing-cuts}
 V_t=H_X(Y_t),\qquad
 V_1\longrightarrow V_2\longrightarrow\cdots
                       \longrightarrow V_{m+1}
\end{equation}
is the actual cut chain.  The reflected window formulas
are still \eqref{eq:mix:cut-window} and
\eqref{eq:mix:generic-window}, with reflected endpoints.
For a homogeneous sector put
\[
 \mathcal T(K)=
 \begin{cases}
 F\otimes_DK,&\text{UP, with peak field }S=F,\\
 \operatorname{Res}_{D/L}K,&\text{DOWN, with peak field }S=L.
 \end{cases}
\]
On a single window, the image of $V_a\to V_b$ is a
$D$-line precisely when $l<a<b\leq r$.  Therefore the
actual window construction gives a natural identification
\begin{equation}\label{eq:mix:window-image}
 H_X(G_{ab})\cong
 \mathcal T\bigl(\im(V_a\longrightarrow V_b)\bigr).
\end{equation}
It holds on direct sums and actual summands.  Every actual
lower matrix acts on the retained coordinates by its
original $D$-coefficients, so the identification is natural
for all lower morphisms as well.

\subsection{Deleting the cuts with exact residue fields}

\begin{lemma}\label{lem:mix:cut-deletion}
All upper cuts may be prescribed successively using only
Theorem~\ref{thm:matched}.  The resulting lower category
$\mathcal C'$ is finite and every one of its
indecomposable objects has residue field exactly $D$ as a
$\kappa$-field.  This includes all types whose value at
any particular cut is zero.  Its objects may be represented
by actual pairs $(X,L)$, where $X\in\mathcal B$ and
$L\subseteq V$ is a subrepresentation of the full chain
\eqref{eq:mix:increasing-cuts}; all ordinary lower maps
preserving this data are retained.
\end{lemma}
\begin{proof}
Initially every indecomposable of the actual lower category
$\mathcal B$ has residue $D$.  Each upper cut has entire
endomorphism ring $D$.  Removing other cuts by the
restriction interval does not change that ring: by
\eqref{eq:mix:flag-hom}, a different cut cannot both
receive a nonzero map from this cut and return one.
Thus the ideal of maps factoring through any already
removed cuts has zero diagonal corner here.

Evaluate the current functor at one cut.  Its values are
$D$-spaces, and its central $O$-action factors through
$\kappa$ by $O$-linearity and the action of the upper
cut.  The trace embedding of
Lemma~\ref{lem:mix:restriction} gives the bounded
ordinary-height hypothesis for its whole subspace
category.  The fixed-shape property is inherited by that
embedding; alternatively it follows from
Lemma~\ref{lem:match:fixed-shape}.  Apply the already
proved Theorem~\ref{thm:matched}.  The category at this
evaluation is finite, and every primitive residue remains
the same $\kappa$-field $D$ because \emph{all} old lower
types have that residue.  An old type of zero value is
retained as its pure lower object, with its original
residue $D$; it may be nonzero at a later evaluation.
If the raw-frame description is used, its pure source
also has residue $D$.

Now use the exact restriction interval.  It preserves
every endomorphism ring in the whole residual category,
retains all actual lower maps, and leaves a functor on the
upper quotient.  Its new lower category is finite and
still has residue field $D$ at every indecomposable. This verifies
the same hypotheses at the next cut.  Induction through
the finitely many cuts proves the claim.  At every step
the finite-type input is Theorem~\ref{thm:matched},
which preserves these residue fields.

Prescribing all cut values is exactly prescribing a
subrepresentation $L$ of the actual cut chain.  The
successive trace/cotrace equivalences are the full
restriction equivalence for this entire chain, so the
resulting objects and maps have the stated description.
At a fixed new lower multiplicity vector, the finitely
many chosen normalized pairs have a fixed previous
underlying lower object.  Together with the finite sets
of old shapes in Lemma~\ref{lem:mix:image}, this also
retains fixed-shape finiteness for the remaining problem.
\end{proof}

\begin{lemma}[The natural interval defect]
\label{lem:mix:defect}
For a pair $(V,L)$ in Lemma~\ref{lem:mix:cut-deletion},
define the $D$-space
\begin{equation}\label{eq:mix:K-defect}
 K_{ab}(V,L)=
 \frac{L_b\cap\im(V_a\longrightarrow V_b)}
      {\im(L_a\longrightarrow V_b)}.
\end{equation}
The residual value at every admissible generic interval
$[a,b)$ is naturally $\mathcal T(K_{ab})$.  For
$c\leq a<e\leq b$, the entire overlap field Hom acts
by its scalar times the $D$-map
\begin{equation}\label{eq:mix:K-map}
 K_{ce}\longrightarrow K_{ab}
\end{equation}
induced by $V_e\to V_b$.  Every disjoint full rectangle
acts by zero.  These formulas describe all morphisms and
their compositions, naturally on $\mathcal C'$.
\end{lemma}
\begin{proof}
Put $W_{ab}=\im(V_a\to V_b)$.  In the contravariant
convention, maps $G_{ab}\to Y_t$ exist for $t\leq a$
and are all rows.  Under \eqref{eq:mix:window-image}
their images span
\begin{equation}\label{eq:mix:exact-trace}
 T_L(G_{ab})=\mathcal T\bigl(\im(L_a\to V_b)\bigr).
\end{equation}
Earlier $t$ add nothing, because $L$ is a
subrepresentation; the endpoint $t=a$ supplies all
independent coefficient inclusions.  Dually, the maps
$Y_t\to G_{ab}$ for $t\geq b$ are all columns.
The endpoint $t=b$ tests every coefficient, and every
later test follows from $L_b\to L_t$.  Consequently
\begin{equation}\label{eq:mix:exact-cotrace}
 Q_L(G_{ab})=\mathcal T(L_b\cap W_{ab}).
\end{equation}
For UP these are the two independent $D$-component
inclusions and tests in $F\otimes_DW_{ab}$; for DOWN
they are all scalar $D$-multiplications on
$\operatorname{Res}_{D/L}W_{ab}$.  Since $L_b$ and
$W_{ab}$ are $D$-spaces, the latter tests give the same
intersection.  Thus both displays are equalities.
Extension and restriction of scalars are exact, and
their quotient is \eqref{eq:mix:K-defect}.

For \eqref{eq:mix:K-map}, $V_e\to V_b$ takes $L_e$
into $L_b$ and the image from $V_c$ into the image from
$V_a$, since $c\leq a$.  It takes the denominator
coming from $L_c$ into that from $L_a$.  Hence it
induces the indicated $D$-map.  The whole overlap Hom
is precisely the field line in \eqref{eq:mix:flag-hom},
so all its scalar multiples act as stated.  If the
outer intervals are disjoint, every $D$-rectangle is a
sum of products through cuts by that same table.  The
residual vanishes on the cuts, so the entire rectangle
acts by zero.  Equivalently its image lies in the
denominator of \eqref{eq:mix:K-defect}.  These are
induced maps of the original chain, so their products
are the original induced products, including the zero
products.  Every lower map of pairs preserves all
the images, intersections, and denominators.  This
proves the stated naturality on all actual Hom sets.
\end{proof}

Only intervals
\[
 S_i=[i,i+1),\qquad T_i=[i,i+2)
\]
can be active, by Lemma~\ref{lem:mix:windows}.
The direction in which the residual functor acts is
\begin{equation}\label{eq:mix:alternating-line}
 S_1\longrightarrow T_1\longrightarrow S_2
 \longrightarrow T_2\longrightarrow\cdots
 \longrightarrow S_m.
\end{equation}
Missing or inactive positions may be kept with zero
value.  Let $J$ denote the radical ideal of the remaining
upper category of short intervals, modulo maps factoring
through cuts or inactive objects.  The Hom table and
Lemma~\ref{lem:mix:defect} give the relations
\begin{equation}\label{eq:mix:cube-zero}
 S_i\longrightarrow T_i\longrightarrow S_{i+1}=0,
 \qquad J^3=0.
\end{equation}
The second assertion follows because every path of
length three contains a displayed two-step path.
The other two-step path
$T_i\to S_{i+1}\to T_{i+1}$ can survive.  If the
long atom $[i,i+3)$ is admissible, the same overlap
map also factors through it and hence acts by zero,
since that atom is globally inactive.  If a full
skip makes this long atom inadmissible, that extra
factorization is absent.

A nonzero two-step path occurs as follows. With four cuts take
$V_1=V_2=V_3=V_4=D^n$, all arrows the identity,
$L_1=L_2=0$, and $L_3=L_4=D^n$.  If a full skip
excludes $[1,4)$ while the shorter intervals remain,
then
\[
 K_{13}=K_{23}=K_{24}=D^n,
\]
and both maps $K_{13}\to K_{23}\to K_{24}$ are the
identity.  Deleting inactive long atoms cannot kill
a single adjacent edge in
\eqref{eq:mix:alternating-line}: the two endpoint
inequalities for a factor through $[a,b)$ put both
its endpoints between those of the adjacent short
pair, forcing $b-a\leq2$.  Only the indicated
$T$--$S$--$T$ two-step outer pair can contain an
intermediate interval of length three.  Thus all
remaining Hom spaces and their products are exactly
those of the displayed line with these zero
relations.  Different homogeneous field
segments have no overlap Hom after the cuts are
removed.

\subsection{The entire effective category of short intervals}

For each homogeneous sector the zero-one matrices in
\eqref{eq:mix:alternating-line} and
\eqref{eq:mix:cube-zero} define a $D$-representation
$K(X)$ for $X\in\mathcal C'$.  The actual residual
functor is its extension to $F$ in UP or its
restriction to $L$ in DOWN, with the induced action of
every original lower map.

\begin{lemma}\label{lem:mix:thin-intervals}
For every lower indecomposable $x\in\mathcal C'$
and every coordinate, $\dim_DK_i(x)\leq1$.
The whole own radical acts by zero on every
coordinate, and each nonzero coordinate has the
same residue-$D$ action.  An active $x$ has just
one nonzero thin identity interval, in just one
homogeneous sector.  Its length is at most three.

After splitting whole-zero types and taking the
whole joint action, the entire effective lower
category has own field $D$ and the following full
description.  Its interval endpoints are
coordinatewise ordered.  Between distinct
intervals every allowable canonical interval Hom
is present in full, and no other Hom is present.
Distinct types with identical intervals form a
one-way ordered chain of copies.  All products
are the actual interval products.
\end{lemma}
\begin{proof}
At a nonzero coordinate, let $E$ be the complete effective
image of $\End(x)$ on $K_i(x)$. It is a finite
$\kappa$-algebra: the central maximal ideal acts
by zero on this $D$-space.  Its kernel in the old
local ring is proper and hence nilpotent, and its
residue is still exactly $D$ by
Lemma~\ref{lem:mix:cut-deletion}.  It commutes with
the right $D$-action.  The algebra
$D\otimes_\kappa D$ is local with unique simple
module $D$, as proved in the capacity argument.
Consequently an $E$--$D$ composition flag of
$K_i(x)$ has standard $D$ factors.  In the UP
evaluation $F\otimes_DK_i(x)$ there is one
$D$--$F$ simple factor per such $D$-grade; in
DOWN the same is true of
$\operatorname{Res}_{D/L}K_i(x)$ as a
$D$--$L$ bimodule.  Both valuations are $2$.
The full trace embedding at this upper coordinate
returns its whole evaluation subspace category
to the residual category.  Its own upper ring
is the displayed field: no cut or different
interval can give a nonzero return to it.
Thus its fixed-shape finiteness is inherited.
Lemma~\ref{lem:match:capacity}, in the form
$2t<4$, forces $t=1$ and hence
$\dim_DK_i(x)=1$.

The action on a one-dimensional $D$-space kills
the own radical.  Its residue map is a
$\kappa$-embedding $D\to D$, hence the identity
by pure inseparability.  This is the same
diagonal action at every nonzero coordinate.
The $D$-representation $K(x)$ therefore has at
most one dimension at each vertex.  Split it
where a connecting scalar is zero and normalize
every nonzero scalar to one along each resulting
component.  These are thin identity intervals.
The path relation $J^3=0$ makes each interval
have at most three vertices.

Suppose two components occur for the same $x$,
allowing different fields and either type.
On $x^n$, with $n$ even, choose a middle-dimensional
marking constant along the identity arrows of
each selected component, and zero on all others.
These are actual subrepresentations.  At an UP
component the cell
$\operatorname{Gr}_F(n/2,F^n)$ has
$\kappa$-dimension $dn^2/2$.  At a DOWN
component the cell
$\operatorname{Gr}_L(n,\operatorname{Res}_{D/L}D^n)$
has the same dimension.  Every actual lower
isomorphism acts on both components by the
single residue matrix in $\operatorname{GL}_n(D)$.
The product of the two cells has dimension
$dn^2$, equal to that group's dimension, and
the common $\kappa^\times$ fixes both markings.
Fixed-shape finiteness excludes this.

Between two thin intervals the canonical
Hom of line representations has dimension at
most one over $D$.  Its exact test, for
inclusive endpoints, is
\begin{equation}\label{eq:mix:interval-hom}
 \Hom_D(I[a,b],I[c,e])=D
 \quad\Longleftrightarrow\quad c\leq a\leq e\leq b.
\end{equation}
To derive it, the common scalar on the overlap
is forced by the identity arrows.  An incoming
source arrow at the left end of the target
forces that scalar to zero unless $c\leq a$;
an outgoing target arrow beyond the source
forces zero unless $e\leq b$.  A nonempty
overlap is $a\leq e$.  Under these three
conditions the scalar identity on the overlap
and zero elsewhere commutes with every arrow,
proving the converse and the dimension assertion.
The actual image is stable under the full
residue-$D$ actions of both endpoints, so it
is either zero or this whole canonical line.

If two supports overlap and both actual
cross directions are zero, trace at a common
coordinate gives a two-type subspace problem
with own fields $D$ and valuation $2+2$.
Lemma~\ref{lem:match:zero-cross} excludes it.
Strict nesting of both endpoints gives zero
canonical Hom in both directions by
\eqref{eq:mix:interval-hom}; hence it is
impossible.  The endpoints are consequently
coordinatewise ordered.  For different
intervals the unique allowable direction on
an overlap must therefore be present.

For equal intervals two nonzero directions
between different lower primitive types would
compose to a nonzero scalar action.  But a
composition through a different primitive is
in the original own radical, whose action has
just been proved zero.  Thus only one
direction exists.  At least one exists by
the same common-coordinate capacity argument.
Nonzero compositions make these directions
transitive, giving the asserted chain of copies.

Order the different endpoint pairs
coordinatewise and insert each chain of
copies at its pair.  If the outer intervals
overlap, every intervening interval contains
their common coordinates, and the canonical
maps compose to the canonical nonzero map.
If the outer intervals are disjoint, their
composite is zero.  Thus the description
determines the complete effective Hom and
composition, including maps factoring
through intervening types.

Finally, the joint action kernel on active
types is contained in the finite categorical
radical, and one fixed power kills it on
every multiplicity matrix.  It has no
primitive identity in its kernel.  The
whole-zero types must first be separated
as actual pure objects; they are finite.
The full nilpotent comparison then gives
the stated effective category.  Since each
active primitive belongs to one sector,
projections onto the sectors preserve every
residual subrepresentation.  They give
actual objectwise decompositions even
before taking the quotient; all invisible
cross maps remain in the original category.
\end{proof}

\begin{lemma}[Capacity for ordered copies]
\label{lem:mix:clones}
An interval with three vertices occurs in
only one primitive type in the effective
category of Lemma~\ref{lem:mix:thin-intervals}.
\end{lemma}
\begin{proof}
Suppose an interval with $\ell$ vertices
has $k$ ordered primitive copies.  On
multiplicities $a_1,\ldots,a_k$, with
$N=\sum_i a_i$, their complete lower
group is the $D$-parabolic preserving
the copy flag.  Its dimension is
\[
 \frac d2\left(N^2+\sum_i a_i^2\right).
\]
The markings along the interval form an
$\ell$-stage flag, since all arrows are
identities.  Choose $N$ divisible by
$k(\ell+1)$ and $a_i=N/k$.
For UP choose the $\ell+1$ successive
$F$-dimensions all equal to $N/(\ell+1)$.
The flag cell has dimension
\[
 \frac{[F:\kappa]}2
 \left(N^2-(\ell+1)\left(\frac N{\ell+1}\right)^2\right)
 =dN^2\left(1-\frac1{\ell+1}\right).
\]
For DOWN the total $L$-dimension is $2N$;
choose successive dimensions $2N/(\ell+1)$.
Since $[L:\kappa]=d/2$, the flag cell
has exactly the same dimension.  The
group dimension minus the cell dimension
is therefore
\begin{equation}\label{eq:mix:clone-capacity}
 \frac{dN^2}{2}
       \left(\frac1k+\frac2{\ell+1}-1\right).
\end{equation}
Common $\kappa^\times$-scalars fix the
flags.  Fixed-shape finiteness forces
the parenthesis to be strictly positive.
For $\ell=3$ this gives $k=1$.
For $\ell=2$ it gives $k\leq2$.
Unused coefficient types have
multiplicity zero and give no additional
automorphism parameters; their
factor-through maps are already in
the complete canonical Hom spaces.
\end{proof}

\subsection{Odd normalization and its complete two-boundary maps}

Work in one homogeneous sector after the joint action quotient
of Lemma~\ref{lem:mix:thin-intervals}.
In UP write $F=D(u)$ with $u^2=\gamma\in D$;
in DOWN write $D=L(u)$. Relabel
$O_i=S_i$ and $E_i=T_{i-1}$, adjoining zero even end
vertices if necessary.  The line and relations are
\begin{equation}\label{eq:mix:even-odd-line}
 E_1\longrightarrow O_1\longrightarrow E_2
 \longrightarrow O_2\longrightarrow\cdots
 \longrightarrow E_{m+1},\qquad
 O_i\longrightarrow E_{i+1}\longrightarrow O_{i+1}=0.
\end{equation}
Every lower primitive is a thin interval with at most three
vertices.  A three-vertex interval is necessarily
$[E_i,O_i,E_{i+1}]$, and it has one primitive copy by
Lemma~\ref{lem:mix:clones}.  The whole Hom category is
the actual ordered interval category just proved.
We classify all $S$-subrepresentations of
$\mathcal T(K(X))$, retaining its complete lower morphisms.

Every old interval meets at most one odd vertex.
At a fixed odd vertex, all intervals containing it
have nonzero canonical maps exactly in their endpoint
order, including the one-way copy orders.  Their
values at this vertex determine those maps uniquely.
Thus their full additive category is the category of
$D$-spaces with a flag
\begin{equation}\label{eq:mix:odd-flag}
 0=F_0V\subseteq F_1V\subseteq\cdots
                         \subseteq F_NV=V,
\end{equation}
where a map from grade $p$ to grade $q$ is arbitrary
when $q\leq p$ and is zero when $q>p$.
These are the entire rectangular Hom spaces.

Let $H$ be the image from the left even vertex
and $K$ the kernel of the map to the right even
vertex.  If the through type is present, its
unique flag grade is $t$ and
\begin{equation}\label{eq:mix:HK-through}
 H=F_tV,\qquad K=F_{t-1}V.
\end{equation}
Indeed the left halves precede the through type
and the right halves follow it.  An odd stalk
cannot coexist with the through interval because
its endpoints would be strictly nested.  If the
through type is absent, the actual stages instead
satisfy $H\subseteq K$.

For an odd marking $U\subseteq\mathcal T(V)$
the two residual values are exactly
\begin{equation}\label{eq:mix:odd-residuals}
 W_{\mathrm{left}}=U\cap\mathcal T(H),\qquad
 W_{\mathrm{right}}=
       \mathcal T(V)/(U+\mathcal T(K)).
\end{equation}
These are functors on all actual flag-preserving
maps which preserve $U$.

To check that these are the full remaining
equations, write $b_{j-1}:O_{j-1}\to E_j$
and $a_j:E_j\to O_j$ for the representation
maps.  Once all odd markings are fixed, set
\begin{equation}\label{eq:mix:even-trace-cotrace}
 T_j=b_{j-1}(U_{O_{j-1}}),\qquad
 Q_j=a_j^{-1}(U_{O_j}).
\end{equation}
The zero relation $a_jb_{j-1}=0$ gives
$T_j\subseteq Q_j$.  Every possible even
marking is uniquely the inverse image of an
arbitrary $S$-subspace of $Q_j/T_j$.
On the group at $O_{j-1}$ the quotient is
its right value in \eqref{eq:mix:odd-residuals};
on the group at $O_j$ it is its left value;
even stalks contribute their whole value.
Consequently
\begin{equation}\label{eq:mix:even-residual-sum}
 Q_j/T_j=
 W_{\mathrm{right}}(O_{j-1})\oplus
 \mathcal T(\text{even stalks at }E_j)\oplus
 W_{\mathrm{left}}(O_j).
\end{equation}
Every lower map preserving the odd markings
preserves \eqref{eq:mix:even-trace-cotrace}.
It preserves the original even marking if
and only if its induced quotient map
preserves the selected subspace of
\eqref{eq:mix:even-residual-sum}.  This
includes maps invisible in the quotient.
Every nonzero upper map between distinct even vertices factors through
an odd vertex whose marking has already been fixed, so it preserves
the chosen markings. Maps between sums of copies of the same even
vertex are matrices over $S$ and preserve the corresponding direct sums
of its $S$-subspace.

\begin{lemma}[All odd atoms and the unique bridge]
\label{lem:mix:odd-atoms}
The category obtained by prescribing all odd
markings is finite.  In its effective full
ordinary category every primitive own ring
is $D$ or the sector field $S$.
Each primitive has either zero even residual
support, one even residual support, or the
following unique type with two neighbouring
residual supports:
\[
 \begin{array}{c|c|c|c}
 &\text{underlying through copies}&\text{odd marking}
                          &\text{whole own ring}\\\hline
 \mathrm{UP}&T_i^2&F(1,u)&F=S\\
 \mathrm{DOWN}&T_i&L&L=S.
 \end{array}
\]
Here $T_i$ denotes the old through coefficient
type at this odd vertex.  Both residuals of
this object are $S$-lines with the same
entire $S$-matrix action at all
multiplicities.  We call this object the
bridge at the vertex.
\end{lemma}
\begin{proof}
Projections onto the old odd groups and
the even stalk groups preserve all odd
markings, because only the one odd group
has a value at its vertex.  They give
actual object decompositions; cross maps
between groups are still retained.
It suffices first to normalize one odd
marking together with its flag
\eqref{eq:mix:odd-flag}.

Without the flag the complete one-point
lists, from Lemma~\ref{lem:mix:projectors},
are
\begin{equation}\label{eq:mix:ABC}
\begin{array}{c|ccc}
 &A&B&C\\\hline
\mathrm{UP}&(D,0)&(D^2,F(1,u))&(D,F)\\
\mathrm{DOWN}&(D,0)&(D,L)&(D,D).
\end{array}
\end{equation}
These include the zero and full markings.
For UP, at a $B$-multiplicity $b$, put
\begin{equation}\label{eq:mix:iota-q}
 \iota_b=\binom{I_b}{uI_b},\qquad
 q_b=(uI_b,I_b),\qquad
 R(P,Q)=\begin{pmatrix}P&Q\\\gamma Q&P\end{pmatrix}.
\end{equation}
At arbitrary rectangular multiplicities,
$M\iota_b=\iota_{b'}Z$ is equivalent to
$M=R(P,Q)$ and $Z=P+uQ$: comparing the
coefficients of $1,u$ gives
$M_{21}=\gamma M_{12}$ and $M_{22}=M_{11}$.
Thus the whole $B$-to-$B$ Hom is the
regular $F$-rectangle.  In DOWN it is
the entire $L$-rectangle, since a
$D$-matrix preserves the form $L^b$
exactly when every entry lies in $L$.
In both types all forward Hom spaces
$A\to B$, $A\to C$, $B\to C$ are
full $D$-rectangles, and all reverse
spaces are zero.  The reverse zeros
follow respectively from the full
$D$-support and zero $D$-core of the
proper generic mark.  In UP the whole
preserving matrix is therefore
\[
 \begin{pmatrix}
 D_{AA}&0&0\\D_{BA}&R(P,Q)&0\\D_{CA}&D_{CB}&D_{CC}
 \end{pmatrix},
\]
and in DOWN its middle diagonal block
is an arbitrary $L$-matrix.  Every
other displayed block is unrestricted
over $D$.

Normalize the marking by the actual
projectors of Lemma~\ref{lem:mix:projectors}
and transport the flag.  All forward
rectangles just computed allow the
transported flag to be split
simultaneously across $A,B,C$.
Here is the needed simultaneous
construction.  For a flag $Z_s$ in
$V_1\oplus V_2$, choose a basis adapted
to the flag $\operatorname{pr}_1Z_s$.
Lift each basis vector to $Z_s$ at
its first entry stage.  These lifts
give one $D$-map $h:V_1\to V_2$,
after extension outside the last
projection, such that for every $s$
\[
 Z_s=\operatorname{graph}
       (h|_{\operatorname{pr}_1Z_s})
                \oplus(Z_s\cap V_2).
\]
The unit $(v,w)\mapsto(v,w-hv)$
splits every stage.  Use it first
from $A$ to $B\oplus C$ and then
from $B$ to $C$.  These are all
allowed full rectangles, hence
ordinary units preserving the
normalized marking.  We are working
in the equivalent category with
the transported arbitrary flag;
the final projectors transport
back to actual projectors of the
original flagged object.

On $A$ and $C$, split the resulting
$D$-flag into one-dimensional
grades.  On the UP $B$-part its
ordinary maps are $F$-linear, so
part (i) of
Lemma~\ref{lem:mix:projectors}
applies to the $D$-flag in this
$F$-space.  Its atoms are an
unrefined $F$-line whose underlying
$D$-plane enters at one grade,
with whole own field $F$, or an
$F$-line whose $D$-plane enters
at two distinct grades through
an intermediate $D$-line, with
whole own field $D$.  On the DOWN
$B$-part apply part (ii): its
atoms are an $L$-rank-one form
with one entry grade and own
field $L$, or an $L$-rank-two
form with a generic $D$-line
followed at a distinct grade by
the full $D$-plane and own field
$D$.  Together with the $A,C$
grades, this is a finite list
and exhausts all objects.

For UP the generic line satisfies,
for every proper $D$-line
$P\subset D^2$,
\[
 F(1,u)\cap(F\otimes_DP)=0,
 \qquad F(1,u)+(F\otimes_DP)=F^2.
\]
The first follows because a
$D$-defined nonzero line cannot
contain $(1,u)$ up to an
$F$-scalar; the second follows
by dimension.  Thus a $B$-atom
has nonzero left residual only
if its whole underlying plane
is in $H$, and nonzero right
residual only if $K$ is zero
on it.  For the DOWN rank-two
atom, with $Q=D(1,u)$, one has
\[
 L^2\cap Q=0,\qquad L^2+Q=D^2.
\]
These give the same conditions
on its two residuals.  A
rank-one DOWN $B$-atom obeys
them as well.

Both residuals can therefore
be nonzero only when every
entry grade of the atom lies
in $H/K$.  This is impossible
when $H\subseteq K$.  When a
through type is present,
\eqref{eq:mix:HK-through}
gives just one flag grade in
$H/K$.  A refined UP atom and
a rank-two DOWN atom have
two strictly different entry
grades and cannot fit there.
The sole possibilities are
the unrefined UP $B$-atom
and the rank-one DOWN
$B$-atom in the statement.
$A$ has no left residual
and $C$ has no right
residual.  All remaining
atoms thus have at most
one residual support; those
with no support are retained.

Finally the complete UP
rectangle satisfies
\begin{equation}\label{eq:mix:bridge-action}
 q_b\iota_b=0,\qquad
 R(P,Q)\iota_b=\iota_{b'}(P+uQ),\qquad
 q_{b'}R(P,Q)=(P+uQ)q_b.
\end{equation}
These identify both bridge
ports with the same entire
$F$-matrix action.  In DOWN
the coefficient functional
$\tau(1)=0$, $\tau(u)=1$
identifies $D/L$ with $L$;
every $L$-matrix acts the
same way on the marked
$L$-form and this quotient.
Evaluation at the odd vertex
was faithful on its whole
group, so the own fields
computed here are the entire
effective ordinary own rings.
The original own rings map onto these fields through the
previously established nilpotent action comparisons.
\end{proof}

\begin{lemma}[Every required rectangular lift]
\label{lem:mix:bridge-rectangles}
At an even vertex $E_j$, let $R_j$ be any
multiplicity of the bridge at $O_j$, let
$L_j$ be any multiplicity of the bridge
at $O_{j-1}$, and let $P_j$ be any sum
of all odd atoms and even stalks whose
sole residual support is $E_j$.  Write
$W_j$ for the residual functor at $E_j$.
Absent groups are omitted.  The whole
ordinary maps induce surjections
\begin{align}
 \Hom(R_j,P_j)&\twoheadrightarrow
       \Hom_S(W_jR_j,W_jP_j),\label{eq:mix:RP}\\
 \Hom(P_j,L_j)&\twoheadrightarrow
       \Hom_S(W_jP_j,W_jL_j),\label{eq:mix:PL}\\
 \Hom(R_j,L_j)&\twoheadrightarrow
       \Hom_S(W_jR_j,W_jL_j).\label{eq:mix:RL}
\end{align}
These assertions include every rectangular
size and every local atom in
Lemma~\ref{lem:mix:odd-atoms}, including
the DOWN rank-two atoms.  Every lift
in any of these Hom spaces has zero
induced action on $W_k$ for $k\ne j$.
\end{lemma}
\begin{proof}
First consider maps in the same odd
group, and let $t$ be its unique
through grade.  A left-active local
$B$-atom has all its entry grades
at or before $t$, as does a
left-active $C$-atom.  Thus every
unflagged map from the bridge at
grade $t$ to it preserves the flag.
Likewise all entry grades of a
right-active $A$- or $B$-atom are
at or after $t$, so its entire
unflagged Hom to the bridge
preserves the flag.  The following
calculations consequently concern
the complete allowed rectangles.

In UP, from a bridge to a
left-active $B$-atom, the action
on the marking is $P+uQ$ in
\eqref{eq:mix:bridge-action},
giving every $F$-matrix.  From
a bridge to a $C$-atom an
arbitrary row block gives
\begin{equation}\label{eq:mix:up-row-column}
 (A,B)\iota_b=A+uB.
\end{equation}
Every coefficient of $F$ has a
unique such expression.  In the
reverse boundary direction,
from a right-active $B$-atom to
the bridge, the quotient action
is again every $P+uQ$.  From an
$A$-atom an arbitrary column
block gives
\[
 q_b\binom AB=uA+B,
\]
again every $F$-rectangle.  All
sizes of $A,B,P,Q$ are the
required source-to-target sizes;
no equality of multiplicities
is imposed.

In DOWN, $B$-to-$B$ maps are
all $L$-matrices, including
those to or from a rank-two
atom.  They give every
$L$-linear rectangle on the
marked forms and on the
coordinatewise quotients
$(D/L)^r$.  A bridge-to-$C$
map is an arbitrary $D$-matrix.
Its values on the standard
$L$-basis of the bridge form
can be prescribed arbitrarily
in the whole $D$-valued target,
so it gives every $L$-linear
rectangle, including targets
of $L$-dimension two per
underlying $D$-coordinate.
For an $A$-to-bridge map,
write the arbitrary $D$-matrix
as $A+uB$ with $L$-entries.
For an input $x_0+ux_1$,
\begin{equation}\label{eq:mix:down-coefficients}
 \tau\bigl((A+uB)(x_0+ux_1)\bigr)
       =Bx_0+Ax_1.
\end{equation}
The independent matrices
$A,B$ give every $L$-linear
map from this ambient
$D$-space to the bridge
quotient.  This proves all
same-odd assertions.

Now take two different odd
groups sharing $E_j$.  An
interval from the right
group starts at $E_j$ and
an interval from the left
group ends there.  By
\eqref{eq:mix:interval-hom}
their whole cross image is
an arbitrary $D$-matrix
supported only at $E_j$.
It is zero at both odd
vertices, and therefore
automatically preserves
their markings.  The same
calculation gives all maps
from a right group to an
even stalk and from that
stalk to a left group.

For UP, if the target is
a bridge, any such ambient
$D$-matrix $C$ gives
\begin{equation}\label{eq:mix:cross-up-target}
 q_bC=uC_{\mathrm{top}}+C_{\mathrm{bottom}}.
\end{equation}
This is every $F$-linear map
on the scalar extension of
the source ambient even
space.  A prescribed map
on the source residual
subspace extends to that
ambient $F$-space; its
coefficients in $1,u$ then
give the required actual
$D$-matrix.  If the source
is a bridge, write
$C=(C_{\mathrm{left}},C_{\mathrm{right}})$.
Then
\begin{equation}\label{eq:mix:cross-up-source}
 C\iota_a=C_{\mathrm{left}}+uC_{\mathrm{right}}.
\end{equation}
A desired map to the target
residual quotient has an
$F$-linear lift to its
ambient even space, and
this formula realizes that
lift.  In particular, for
two bridges an arbitrary
$\Xi=A+uB\in\Mat_{b\times a}(F)$
is realized by
\begin{equation}\label{eq:mix:cross-up-bridges}
 C=\begin{pmatrix}0&0\\A&B\end{pmatrix},
 \qquad q_bC\iota_a=\Xi.
\end{equation}

For DOWN, when the target
is a bridge, formula
\eqref{eq:mix:down-coefficients}
realizes every $L$-linear
map from the ambient
$D$-space to its quotient.
Extend a desired map from
the source residual
subspace $L$-linearly to
the ambient space, and
read off its independent
coefficient matrices
$A,B$.  When the source
is a bridge, prescribe
the images of its
standard $L$-basis to be
representatives of the
desired target quotient
classes.  These images
extend uniquely to a
$D$-linear map on its
ambient $D$-basis.  For
two bridges an arbitrary
$L$-matrix $\Xi$ is
realized simply by
\begin{equation}\label{eq:mix:cross-down-bridges}
 C=u\Xi,\qquad \tau(C|_{L^a})=\Xi.
\end{equation}
These calculations include
rectangles with different
source and target sizes.

For all local summands
together, choose these
blocks independently and
assemble them with the
actual biproduct
inclusions and projections.
Flag and odd-marking
preservation are blockwise,
so this proves the three
whole-group surjections
\eqref{eq:mix:RP}--\eqref{eq:mix:RL}.

Finally the residual
supports of the source
and target of each such
map intersect only at
$E_j$.  For $k\ne j$,
one of their $W_k$-values
is zero.  Hence
\begin{equation}\label{eq:mix:other-residual-zero}
 W_k(f)=0\qquad(k\ne j)
\end{equation}
for every lift $f$ in
the indicated ordinary
Hom. A
same-odd map can still
be nonzero at another
old even coordinate.
For example an UP
bridge-to-$C$ row may
act there, but the
target right residual
is zero because its
marking is full.
\end{proof}

\subsection{Simultaneous even decompositions and the return}

\begin{proposition}[The quadratic terminal]
\label{prop:mix:quadratic-terminal}
The complete subrepresentation category on
the effective short-interval data of
Lemma~\ref{lem:mix:thin-intervals} is finite.
Every one of its objects is an actual
direct sum of objects supported on a
single local even group, a single bridge,
or a zero-residual odd atom.
\end{proposition}
\begin{proof}
Normalize all odd markings using
Lemma~\ref{lem:mix:odd-atoms}.  Retain
all morphisms of this finite ordinary
category.  Decompose the fixed odd
object into the bridge groups, the
groups $P_j$ of atoms with sole
residual support $E_j$, and the
joint-zero group $Z$.  These are
actual biproduct summands, even
when two different atoms use
copies of the same earlier
coefficient object.

At row $j$ the remaining datum
is an arbitrary $S$-subspace
\[
 U_j\subseteq W_jR_j\oplus W_jP_j\oplus W_jL_j.
\]
Use graph splitting first for
$W_jR_j$ against
$W_jP_j\oplus W_jL_j$.
Explicitly choose a linear
section of the projection of
$U_j$ to $W_jR_j$, extend its
other component to that whole
space, and subtract this map.
By \eqref{eq:mix:RP} and
\eqref{eq:mix:RL} the required
map lifts to an actual
ordinary morphism
$f:R_j\to P_j\oplus L_j$.
Inside the fixed odd object
put
\begin{equation}\label{eq:mix:true-corner}
 h=i_{P_j\oplus L_j}\,f\,p_{R_j}.
\end{equation}
The summands are disjoint,
so
\begin{equation}\label{eq:mix:true-square-zero}
 p_{R_j}i_{P_j\oplus L_j}=0,
 \qquad h^2=0,\qquad (1-h)^{-1}=1+h.
\end{equation}
Thus the desired graph
operation is an actual
ordinary unit. It splits
$U_j$ into its first
component and a subspace
of $W_jP_j\oplus W_jL_j$.
Use \eqref{eq:mix:PL}
and a second disjoint
summand corner to split
this remaining subspace.
These two operations
make $U_j$ a direct
sum across its three
groups, without requiring
any extra internal
automorphism of $P_j$.

By \eqref{eq:mix:other-residual-zero},
each unit acts as the
identity at all other
residual rows.  Process
every $j$.  A later
operation cannot change
an earlier splitting.

After these operations,
the fixed projections
onto each whole bridge,
each $P_j$, and $Z$
preserve every even
residual subspace.
They already preserve
all odd markings.
Equations
\eqref{eq:mix:even-trace-cotrace}--\eqref{eq:mix:even-residual-sum}
show that the original
even markings are
their full inverse
images, so these
projections preserve
the entire original
subrepresentation.
If $g$ is the product
of the row units, the
projections on the
initial object are
\[
 g^{-1}e_Gg.
\]
They are ordinary
idempotents, mutually
orthogonal, and sum
to the identity.
They give the claimed
actual decomposition.
All cross Hom spaces
between the summands
are retained.

On a single bridge
of multiplicity $n$,
the entire odd
endomorphism ring is
$\Mat_n(S)$ with
identical action on
its two ports by
\eqref{eq:mix:bridge-action}
and its DOWN version.
The remaining data
are two $S$-subspaces
$A,B\subseteq S^n$.
Choose complements of
$A\cap B$ in $A$
and $B$, and a
complement of $A+B$
in the whole space.
They give the four
line types belonging
to neither subspace,
only the first,
only the second,
or both.  The
$S$-linear projectors
are actual bridge
endomorphisms.  Thus
there are four
indecomposable bridge
types.

For a local group
$P_j$, every primitive
has whole own field
$D$ or $S$ by
Lemma~\ref{lem:mix:odd-atoms},
and has nonzero
$W_j$-value.  That
field acts faithfully.
Take the entire
$W_j$-action only
at this terminal
stage.  Its kernel
has zero primitive
diagonal corners and
lies in the finite
categorical radical,
with a multiplicity-
independent nilpotence
exponent.  All its
effective primitive
own corners remain
division rings.

The fixed-shape
hypothesis needed
for Proposition
\ref{prop:mix:schurian}
also holds here.
A fixed sum of the
finitely many odd
atoms has a fixed
earlier lower shape.
Inverse-image
reconstruction of
the even markings
retains that shape
and the fixed odd
markings.  Every
isomorphism between
two such reconstructed
objects preserves
those odd markings,
so it already is
an isomorphism in
the whole normalized
odd category.
The inherited
fixed-shape finiteness
therefore gives
fixed-shape finiteness
for the actual local
one-evaluation category.
Proposition
\ref{prop:mix:schurian}
makes that category
finite, with its
full nilpotent
return included.

There are finitely
many local groups,
bridges, and
zero-residual odd
types.  The actual
decomposition just
proved shows that
their finite lists
generate every
terminal object.
This proves the
proposition.
\end{proof}

To lift the final decomposition through an earlier full nilpotent
action quotient, lift its complete orthogonal family of idempotents.
Equivalently, lift the summands and then lift $f$ between the chosen
corners by fullness. The disjoint-summand identities in
\eqref{eq:mix:true-corner}--\eqref{eq:mix:true-square-zero}
then hold in the original ring. Distinct biproduct positions give
disjoint corners even when their atoms use the same coefficient
object. The original endomorphism rings retain the kernels of the
nilpotent action comparisons.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:subspaces}]
Lemma~\ref{lem:match:fixed-shape} gives finite classes at
every fixed shape from the stated ordinary-height bound.
The initial whole action comparison has a uniformly
nilpotent kernel and preserves primitive residues.
If every live object is matched, apply
Theorem~\ref{thm:matched}.  Otherwise
Lemma~\ref{lem:mix:unmatched} leaves only characteristic
$2$ or $3$.  The cubic case is
Proposition~\ref{prop:mix:cubic}.

In characteristic $2$,
Lemma~\ref{lem:mix:quadratic-order} and the two explicit
projector constructions give the finite complete
restriction category
Lemma~\ref{lem:mix:flag-category}, including every cut
and every admissible generic object.  The first image
transpose and the exact restriction interval preserve
the complete problem with its finite pure types.
The mixed rectangles and exceptional-grade calculation
give the actual windows of
Lemma~\ref{lem:mix:windows}.  The second image
transpose has the covariance stated in
\eqref{eq:mix:second-covariance};
Lemma~\ref{lem:mix:reflection} changes it to the full
contravariant problem with increasing cuts.
Both image comparisons preserve bounded ordinary
height and fixed-shape finiteness by the explicit
minimal-cover bounds in Lemma~\ref{lem:mix:image}.

Lemma~\ref{lem:mix:cut-deletion} uses only the prior
matched theorem at each cut and retains every lower
primitive, including zero evaluations, with the
same exact residue field $D$.  Its residual values
and all maps are the natural defects of
Lemma~\ref{lem:mix:defect}.  Their alternating line
has the precise relations
\eqref{eq:mix:cube-zero}.  The whole-action capacity
and Hom arguments in
Lemma~\ref{lem:mix:thin-intervals}, together with
the ordered-copy bound
Lemma~\ref{lem:mix:clones}, give its complete
effective short-interval category.  Each sector
is finite by
Proposition~\ref{prop:mix:quadratic-terminal},
which decomposes all objects using actual
ordinary idempotents.  Projections onto the
finitely many sectors and whole-zero types
give a finite generator for the whole residual
category.

Return through the exact restriction
equivalences, the full image comparisons,
and the whole nilpotent action comparisons.
At each image comparison its finite pure
projective types were separately included;
fullness and the nilpotent endomorphism
kernels lift isomorphisms and summands.
Hence finiteness returns to every original
frame.  Restore the original finite list
of zero-fibre pure targets and use
\eqref{eq:match:source-splitting} for the
single pure source type.  This proves
finiteness of both the complete raw-frame
category and its monic, equivalently
subspace, category, as asserted.
\end{proof}

\section{The global argument}\label{sec:global}

We prove the converse implication in Theorem~\ref{thm:main}. By Proposition~\ref{prop:separable-reduction}, the central Artin base may be taken to be local with separably closed residue field $\kappa$. Fix an integer $H$ such that $h(A)\leq H$.

\subsection{A representation-infinite quotient of minimal length}

A module $M$ is a \emph{brick} if $\End M$ is a division ring. We first prove a consequence of fixed-length finiteness.

\begin{lemma}\label{lem:glob:rational-cone}
Let $K\subseteq\mathbb R^n$ be a closed rational polyhedral cone and let $q$ be a quadratic form with rational coefficients. Suppose that $q(v)>0$ for every nonzero integral vector $v\in K$. Then there is a real number $c>0$ such that
\[
 q(v)\geq c\|v\|^2\quad(v\in K).
\]
\end{lemma}
\begin{proof}
Homogeneity first gives positivity on nonzero rational vectors of $K$. These vectors are dense in $K$, so $q\geq0$ on $K$. Suppose $q(v)=0$ for some nonzero $v\in K$, and let $F$ be the smallest face containing $v$. The point $v$ is in the relative interior of $F$. Its real span $W$ has a rational basis. For every $u\in W$ and all sufficiently small real $t$ of either sign, $v+tu\in F$. If $b$ denotes the symmetric bilinear form associated with $q$, the inequality
\[
 0\leq q(v+tu)=2t b(v,u)+t^2q(u)
\]
implies $b(v,u)=0$. Thus $v$ lies in
\[
 N=\{x\in W:b(x,u)=0\text{ for every }u\in W\}.
\]
The space $N$ is defined by rational linear equations. Its rational points are dense, and $N$ meets the relative interior of $F$ at $v$. A nonzero rational point $v'$ can therefore be chosen in that intersection. Since $v'\in N\cap W$, we have $q(v')=0$. Multiplying by a common denominator contradicts the hypothesis. Hence $q$ is positive on $K\setminus\{0\}$. Its minimum on the compact set $K\cap\{v:\|v\|=1\}$ is positive, which proves the assertion. If this set is empty, the assertion is immediate.
\end{proof}

\begin{proposition}\label{prop:glob:bricks}
If $A$ is representation infinite and $h(A)<\infty$, it has a representation-infinite quotient with only finitely many isomorphism classes of bricks.
\end{proposition}
\begin{proof}
Among the representation-infinite quotients of $A$, choose $A_0$ of minimal $O$-length. Every proper quotient of $A_0$ is representation finite. Inflation preserves every Hom space and therefore preserves endomorphism rings. In particular $h(A_0)\leq H$.

If $\mathfrak m A_0\ne0$, every brick is killed by $\mathfrak m$. Indeed, each $o\in\mathfrak m$ acts as a nilpotent endomorphism, and a division ring has no nonzero nilpotent element. All bricks are therefore modules over the single proper quotient $A_0/\mathfrak m A_0$, which is representation finite. This proves the assertion in this case.

Suppose now that $\mathfrak m A_0=0$, so $A_0$ is a finite-dimensional $\kappa$-algebra. It is not semisimple. Let $I$ be the last nonzero power of $J(A_0)$, and put $B=A_0/I$. Then
\[
 J(A_0)I=IJ(A_0)=0,\qquad I^2=0,
\]
and $B$ is representation finite. Fix representatives $X_1,\ldots,X_t$ of its indecomposable modules, and representatives $S_1,\ldots,S_s$ of its simple modules. Write $D_i=\End_BS_i$ and $d_i=\dim_\kappa D_i$.

For an $A_0$-module $M$, the sequence
\begin{equation}\label{eq:glob:IM-sequence}
 0\longrightarrow IM\longrightarrow M\longrightarrow M/IM\longrightarrow0
\end{equation}
has $B$-module endpoints, and $IM$ is semisimple. Conversely, consider an extension $e$ of a $B$-module $X$ by a semisimple $B$-module $Y$. Multiplication by $I$ on its middle term induces a $B$-linear map
\[
 \theta_e:I\otimes_BX\longrightarrow Y.
\]
The lower term is exactly $IM$ if and only if $\theta_e$ is onto. The assignment $e\mapsto\theta_e$ is linear and is natural for pullbacks in $X$ and pushouts in $Y$.

For $1\leq i\leq s$ and $1\leq j\leq t$, set
\[
 V_{ij}=\im\bigl(\Ext^1_{A_0}(X_j,S_i)
       \longrightarrow\Hom_B(I\otimes_BX_j,S_i)\bigr),
 \qquad v_{ij}=\dim_{D_i}V_{ij}.
\]
The left $D_i$-structure is induced by pushout. Write
\[
 X=\bigoplus_jX_j^{a_j},\qquad
 Y=\bigoplus_iS_i^{b_i}.
\]
The $b_i$ rows of the $S_i$-component of $\theta_e$ can be chosen independently in $\bigoplus_jV_{ij}^{a_j}$. The module $I\otimes_BX$ is semisimple. A map from it onto $S_i^{b_i}$ is surjective precisely when its $b_i$ rows are linearly independent over $D_i$. Consequently there is a canonical extension~\eqref{eq:glob:IM-sequence} with these endpoints exactly when
\begin{equation}\label{eq:glob:feasible-cone}
 a_j\geq0,\qquad 0\leq b_i\leq\sum_jv_{ij}a_j.
\end{equation}
The necessity follows from row independence. For sufficiency choose independent rows in these actual image spaces, choose an extension preimage for each row, and use additivity of $\Ext^1$ in both arguments. Choices for distinct simple targets are independent.

Let $K$ be the closed rational polyhedral cone defined by~\eqref{eq:glob:feasible-cone}. At a nonzero integral point $(a,b)\in K$, the classes for which $\theta_e$ is onto form a nonempty open subset of $\Ext^1_{A_0}(X,Y)$. Its rational points are dense. By Corollary~\ref{cor:bounded-length}, there are only finitely many possible middle modules of this fixed $O$-length. Every isomorphism of middle modules preserves $IM$, so their isomorphism classes are exactly the orbits of
\[
 \Aut_B(X)\times\Aut_B(Y)
\]
on this open subset. The simultaneous scalar subgroup fixes every extension. Lemma~\ref{lem:orbit-dimension} gives
\begin{equation}\label{eq:glob:positive-form}
 q(a,b):=\dim_\kappa\End_BX+\dim_\kappa\End_BY
                  -\dim_\kappa\Ext^1_{A_0}(X,Y)\geq1.
\end{equation}
This is a quadratic form with integer coefficients in $a,b$: its terms are the dimensions of all pairwise Hom spaces, the terms $d_i b_i^2$, and the dimensions of the pairwise Ext spaces. Lemma~\ref{lem:glob:rational-cone} supplies $c>0$ with $q(a,b)\geq c\|(a,b)\|^2$ on $K$.

The full endomorphism ring of a middle module in~\eqref{eq:glob:IM-sequence} fits into the exact sequence of vector spaces
\[
 0\longrightarrow\Hom_B(X,Y)\longrightarrow\End_{A_0}M
 \longrightarrow\End_BX\oplus\End_BY
 \xrightarrow{\partial_e}\Ext^1_{A_0}(X,Y),
\]
where $\partial_e(f,g)=g_*e-f^*e$, and exactness at the third term means that its image is $\ker\partial_e$. A compatible pair lifts to a middle map by the pushout--pullback description of extension classes. A middle map with zero endpoint maps has the form $i a p$, where $i:Y\to M$ and $p:M\to X$ are the sequence maps. Thus
\[
 \dim_\kappa\End_{A_0}M\geq q(a,b).
\]
If $M$ is a brick, evaluation at a nonzero $m\in M$ gives an injective $\kappa$-linear map $\End_{A_0}M\to M$: a nonzero endomorphism of a brick is invertible and cannot kill $m$. Let $w$ be the vector of the dimensions of the fixed modules $X_j,S_i$. Then
\[
 c\|(a,b)\|^2
 \leq q(a,b)
 \leq\dim_\kappa\End_{A_0}M
 \leq\dim_\kappa M
 =w\cdot(a,b)
 \leq\|w\|\,\|(a,b)\|.
\]
The possible integral shapes of bricks are bounded. Their lengths are therefore bounded, and Corollary~\ref{cor:bounded-length} proves that there are only finitely many bricks.
\end{proof}

\subsection{A torsion cover and its one-simple wide category}

A torsion class is a full subcategory closed under quotients, extensions, and finite direct sums. For a subcategory $\mathcal U$, write
\[
 \mathcal U^\perp=\{Y:\Hom(U,Y)=0\text{ for every }U\in\mathcal U\}.
\]
For a module $S$, let $\Filt S$ be the full subcategory of modules admitting a finite filtration with all factors isomorphic to $S$. A wide subcategory is a full subcategory closed under kernels, cokernels, and extensions, with the inherited abelian structure.

\begin{lemma}\label{lem:glob:torsion-cover}
Let $A_0$ be representation infinite with finitely many bricks. There is a cover $\mathcal U\subsetneq\mathcal V$ in the lattice of torsion classes such that $\mathcal U$ is finite and $\mathcal V$ is infinite. For this cover there is a brick $S$ such that
\[
 \mathcal F:=\mathcal V\cap\mathcal U^\perp=\Filt S
\]
is wide and has $S$ as its unique simple object. Every $M\in\mathcal V$ has a canonical exact sequence
\begin{equation}\label{eq:glob:torsion-sequence}
 0\longrightarrow t_{\mathcal U}(M)\longrightarrow M
     \longrightarrow M/t_{\mathcal U}(M)\longrightarrow0,
\end{equation}
with lower term in $\mathcal U$ and upper term in $\mathcal F$.
\end{lemma}
\begin{proof}
A torsion class is determined by the bricks it contains. To prove this, induct on the length of one of its modules $M$. Direct summands remain in the torsion class, so it suffices to consider indecomposable $M$. If it is not a brick, choose a nonzero nonunit $f\in\End M$. Both $\im f$ and $\coker f$ are nonzero proper quotients of $M$ and remain in the class. The sequence
\[
 0\longrightarrow\im f\longrightarrow M\longrightarrow\coker f\longrightarrow0
\]
and induction prove that $M$ belongs to the torsion class generated by the bricks in that class. A finite set of bricks consequently gives only finitely many torsion classes.

Take a maximal chain from zero to $\modu A_0$, and choose its first infinite term $\mathcal V$, with predecessor $\mathcal U$. Consecutive terms are covers. The brick-labeling theorem for torsion covers in an abelian length category, in the form of \cite[Proposition~3.2(2)]{AsaiPfeifer2022}, gives the displayed wide category and its unique simple; see also \cite{DIRRT2023}.

The sum of the $\mathcal U$-submodules of $M$ stabilizes because $M$ has finite length. It is in $\mathcal U$, since finite sums are extensions of quotients of the summands. Denote it by $t_{\mathcal U}(M)$. If its quotient received a nonzero map from an object of $\mathcal U$, the inverse image of the image of that map would be a larger $\mathcal U$-submodule of $M$, a contradiction. The quotient thus belongs to $\mathcal U^\perp$ and, as a quotient of $M$, belongs to $\mathcal V$. This proves~\eqref{eq:glob:torsion-sequence}. Every morphism preserves the lower term by its defining maximality.
\end{proof}

\subsection{Projective generators from intrinsic Loewy length}

In a length category, the radical of an object is the intersection of its maximal subobjects. Its Loewy length is the least number of semisimple factors in a filtration; this equals the length of its radical filtration. For a one-simple wide subcategory $\mathcal F=\Filt S$, denote by $\mathcal F_m$ the full subcategory of objects of intrinsic Loewy length at most $m$.

\begin{lemma}\label{lem:glob:one-simple-generator}
Let $\mathcal F=\Filt S$ be a wide subcategory of $\modu A_0$, with $S$ a brick, and suppose that $h(A_0)\leq H$. Then $\mathcal F$ has a projective generator $P$ with simple top. In particular
\[
 \mathcal F\simeq\modu R,\qquad R=\End_{A_0}(P)^{\op},
\]
where $R$ is a finite local $O$-algebra and $h(R)\leq H$.
\end{lemma}
\begin{proof}
Subobjects and quotients in $\mathcal F$, and finite sums, preserve the existence of a semisimple filtration of length at most $m$. Thus $\mathcal F_m$ is an abelian length category, with inherited kernels and cokernels and unique simple $S$. All its subobjects and quotients of an object agree with those in $\mathcal F$, so its radical filtration is the same.

There is a constant $c_S$ with
\begin{equation}\label{eq:glob:ext-length}
 \ell_O\Ext^1_{A_0}(Y,S)\leq c_S\ell_OY
\end{equation}
for every finite $A_0$-module $Y$. Here is a direct bound. Let $Q_1,\ldots,Q_r$ be the indecomposable projective $A_0$-modules, let $c_0=\max_i\ell_OQ_i$, and let $c_1=\max_i\ell_O\Hom(Q_i,S)$. A projective cover $Q^0\to Y$ has at most $\ell_OY$ indecomposable summands. Its kernel has length at most $c_0\ell_OY$. A projective cover $Q^1$ of that kernel therefore has at most $c_0\ell_OY$ summands. Since $\Ext^1(Y,S)$ is a subquotient of $\Hom(Q^1,S)$, one may take $c_S=c_0c_1$.

We claim, by induction on $m$, that the $O$-lengths of the objects with simple top in $\mathcal F_m$ are bounded. For $m=1$ the only such object is $S$. If $m>1$, set
\[
 K=\rad_{\mathcal F}^{m-1}X\simeq S^a,
 \qquad Y=X/K.
\]
The module $Y$ has simple top and belongs to $\mathcal F_{m-1}$. Every map $X\to S$ kills $K$, because $K\subseteq\rad_{\mathcal F}X$. The boundary map
\[
 \Hom(K,S)\longrightarrow\Ext^1_{A_0}(Y,S)
\]
is therefore injective. Since $\ell_O\Hom(S^a,S)=a\ell_O\End S$, inequality~\eqref{eq:glob:ext-length} bounds $a$ in terms of the bounded length of $Y$. The equality $\ell_OX=\ell_OY+a\ell_OS$ proves the claim.

Choose a simple-top object $P_m\in\mathcal F_m$ of maximal $O$-length. Consider an extension
\[
 0\longrightarrow S\longrightarrow E\longrightarrow P_m\longrightarrow0
\]
in $\mathcal F_m$. If it were nonsplit, the boundary map $\End S\to\Ext^1_{A_0}(P_m,S)$ would be injective: it sends $1$ to the nonzero extension class, and every nonzero element of $\End S$ is invertible. The preceding Hom sequence would then give $\Hom(E,S)\simeq\Hom(P_m,S)$. Thus $E$ would have simple top and greater length than $P_m$, a contradiction. Hence every such extension splits.

The same splitting holds with any kernel $K\in\mathcal F_m$. Induct on its intrinsic composition length. Choose a simple quotient $K\to S$ with kernel $K'$. Push out an extension of $P_m$ by $K$ to an extension by $S$, and split the latter. The inverse image of the splitting is an extension of $P_m$ by $K'$ inside the original middle object; it remains in $\mathcal F_m$ because this category is closed under subobjects. Induction gives a section. Thus $P_m$ is projective in $\mathcal F_m$.

The epimorphism $P_m\to S$ is a projective cover, since its kernel is the radical and its top is simple. It generates every object: for an object $X$ choose a simple quotient $X\to S$, lift $P_m\to S$ to $X$, and use induction to cover the kernel by a finite sum of $P_m$. Combining the maps gives an epimorphism from a finite sum of $P_m$ onto $X$. Projective presentations now identify $\mathcal F_m$ with $\modu R_m$, where $R_m=\End(P_m)^{\op}$: applying $\Hom(P_m,-)$ gives finite presentations by free $R_m$-modules, and lifting their matrices gives the inverse construction. This also proves fullness and faithfulness. The ring is local, since $P_m$ has simple top and is indecomposable.

If intrinsic Loewy length $m$ occurs in $\mathcal F$, it occurs in $\mathcal F_m$. Every object there is a quotient of a sum of $P_m$, so $P_m$ has Loewy length $m$. The equivalence identifies this with $\LL(R_m)$. Since $\End(P_m)$ is its full ambient endomorphism ring, $m\leq H$. Therefore all objects of $\mathcal F$ have Loewy length at most $H$, and $\mathcal F=\mathcal F_H$. Take $P=P_H$. Its equivalence with $\modu R$ preserves every endomorphism ring, and hence $h(R)\leq H$.
\end{proof}

\begin{lemma}\label{lem:glob:chain-ring}
Let $R$ be a finite local $O$-algebra with $h(R)<\infty$. Then $R$ is a two-sided chain ring. If $J(R)^e=0$ and $J(R)^{e-1}\ne0$, its indecomposable finite left modules are
\[
 F_i=R/J(R)^i\qquad(1\leq i\leq e).
\]
\end{lemma}
\begin{proof}
Write $J=J(R)$ and $D=R/J$. By Lemma~\ref{lem:division-fields}, $D$ is a finite purely inseparable extension of $\kappa$. Put $d=\dim_\kappa D$ and $n=\dim_D(J/J^2)$ on the left. Applying $\Hom_R(-,D)$ to $0\to J\to R\to D\to0$ gives
\begin{equation}\label{eq:glob:self-ext}
 \Ext^1_R(D,D)\simeq\Hom_D(J/J^2,D).
\end{equation}
Indeed, restriction $\Hom_R(R,D)\to\Hom_R(J,D)$ is zero and every map $J\to D$ kills $J^2$. This Ext space has $\kappa$-dimension $nd$. Its central $O$-action factors through $\kappa$, because the action can be computed by pushout on the second argument $D$.

Every nonzero extension of $D$ by $D$ has radical equal to its lower copy of $D$. To verify this, its middle module has composition length two as an $R$-module; a nonsplit length-two extension is indecomposable, and its unique maximal submodule is the lower simple. Thus the endpoint orbit of its class determines, and is determined by, the middle-module isomorphism class. Corollary~\ref{cor:bounded-length}, applied to $R$, gives finitely many such classes. If the Ext space is nonzero, Lemma~\ref{lem:orbit-dimension} applied to its complement of zero, with group $D^\times\times D^\times$, gives
\[
 nd\leq2d-1.
\]
It follows that $n\leq1$; if the Ext space is zero this conclusion is immediate.

The left and right dimensions of $J/J^2$ over $D$ are equal, because both multiplied by $d$ equal its $\kappa$-dimension. If $J\ne0$, choose $x\in J\setminus J^2$. It generates $J/J^2$ on both sides, and Nakayama's lemma gives
\[
 J=Rx=xR,\qquad J^i=Rx^i=x^iR.
\]
Every nonzero layer $J^i/J^{i+1}$ is simple on both sides. If $a\in J^i\setminus J^{i+1}$, write $a=rx^i=x^is$. The elements $r,s$ are units, since membership in $J$ would place $a$ in $J^{i+1}$. Hence $Ra=J^i=aR$. In any nonzero left or right ideal, choose an element of least radical valuation. The preceding equality shows that the ideal is exactly the corresponding power of $J$. This proves the two-sided chain assertion. If $J=0$, it holds with $e=1$.

Finally take a finite presentation of a left $R$-module. Use row vectors for the left free modules, so its map is $v\mapsto vB$. Move a nonzero entry of least radical valuation to $b_{11}=a$. Every entry belongs to $Ra=aR$. Write $b_{i1}=c_i a$ and subtract $c_i$ times the first row from row $i$, for each $i>1$. This clears the first column below $a$. Next write $b_{1j}=a d_j$ and subtract the first column times $d_j$ from column $j$, for each $j>1$. Since the first column is now zero below $a$, these operations clear the first row and preserve the cleared column. All operations are invertible over $R$. Repeat in the remaining rectangular block. Unit diagonal entries give zero cokernels, an entry generating $J^i$ gives $R/J^i$, and an unused target coordinate gives $R=R/J^e$. Thus every finite module is a sum of the displayed cyclic modules. Each is uniserial and indecomposable, and their distinct lengths show that they are pairwise nonisomorphic.
\end{proof}

\subsection{Subfunctors over a finite upper category}

Let $\mathcal C$ and $\mathcal B$ be $O$-linear additive categories with split idempotents and finite-length Hom modules, and suppose $\mathcal B$ is finite. Let
\[
 H:\mathcal B^{\op}\times\mathcal C\longrightarrow\modu O
\]
be additive and $O$-linear in each argument, with finite values. Thus the action of $o\in O$ in either argument induces multiplication by $o$ on $H(Y,X)$. Write $H_X=H(-,X)$. Define $\mathcal T(\mathcal C,H)$ to have objects $(X,Z)$, where $X\in\mathcal C$ and $Z$ is an additive $O$-linear subfunctor of $H_X$. Its morphisms are all $f\in\Hom_{\mathcal C}(X,X')$ such that $H(-,f)Z\subseteq Z'$. These Hom spaces are finite $O$-modules. Idempotents split: an idempotent on $X$ that preserves $Z$ decomposes both $H_X$ and $Z$ by its two complementary projections.

Choose an additive generator $T$ of $\mathcal B$ and set $E=\End_{\mathcal B}T$. Evaluation at $T$ identifies the category of additive $O$-linear functors $\mathcal B^{\op}\to\modu O$ with finite right $E$-modules. Explicitly, the right action is $v a=H(a)v$, and all other values are recovered from finite sums of $T$ and their idempotent summands. Under this identification, the representable functor
\[
 P_Y=\Hom_{\mathcal B}(-,Y)
\]
corresponds to the projective right $E$-module $\Hom(T,Y)$. Every finite projective module arises in this way. In particular every subfunctor $Z$ of $H_X$ has a projective cover $P_Y\to Z$.

\begin{lemma}\label{lem:glob:cover-image}
Consider triples $(X,Y,e)$ with $X\in\mathcal C$, $Y\in\mathcal B$, and $e\in H(Y,X)$. A morphism is a pair $(f,g)$ satisfying
\[
 H(Y,f)(e)=H(g,X')(e').
\]
Restrict to the full subcategory in which the Yoneda map $P_Y\to H_X$ is a projective cover of its image. The functor
\[
 (X,Y,e)\longmapsto(X,\im(P_Y\to H_X))
\]
is full and dense onto $\mathcal T(\mathcal C,H)$. Its kernel ideal has exponent at most $\max\{1,\LL(E)\}$, independent of the multiplicities of $Y$. Every unrestricted triple is a direct sum of a triple in this subcategory and a triple $(0,Y_0,0)$.
\end{lemma}
\begin{proof}
Yoneda identifies $e$ with a natural map $p_e:P_Y\to H_X$. For a subfunctor $Z\subseteq H_X$, take its projective cover and then its inclusion into $H_X$. This proves density. If $f:X\to X'$ carries $Z$ into $Z'$, projectivity lifts the composite $P_Y\to Z\to Z'$ through the epimorphism $P_{Y'}\to Z'$. Yoneda identifies the lifted map $P_Y\to P_{Y'}$ with a map $g:Y\to Y'$, and its commutative square is exactly the displayed equation. Hence the functor is full on every rectangular Hom space.

If $E=0$, all upper projectives are zero and the comparison has zero kernel. Otherwise, if $f=0$, the image of the lifted map is in $\ker p_{e'}\subseteq\rad P_{Y'}$. With $L=\max\{1,\LL(E)\}$, a composite of $L$ such projective-module maps has image in $P_{Y'}J(E)^L=0$. Both components of the composite then vanish. This proves the uniform kernel bound.

For an arbitrary map $p:P_Y\to H_X$, let $c:P_{Y_1}\to\im p$ be a projective cover. Lift $p$ to $b:P_Y\to P_{Y_1}$. Since $p$ is onto its image, $\im b+\ker c=P_{Y_1}$. The kernel of a projective cover is superfluous, so $b$ is onto. Projectivity of $P_{Y_1}$ splits $b$, giving
\[
 P_Y=P_{Y_1}\oplus P_{Y_0},\qquad p=(c,0).
\]
Representability and the splitting of idempotents give $Y=Y_1\oplus Y_0$. The corresponding element is $(e_1,0)$, as asserted. Direct summands of a projective cover remain projective covers of their images, so the restricted category also has split idempotents.
\end{proof}

\begin{lemma}\label{lem:glob:canonical-middle}
Let $\mathcal U\subsetneq\mathcal V$ be the torsion cover of Lemma~\ref{lem:glob:torsion-cover}, and suppose that $\mathcal F$ is finite. Set $\mathcal C=\mathcal U$ and
\[
 H(Y,X)=\Ext^1_{A_0}(Y,X)\quad(Y\in\mathcal F,\ X\in\mathcal C).
\]
Then $h(\mathcal T(\mathcal C,H))\leq h(A_0)$. If $\mathcal T(\mathcal C,H)$ is finite, then $\mathcal V$ is finite.
\end{lemma}
\begin{proof}
Every extension of $Y\in\mathcal F$ by $X\in\mathcal U$ lies in $\mathcal V$. It is its own canonical torsion sequence: any map from an object of $\mathcal U$ to its upper quotient is zero, so all $\mathcal U$-subobjects of the middle module lie in $X$. Every middle-module map therefore induces both endpoint maps. Yoneda's pullback--pushout criterion gives all compatible endpoint pairs, so the comparison with triples in Lemma~\ref{lem:glob:cover-image} is full.

Its kernel consists of maps $i'a p$, where $p$ is the source quotient, $i'$ is the target inclusion, and $a:Y\to X'$. Two such maps compose to zero because $p'i'=0$. Restrict to the full subcategory of middle modules for which $p_e:P_Y\to\im p_e$ is a projective cover. It is additive and closed under summands, since canonical torsion sequences and projective covers both respect direct sums and direct summands.

Let $L=\LL(\End_{\mathcal F}T)$ for a finite generator $T$ of $\mathcal F$. The composite functor from this full subcategory of actual middle modules to $\mathcal T(\mathcal C,H)$ is full and dense. A map in its kernel has zero lower component. After $L$ such maps, Lemma~\ref{lem:glob:cover-image} makes the upper component zero as well. The composite is then a map $i'a p$ whose image lies in the lower torsion submodule. The next map with zero lower component kills it. Thus the kernel of this composite functor has exponent at most $L+1$.

Lemma~\ref{lem:nilpotent-comparison} now identifies indecomposable objects on its two sides and bounds the Loewy length of every quotient endomorphism ring by that of its actual indecomposable middle module. This proves the height assertion. For an unrestricted extension, the splitting in Lemma~\ref{lem:glob:cover-image} expresses its class as $(e_1,0)$ on $Y_1\oplus Y_0$. The defining equivalence of Yoneda extensions then makes its middle module $M_1\oplus Y_0$. The pure upper modules add only the finitely many indecomposable types of $\mathcal F$. If the target category is finite, lift its finite list of indecomposables through the full functor with nilpotent kernel and add these pure upper types. They generate $\mathcal V$.
\end{proof}

\subsection{Trace, cotrace, and the shorter upper category}

\begin{lemma}\label{lem:glob:trace-cotrace}
Suppose $\mathcal B$ contains an object $S$ with $D=\End_{\mathcal B}S$ a division ring, and $\mathfrak mS=0$. For $V(X)=H(S,X)$ and a right $D$-subspace $L\subseteq V(X)$, define
\begin{align*}
 T_L(Y)&=\sum_{a:Y\to S}H(a,X)L,\\
 Q_L(Y)&=\bigcap_{b:S\to Y}H(b,X)^{-1}L.
\end{align*}
Then $T_L$ and $Q_L$ are subfunctors of $H_X$,
\[
 T_L\subseteq Q_L,\qquad T_L(S)=Q_L(S)=L,
\]
and $(X,L)\mapsto(X,T_L)$ is a full faithful additive functor
\[
 \mathcal S(\mathcal C,V)\longrightarrow\mathcal T(\mathcal C,H).
\]
Let $\mathcal C_1=\mathcal S(\mathcal C,V)$ and define
\[
 H_1(Y,(X,L))=Q_L(Y)/T_L(Y).
\]
There is an equivalence, with the same lower maps,
\begin{equation}\label{eq:glob:interval-equivalence}
 \mathcal T(\mathcal C,H)\simeq\mathcal T(\mathcal C_1,H_1).
\end{equation}
The functor $H_1$ annihilates $S$ and every map factoring through a sum of copies of $S$.
\end{lemma}
\begin{proof}
If $c:Y'\to Y$, the maps $ac:Y'\to S$ show that $H(c)$ sends $T_L(Y)$ into $T_L(Y')$. For $b:S\to Y'$, the map $cb:S\to Y$ shows that $H(c)$ sends $Q_L(Y)$ into $Q_L(Y')$. These are subfunctors. For $a:Y\to S$ and $b:S\to Y$, their composite $ab$ lies in $D$. Therefore
\[
 H(b)H(a)L=H(ab)L\subseteq L,
\]
which gives $T_L\subseteq Q_L$. At $S$, the identity supplies one term of the sum and one condition of the intersection. The other terms and conditions are preserved by the $D$-subspace $L$, proving both equalities.

If $f:X\to X'$ carries $L$ into $L'$, naturality shows that it carries $T_L$ into $T_{L'}$ and $Q_L$ into $Q_{L'}$. Conversely, preservation of the trace subfunctors implies preservation at $S$ and hence preservation of $L$. This proves fullness and faithfulness of the trace functor and defines the entire lower action on $H_1$.

For a subfunctor $Z\subseteq H_X$, put $L=Z(S)$. The subfunctor conditions give precisely
\[
 T_L\subseteq Z\subseteq Q_L.
\]
Thus $Z/T_L$ is a subfunctor of $H_1(-,(X,L))$. Conversely every such subfunctor has a unique inverse image $Z$ between $T_L$ and $Q_L$, and this inverse image satisfies $Z(S)=L$. A lower map carries $Z$ into $Z'$ if and only if it preserves their values $L,L'$ at $S$ and carries the residual subfunctor into the target residual subfunctor. This proves~\eqref{eq:glob:interval-equivalence} on all objects and all Hom spaces. Finally $H_1(S)=0$, so every map through $\add S$ acts as zero.
\end{proof}

\begin{lemma}\label{lem:glob:serial-quotient}
Let $R$ be a two-sided local Artin chain ring, put $J=J(R)$, and suppose $J^e=0\ne J^{e-1}$. Let $\mathcal B=\modu R$ and $F_i=R/J^i$. The functor
\[
 Q:\mathcal B\longrightarrow\modu(R/J^{e-1}),\qquad
 M\longmapsto M/\soc M,
\]
is full and dense. Its kernel on Hom spaces is the ideal of maps factoring through $\add F_1$. It induces an $O$-linear equivalence
\[
 \mathcal B/[F_1]\simeq\modu(R/J^{e-1}).
\]
When $e=1$ the category on the right is the zero category.
\end{lemma}
\begin{proof}
The Smith reduction in the proof of Lemma~\ref{lem:glob:chain-ring} applies to any two-sided local Artin chain ring. Thus every finite module is a direct sum of the $F_i$. For $i,j\geq1$, a left $R$-linear map $F_i\to F_j$ is determined by the image $a$ of $1$, and
\begin{equation}\label{eq:glob:cyclic-hom}
 \Hom_R(F_i,F_j)
   =\{a\in R/J^j:J^ia=0\}
   =J^{\max(j-i,0)}/J^j.
\end{equation}
The last equality follows by the radical valuation: if $a$ has valuation $r<j$, then $J^ia=J^{i+r}/J^j$. For $f_a:F_i\to F_j$ and $f_b:F_j\to F_l$, the composite has parameter $ab$. This multiplication order is retained below.

The socle of $F_i$ is $J^{i-1}/J^i$, so $Q(F_i)=R/J^{i-1}$. For $i,j\geq2$, the map on Hom spaces in~\eqref{eq:glob:cyclic-hom} is
\[
 J^{\max(j-i,0)}/J^j
   \longrightarrow J^{\max(j-i,0)}/J^{j-1},
\]
and is onto. Its kernel is $J^{j-1}/J^j$. Those maps have image in the socle of $F_j$ and kill $JF_i$, so they factor as $F_i\to F_1\to F_j$. Every map through $F_1$ has this property. If either index is $1$, the functor kills the object and every relevant map already factors through it. These statements hold for all rectangular matrices of component maps. They prove fullness and identify the whole kernel. Since $Q(F_2),\ldots,Q(F_e)$ are all indecomposables over $R/J^{e-1}$, density follows. All constructions respect the central $O$-action and the multiplication $ab$, giving the stated equivalence.
\end{proof}

\begin{proposition}\label{prop:glob:outer-finiteness}
Let $R$ be a finite local two-sided Artin chain $O$-algebra, let $\mathcal B=\modu R$, and let $\mathcal C$ be finite. Let $H$ be a finite additive $O$-linear bifunctor as above. If
\[
 h(\mathcal T(\mathcal C,H))<\infty,
\]
then $\mathcal T(\mathcal C,H)$ is finite.
\end{proposition}
\begin{proof}
Induct on the Loewy length $e$ of $R$, allowing the zero upper category as the base case. In that case the only subfunctor is zero and the category is $\mathcal C$.

For $e\geq1$, set $S=F_1$ and $D=\End_R S$. This is a finite purely inseparable extension of $\kappa$. Since $\mathfrak m S=0$ and $H$ is $O$-linear in the upper argument, $V(X)=H(S,X)$ is annihilated by $\mathfrak m$ and is a finite right $D$-space. The trace embedding of Lemma~\ref{lem:glob:trace-cotrace} preserves every endomorphism ring. Consequently the whole subspace category $\mathcal C_1=\mathcal S(\mathcal C,V)$ has bounded height. Theorem~\ref{thm:subspaces} proves that $\mathcal C_1$ is finite, including its objects with zero value at the first fibre.

The residual bifunctor $H_1$ in~\eqref{eq:glob:interval-equivalence} is additive and $O$-linear in both variables and has finite values. It annihilates $S$, so Lemma~\ref{lem:glob:serial-quotient} identifies it with a bifunctor on
\[
 \modu(R/J^{e-1})^{\op}\times\mathcal C_1.
\]
The equivalence~\eqref{eq:glob:interval-equivalence} preserves the full ordinary endomorphism rings, hence preserves the height bound. Its new upper ring has Loewy length $e-1$. Its simple fibre again has the required central action: on the old $F_2$, multiplication by any $o\in\mathfrak m$ has image in $JF_2=\soc F_2$, hence factors through $F_1$ and acts as zero after passage to the quotient. The induction hypothesis applies and proves finiteness of the residual category. The equivalence proves the assertion for the original category.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose $h(A)<\infty$ and $A$ is representation infinite. Proposition~\ref{prop:separable-reduction} reduces to the local base used in this section. Proposition~\ref{prop:glob:bricks} gives a representation-infinite quotient $A_0$ with finitely many bricks and $h(A_0)<\infty$. Lemma~\ref{lem:glob:torsion-cover} gives a torsion cover $\mathcal U\subsetneq\mathcal V$, with $\mathcal U$ finite, $\mathcal V$ infinite, and $\mathcal F=\mathcal V\cap\mathcal U^\perp=\Filt S$ wide with one simple object.

By Lemma~\ref{lem:glob:one-simple-generator}, $\mathcal F\simeq\modu R$ for a finite local $O$-algebra with $h(R)<\infty$. Lemma~\ref{lem:glob:chain-ring} makes it a two-sided chain ring, so $\mathcal F$ is finite. Take
\[
 \mathcal C=\mathcal U,\qquad
 H(Y,X)=\Ext^1_{A_0}(Y,X)|_{\mathcal F^{\op}\times\mathcal U}.
\]
These Ext groups are finite $O$-modules by finite projective presentations; the two central actions agree, so this is the required $O$-linear bifunctor. Lemma~\ref{lem:glob:canonical-middle} gives bounded height for $\mathcal T(\mathcal C,H)$. Proposition~\ref{prop:glob:outer-finiteness} makes it finite, and the same lemma then makes $\mathcal V$ finite. This contradicts the choice of the torsion cover. Thus $A$ has finite representation type. The other implication was established after the statement of the theorem.
\end{proof}

\begin{flushleft}
\small
\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\\
\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}
\end{flushleft}

\end{document}